\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,geometry,booktabs,amsmath,amssymb,amsthm,microtype,xcolor,enumitem,mathtools}
\definecolor{ink}{HTML}{19344D}
\definecolor{teal}{HTML}{006458}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Valjakas Djaljapayan},pdftitle={A degree bound for set-theoretic complete intersections of smooth rational quartics},bookmarksdepth=2]{hyperref}
\allowdisplaybreaks[4]
\AtBeginDocument{\setlength{\abovedisplayskip}{4pt plus 2pt minus 1pt}\setlength{\belowdisplayskip}{4pt plus 2pt minus 1pt}\setlength{\abovedisplayshortskip}{2pt plus 1pt minus 1pt}\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}}
\setlist{itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Hom}{\mathcal Hom}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\kk}{\kappa}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\length}{\operatorname{length}}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\title[A degree bound for rational quartics]{A degree bound for set-theoretic complete intersections of smooth rational quartics}
\author{Valjakas Djaljapayan}
\address{Department of Mathematics, National Central University, No. 300, Zhongda Road, Zhongli District, Taoyuan City 320317, Taiwan}
\email{115281004@cc.ncu.edu.tw}
\date{21 December 2026}
\begin{abstract}
Let $C$ be a smooth rational quartic in projective three-space over an
algebraically closed field of characteristic zero. We give a computer-assisted
proof that both equations in a set-theoretic presentation of $C$ have
degree at least six. The new case is a quintic surface, with no bound
on the degree of the other equation. On normal quintics we compare
multiplication on infinitesimal neighbourhoods of $C$ with local
corrections on a resolution. On nonnormal quintics we use adjunction
and descent from the normalization. Equivalently, on every integral
quintic containing $C$, the hyperplane bundle has infinite order on
the complement of $C$.
\end{abstract}
\maketitle

\section{Introduction}
A smooth rational quartic in $\PP^3$ lies on a unique quadric.
No second equation cuts out the curve set-theoretically on that
quadric \cite[Lemma~2.1 and proof of Lemma~2.2]{D}. How far
must one raise the degrees of the equations before a
set-theoretic intersection becomes possible?

\begin{theorem}[Degree bound]\label{main}
Let $k$ be an algebraically closed field of characteristic zero.
Suppose that $C\subset\PP^3_k$ is a smooth rational quartic and
that $F,G$ are homogeneous forms of positive degrees $s\le b$ with
$V(F,G)_{\rm red}=C$. Then
\[
                     s\ge6 .
\]
\end{theorem}
Call $(F,G)$ a presentation. An integral surface defined by one
of its equations is a carrier; the other equation is a companion.
We mark singular points on the curve and exceptional components
meeting its strict transform. Common singularities and singular
curves are allowed. The bound does not decide existence, even for
$[1:t:t^3:t^4]$.

\subsection{Background}
The question is a special case of the set-theoretic complete intersection
problem for space curves. See Hartshorne and Polini \cite{HP,HQ}
for the local divisor class and cohomological perspectives (especially
\cite[Proposition~7.1]{HP} and \cite[Question~7.1, Example~7.10(1)]{HQ}).
Craighero and Gattazzo \cite{CG} excluded cubic carriers. Jaffe's
iterated blowups give strong restrictions when the two surfaces have
no common singularity \cite{J}. Ellia studied multiple structures that
are locally contained in a smooth surface \cite{Ellia}.
The preceding paper \cite[Theorem~1.1]{D} excluded every presentation
with an equation of degree at most four. For a normal quintic with
only Du Val points along $C$, \cite[Proposition~8.5]{D} bounds
the least companion degree, if it exists, between $8$ and $672$.
Our exclusion addresses \cite[Question~8.6]{D}.

\begin{theorem}[Quintic exclusion]\label{five}
Let $C$ be as in Theorem~\ref{main}. On an integral quintic
surface containing $C$, no hypersurface section has support $C$.
\end{theorem}
\begin{proof}[Deduction of Theorem~\ref{main}]
It suffices to work over $\CC$: descend the equations, a
parametrization and the radical containment certificates to a finitely
generated subfield, then embed it into $\CC$. Smoothness and the
closed immersion from $\PP^1$ persist, as does geometric integrality
of the quintic (\cite[\S8]{D}). There is no common factor. Each irreducible factor of
either equation cuts out with the other a nonempty pure curve
supported in $C$, hence supported on all of $C$ by irreducibility.
Thus each factor has degree at least five by \cite[Theorem~1.1]{D}.
If $s=5$, the equation of smaller degree is itself irreducible,
contradicting Theorem~\ref{five}.
\end{proof}

\begin{corollary}\label{open-complement}
On any integral quintic $S$ containing $C$, the class of
$\OO_S(1)|_{S\setminus C}$ has infinite order in
$\operatorname{Pic}(S\setminus C)$. Equivalently, $[C]$ has infinite
order in $\operatorname{APic}(S)/\ZZ H$, where $\operatorname{APic}$
denotes almost Cartier divisor classes and $H$ is a plane section.
For normal $S$ this is $\Cl(S)/\ZZ H$.
\end{corollary}
\begin{proof}
The surface is smooth at $\eta_C$ by Section~\ref{sec:descent}.
A trivialization of $\OO_S(b)$ off $C$, $b>0$, is a rational
section $u$ whose only possible divisorial order is along $C$.
Restriction to a general plane gives $4\ord_C(u)=5b$: the plane
avoids the finitely many points on $C$ where the local expression
as a unit times a power of an equation for $C$ may fail.
Hence the section extends in codimension one and then everywhere
by $S_2$. It lifts to a form by the hypersurface sequence,
contradicting Theorem~\ref{five}. Conversely any companion gives
such a trivialization. As $C$ meets $\Sing S$ in a finite set,
\cite[Proposition~7.1]{HP} applies: a multiple $aC$, $a>0$, equivalent
to $bH$ in $\operatorname{APic}(S)$ has $b=4a/5>0$ and is equivalent
to the existence of a companion of degree $b$.
\end{proof}

\subsection{Proof of the quintic exclusion: outline}
Section~\ref{common} relates multiplication on the multiple curve
to local corrections. Section~\ref{quintic-geometry} excludes
multiplicity at least four. For normal quintics we combine rank,
gradient and contact bounds in Section~\ref{normal-quintics}.
For nonnormal ones Section~\ref{nonnormal-quintics} separates cases
by sectional genus and uses \cite[Theorem~1.1]{D} also after
descent to a quartic. See the verification index for the finite tests.

\section{Multiple curves and local calculations}\label{common}
\subsection{The multiple curve}\label{sec:flag}
We work over $\CC$ from now on. Write $X=V(F,G)$,
$A=\OO_{X,\eta_C}$ and $a=sb/4$. The equations are relatively prime.
Thus $X$ is a Cohen--Macaulay curve of generic length $a$ on $C$.
Its homogeneous ideal $I=(F,G)$ is saturated and $I(C)$-primary.
In particular membership can be checked at $\eta_C$. We use the
quadric $Q$, the bidegree $(1,3)$ of $C$ up to exchange, and
$N_{C/\PP^3}=\OO_{\PP^1}(7)^{\oplus2}$ from \cite[Lemma~2.1]{D}.
Twists $(t)$ are ambient, of degree $4t$ on the parameter line.

\subsubsection{Generic order}
Suppose $S=V(F)$ is smooth at $\eta_C$. Let $\mathcal K_j\subset
\OO_X$ be the inverse image of the $j$th power of the maximal ideal
of $A$, now a truncated discrete valuation ring. Let
$\mathcal J_j$ be its inverse image on $S$. Thus
\[
 \mathcal J_0=\OO_S,\quad \mathcal J_a=\OO_S(-b),\qquad
 L_j=\mathcal J_j/\mathcal J_{j+1}
     =\mathcal K_j/\mathcal K_{j+1}\quad(0\le j<a).
\]
Each $L_j$ is killed by the ideal of $C$ and injects into its generic
stalk, hence is a line bundle on $C$. Write $L_1=\OO_{\PP^1}(-w)$
and denote the zero divisor of $L_1^{\otimes j}\to L_j$ by $D_j$.
Put $e_j=\deg D_j$, with $D_0=D_1=0$. In geometric arguments, $D$
without a subscript usually denotes a strict transform of $C$ on the
birational model under consideration, whereas $D_j$ denotes a
divisor of multiplication on $C$.

\begin{proposition}\label{flag}
Put $P_s(t)=\binom{t+3}{3}-\binom{t-s+3}{3}$ as a polynomial in $t$.
Then $w\le7$ and
\begin{align}
 D_{i+j}&\ge D_i+D_j\quad(i+j<a),&
 D_j+D_{a-1-j}&=D_{a-1},\label{pairing}\\
 \deg L_j&=-jw+e_j,&
 e_{a-1}&=(a-1)w+14-4(s+b).\nonumber
\end{align}
Write $\chi_j(t)=\chi(\mathcal J_j(t))$. The number
$\kappa_j=2(P_s(t-4j/s)-\chi_j(t))$ is independent of $t$, with
\begin{equation}\label{bridge}
 \boxed{\displaystyle
 \kappa_j=j(4s-14)+\frac{16j^2}{s}
      -j(j-1)w+2\sum_{i<j}e_i .}
\end{equation}
In particular, for $1\le j<a$ the second difference of $\kappa$
is $32/s-2w+2(e_j-e_{j-1})$.
\end{proposition}
\begin{proof}
The conormal surjects onto $L_1$, giving the bound on $w$.
Factoring multiplication gives the inequality. At a point of $C$
lift a uniformizer to $X$ and work over the completed parameter
DVR. The filtration has free quotients and remains exact modulo
the parameter. The resulting Artin Gorenstein algebra has socle
the image of $\mathcal K_{a-1}$. A linear functional nonzero on
the socle makes multiplication a perfect pairing. By dimensions,
the annihilator of the image of $\mathcal K_j$ is the image of
$\mathcal K_{a-j}$. Thus $L_jL_{a-1-j}\to L_{a-1}$ is perfect
on each fibre and hence everywhere. Finite duality identifies the
last line bundle with $\omega_C\otimes\omega_X^{-1}|_C$, of degree
$14-4(s+b)$. Finally, subtraction of the first $j$ quotients gives
\[
   \chi_j(t)=P_s(t)-j(4t+1)+\binom j2 w-\sum_{i<j}e_i .
\]
Expanding $P_s$ gives \eqref{bridge}.
\end{proof}

\paragraph{First derivative.}
As in \cite[\S2.1]{D}, let $r_p$ be the order at $p$ of the
normal derivative $\partial_C F$ and put $r=\sum r_p$. Its saturated direction is the kernel
$\OO_{\PP^1}(w-14)$ of the conormal quotient. Indeed the gradient
lies in this kernel and is generically nonzero. Twisting by $s$ gives
\begin{equation}\label{rformula}
 r=4s+w-14=2\kappa_1-\tfrac12\kappa_2 .
\end{equation}
On an integral normal $S$ the condition on generic order is exactly
the divisorial one, $\mathcal J_j=\OO_S(-jC)$. In that case
$\kappa_j$ is the Riemann--Roch correction for $-jC$, and evenness
in $j$ follows from Serre duality. It is periodic by
\cite[Proposition~8.1]{D}. Thus \eqref{bridge} turns bounds on local
classes into bounds on multiplication, and conversely.

\begin{lemma}[Restriction]\label{restriction}
Let $B$ be a Weil divisor on a normal projective surface and $D$
a smooth rational curve. Put $\chi(B)=\chi(\OO(B))$. Then
\[
 h^0(B)\le h^0(B-D)+\big(\chi(B)-\chi(B-D)\big)_+,
 \qquad x_+=\max(x,0).
\]
For the complete intersection above,
\[
 h^0(\mathcal K_i(t))\le\sum_{j=i}^{a-1}(4t+1-jw+e_j)_+ .
\]
\end{lemma}
\begin{proof}
In both cases the successive quotient is a line bundle on a rational
curve. For the first assertion the valuation along $D$ gives the
injection into its generic stalk. Sum the section inequalities.
\end{proof}

\subsection{Local corrections}\label{sec:local}
\subsubsection{One calculation on a smooth curve germ}
Let $U=(x=y=0)$ be a smooth curve on a hypersurface $Y=(F=0)$ in local
coordinates $(x,y,t)$, with $Y$ smooth at the generic point of $U$.
Let $\pi:M\to Y$ be a resolution, $D$ the strict transform of $U$
and $Z=\pi^*K_Y-K_M$. The map $D\to U$ is an isomorphism by
finiteness and normality. For a function $T$ of generic order $j$
along $U$ let $\beta_p(T)$ be the order at $p$ of its leading
coefficient, obtained by dividing $\pi^*T$ by a local equation of
$D$ to power $j$ and restricting to $D$. Put $z_p=(ZD)_p$.

\begin{lemma}\label{leading}
If $F_y|_U\ne0$, then $\beta_p(x)=\ord_p(F_y|_U)-z_p$.
In particular the minimum for functions of order one is $r_p-z_p$,
where $r_p$ is the Jacobian order on $U$.
If $Y$ is normal and $\divi_Y(T)=jU+B$ with $U\not\subset\operatorname{Supp}B$,
write $\pi^*_{\rm num}U=D+X$. Then
\[
                 \beta_p(T)=j(XD)_p+(UB)_p .
\]
The latter equality still holds for $B=0$ on a nonnormal surface
if $X$ is defined by $\divi_M(T)/j-D$.
\end{lemma}
\begin{proof}
In parameters $(u,t)$ on $M$ with $D=(u=0)$ the pullback of
$dx\wedge dt/F_y$ has divisor $-Z$. Restrict the coefficient of
$du\wedge dt$ to $D$. This gives the first equality since $x_u|_D$
is the leading coefficient. Interchanging $x,y$ gives the minimum
because these functions generate the ideal of $U$. For the second
equality intersect $\divi_M(T)-jD$ with $D$ over $p$ and use
orthogonality of the numerical pullback of $B$.
\end{proof}

For later use put $c_U(p)=z_p+(XD)_p$ in the normal case. On a
minimal resolution above a singular point let $B_0=-(E_iE_j)$
and let $z$ be the vector of $Z$. A general parameter through
$p$ cuts $D$ simply, so $D$ meets a unique exceptional component
$E_i$ transversely at a smooth point of the exceptional set.
Its coefficient in the fundamental cycle is one, since this
cycle is bounded by the exceptional part of the parameter. Thus
\begin{equation}\label{markmatrix}
 X=B_0^{-1}e_i,\qquad c_U(p)=z_i+(B_0^{-1})_{ii}.
\end{equation}
Two germs with distinct tangents lift to disjoint germs, since
the differential kills the exceptional tangent. Their intersection
at $p$ is $(B_0^{-1})_{ij}$ for the two marked vertices $i,j$.

\subsubsection{The correction of a layer}

The following calculation does not require isolated singularities.
It also explains why the tests on successive layers can be performed
on any convenient birational model. For $j\ge0$ let $\mathcal J_j$ be the contraction to $S$ of the
ideal of order $j$ at $\eta_C$. Extend the notation $L_j,D_j,e_j$
to all these orders on $S$ and put $d_{j,p}=\operatorname{mult}_pD_j$.
Division by the companion gives
\[
 \mathcal J_{a+j}=\operatorname{im}\bigl(\mathcal J_j(-b)
                 \xrightarrow{\ \cdot G\ }\OO_S\bigr)
\]
since $\mathcal J_a$ is locally generated by $G$ of generic order $a$.

\begin{proposition}\label{localdict}
Let $\pi:M\to S$ resolve an integral carrier smooth at $\eta_C$.
Write $D$ for the strict transform,
$X=\pi^*\divi_S(G)/a-D$ and $Z=\pi^*K_S-K_M$, using corresponding
canonical divisors. Put $\gamma_p=(XD)_p$, $z_p=(ZD)_p$,
$c_p=\gamma_p+z_p$. Then
\[
 d_{a,p}=a(r_p-c_p),\qquad d_{a,p}-d_{a-1,p}=r_p .
\]
The numbers
\begin{equation}\label{dict}
 c_p(h)=h^2c_p-h(h-1)r_p+2\sum_{j=0}^{h-1}d_{j,p}
\end{equation}
satisfy $c_p(h+a)=c_p(h)=c_p(a-h)$, using periodic extension. They are independent of
$\pi$, and $\kappa_h=\sum_p c_p(h)$ for $0\le h\le a$.
\end{proposition}
\begin{proof}
Let $b_j$ be the local colength of the leading-coefficient map
$L_j\hookrightarrow\OO_D(-jD)$. It is injective by the generic
valuation. By Lemma~\ref{leading} applied to $G$ and to the two
normal coordinates,
\[
 b_0=0,\qquad b_a=a\gamma_p,\qquad b_1=r_p-z_p .
\]
Now $d_{j,p}=jb_1-b_j$ by multiplication, giving the first formula.

For the second, locally write $F=xA+yB$, $G=xP+yR$.
Modulo $(F,G)$ the annihilator of $(x,y)$ is generated by
$\Delta=AR-BP$, by the determinant comparison of the two Koszul
complexes. Indeed applying $\operatorname{Ext}^2(-,\OO)$ to the
surjection onto $\OO_C$ gives the inclusion of its dualizing
module into that of the intersection, with image its annihilator
of $(x,y)$ by finite duality. This annihilator is $\mathcal K_{a-1}$
by purity. Modulo $F$, $x\Delta=-BG$, $y\Delta=AG$.
Consequently $L_1L_{a-1}$ in $L_a$ has colength $r_p$.

Now $d_{j+a,p}=d_{j,p}+d_{a,p}$. The successive differences of
\eqref{dict} are $c_p-2jd_{a,p}/a+2d_{j,p}$, periodic and opposite
for $j$ and $a-1-j$ by \eqref{pairing}. This proves the symmetry.
Finally $\sum c_p=r-e_a/a=4s-14+16/s$, and
\eqref{bridge} gives the sum.
\end{proof}

\begin{corollary}\label{lift}
On a normal hypersurface germ let $B=-(E_iE_j)$, $z$ the vector
of $Z$ and $X$ the numerical exceptional part of a smooth mark.
For a smooth germ without a Cartier multiple we still use
\eqref{dict} for $h\ge0$ via contracted ideals, with no periodicity
assumption. For $W\in-hX+\ZZ^N$ put
$\mathcal L=\OO_M(-hD-hX-W)$. The contribution of $-hC$ is
\[
 c_p(h)=2g_p+W^tB(W-z)-2(q_W+l_W).
\]
Here $g_p=p_g(S,p)$, $q_W$ is the colength of the pushforward
of $\mathcal L$ in $\OO_S(-hC)$ and $l_W$ is the length
of its first higher direct image. In particular the expression
without the last two lengths is an upper bound. The formula at
$h=2$ gives $4c_p-2r_p$ for any smooth mark, even without
a Cartier multiple.
\end{corollary}
\begin{proof}
First take $W=-hX$. The pushforward is the whole divisorial ideal
by normality. Writing $T_j=R^1\pi_*\OO_M(-jD)$, restriction to $D$ gives
\[
 0\longrightarrow \operatorname{coker}(L_j\to\OO_D(-jD))
  \longrightarrow T_{j+1}\longrightarrow T_j\longrightarrow0
\]
since $\pi|_D$ is finite. Hence $l_W=g_p+\sum_{j<h}b_j$. The quadratic
term is $h^2\gamma_p+hz_p$. Substitution of
$b_j=j(r_p-z_p)-d_{j,p}$ gives \eqref{dict}.
Changing an integral exceptional coefficient by one leaves the
answer unchanged by the exact sequence of that component and
curve Riemann--Roch. Equivalently the quadratic term is minus
twice the exceptional change in surface Riemann--Roch, by
orthogonality and adjunction. This calculation for $h=1,2$
only requires the two contracted symbolic ideals of the germ.
\end{proof}

\subsubsection{The Du Val entries}\label{sharedade}
Here is the common table for the computations. The single-mark
orders and corrections are those of \cite[Lemma~3.2]{D}.
The last column gives the positive norm $c(h)$ of a shortest
representative of $h$ times the marked weight modulo integral
roots. In the first row $a$ is the least nonnegative residue of
$hj$ modulo $N$.
\[
\begin{array}{ccl}
 \text{mark}&\text{order}& c(h)\\ \hline
 A_{N-1,j}&\min(j,N-j)&a(N-a)/N\\
 D_{N,1}&2& h\bmod 2\\
 D_{N,N}&\lfloor N/2\rfloor&
 \begin{cases}N/4&h\text{ odd},\\ (N\bmod 2)(h/2\bmod 2)&h\text{ even}\end{cases}\\
 E_6&2&(4/3)\mathbf1_{3\nmid h}\\
 E_7&3&(3/2)\mathbf1_{2\nmid h}
\end{array}
\]
These norms follow by inverting the Cartan matrices, using the
column of index $a$ for $A$, a vector or spin weight for $D$, and
the two opposite end weights for nonzero residues in $E_6$.
There is no coefficient one in the $E_8$ fundamental cycle.

These norms are exact corrections also for mixed integral Weil
classes. In the coset of the numerical exceptional part take a
shortest vector $W$ with $BW\ge0$ (Weyl reflections). For an
effective local representative its exceptional part $W'$ is in
this coset and $BW'\ge0$. For $u=(W-W')_+$, integrality of $u$,
the off-diagonal signs and comparison with $W-u$ give
$u^tBu\le u^tB(W-W')\le u^tBW\le u^tBu/2$. Thus $W'\ge W$,
so subtracting $W$ from the numerical pullback gives full direct
image. Its line bundle has nonnegative component degrees and
vanishing $R^1$: in any positive exceptional cycle $Y$ remove an
$E$ with $YE<0$; $(Y-E)E\le1$ since $E^2=-2$. Induct by restriction
to $Y-E$ and use formal functions. Riemann--Roch as in
Corollary~\ref{lift} now gives the norm.

In type $D_N$ the two spin classes differ by the vector
class. In type $A_{N-1}$ the mixed entry at $i\le j$ is $i(N-j)/N$.
For two smooth germs with distinct tangents we use
\cite[\S7, especially (7.3)]{D}. In type $A$ one mark is an end,
so we can take $i=1$. Otherwise the type is $D_N$ with mixed
entry $1/2$, and the self-corrections are $1,N/4$. For the last
refinement, recall that in $x^2+yz^2+y^{N-1}=0$ with $N>4$
there is only one simple direction. Its blowup gives an $A_1$,
hence the long-arm end. The other direction gives the two spin
ends, as the exceptional line meets the residual $D_{N-2}$
at its long end (the middle of $A_3$ if $N=5$). Equivalently
only the long-arm vertex has correction one, and two different
directions are separated by the first blowup. For $D_4$ all
three ends are equivalent.

\subsection{Generic smoothness}\label{sec:descent}
Let $S$ be integral and quintic. If $p$ is the ambient order of its
equation along $C$, the residual class on the quadric implies
$3p\le5$ by \cite[Lemma~2.1]{D}. Hence $p=1$.

\subsection{Local expansions and principal parts}\label{cub:section}
We use the first four terms $L_0,\ldots,L_3$ of the filtration;
the length of the complete intersection need only be at least four.
\begin{proposition}\label{cub:contact}
Suppose $L_1=\OO_{\PP^1}(-7)$. Then $e_2>0$, and
\[
\begin{array}{c|l}
 e_2&\text{necessary condition}\\ \hline
 1 & e_3=4\ \text{or}\ e_3\ge10\\
 2 & e_3=3\ \text{or}\ e_3\ge11\\
 3 & D_3=2D_2\ \text{or}\ e_3\ge8
\end{array}
\]
If $(e_2,e_3)=(4,5)$, either $D_2$ has a point of multiplicity at
least three or $D_3-D_2$ meets $D_2$.
\end{proposition}
\subsubsection{Coefficient calculations}
In adapted coordinates $(t,x,y)$, with $t$ a parameter on $C$,
$x$ a frame of $L_1$ and $y$ a lift of the kernel $E$ of the
conormal quotient, write $y=fx^2+gx^3+\cdots$ over the fraction
field of $R=\CC[[t]]$, and $d_i=\ord_t D_i$.

\begin{lemma}\label{lem:jet-minors}
The coefficient columns of a generating list of
$\mathcal K_j/\mathcal K_{m+1}$ in rows $x^j,\ldots,x^m$ have
determinantal ideal of order $-\sum_{i=j}^m d_i$. For $j=2$ one
list is $x^a y^b$, $2\le a+2b\le m$. In particular,
\begin{equation}\label{cub:orders}
 u=d_2=\rho(f),\qquad v=d_3=\max(u,\rho(g)-u),
\end{equation}
where $\rho$ is pole order truncated at zero.
\end{lemma}
\begin{proof}
The successive quotients have frames given by the symbols of
$t^{-d_i}x^i$ up to units; lifting them gives a triangular lattice
basis. Over a DVR the smallest order of a maximal minor equals
the order of its determinant. The monomial list follows by
expanding an ambient series whose constant and linear $x$ terms
vanish. In rows $x^2,x^3$ the first projection has pole $\rho(f)$
and the determinant pole $\max(2\rho(f),\rho(g))$.
\end{proof}

\begin{lemma}[Change of affine row]\label{lem:moving-row}
Suppose the symbol of $Q$ in $L_1(2)$ is nonzero. Write the curve
in Segre coordinates $X=(X_0,X_2)^t$, $Y=(X_1,X_3)^t$ as
$(\mathbf P(t),t\mathbf P(t))$, with $\mathbf P=(A,B)^t$ a pair
of cubics. For a constant row $\pi=(\pi_1,\pi_2)$ put
$J\pi=(-\pi_2,\pi_1)^t$, $V=\pi\mathbf P$. Normalize $\pi X=1$,
$t=\pi Y$, $q=\det(X,Y)$ and write, up to the generic length,
\[
 X=\mathbf P/V+J\pi\,c,\quad Y=tX+J\pi\,q,\qquad c=\sum_{i\ge1}c_iq^i .
\]
The rational function $\omega=c_1+V'/V$ is independent of $\pi$.
For $D=A\partial_{\pi_2}-B\partial_{\pi_1}$,
\[
 Dc_2=(\partial_t-\omega)^2V,\quad
 Dc_i=V\left((i-1)\sum_{j=1}^{i-1}c_jc_{i-j}-\partial_t c_{i-1}\right)
 \ (i\ge3).
\]
For $i\ge2$, $c_i$ is polynomial homogeneous of degree $2i-2$
in $\pi$. Under reversal $t\mapsto 1/t$, $X\leftrightarrow Y$,
\[
 q^*=-q/t^2,\quad c^*=c+q/t,\quad
 \omega^*=2t-t^2\omega,\quad c_i^*=(-1)^it^{2i}c_i\ (i\ge2).
\]
\end{lemma}
\begin{proof}
Vary $\pi$ by $\epsilon b$ with $bJ\pi=1$ at a fixed ambient
point. Writing $\eta=b\mathbf P/V$, the derivatives of $t,q,c$
are $q,-2q(\eta+c),-2\eta c-c^2-q\eta'$.
Substitute the series and take $b=(-B,A)/V$ to get the stated
identities. Scaling $\pi$ by $\lambda$ scales $q,c$ by $\lambda^{-2}$.
The displayed derivatives are polynomial inductively, since
$Vc_1=\omega V-V'$. Integrate at fixed $V$ in a linear coordinate
$L$ with $DL=1$: the integration constant is rational in $V$,
hence a multiple of $V^{2i-2}$ by homogeneity.
Reversal uses $Y/t=X+J\pi\,q/t$ and
$\mathbf P^*(1/t)=t^{-3}\mathbf P(t)$.
\end{proof}

\subsubsection{Coefficient elimination}
For coprime binary forms $A,B$ of degree $d$, use affine notation
$L=A\partial_z-B\partial_\ell$, $V=A\ell+Bz$.
Writing $T=\sum_{i=0}^N p_i\ell^{N-i}z^i$, $LT=R$ and
$R_i=[\ell^{N-1-i}z^i]R$, coefficient comparison and telescoping give
\begin{equation}\label{wt:eliminate}
 (i+1)Ap_{i+1}=R_i+(N-i)Bp_i,\quad
 A^Np_N-B^Np_0=\sum_{i=0}^{N-1}
 \frac{A^iB^{N-1-i}R_i}{N\binom{N-1}{i}} .
\end{equation}
Solutions differ by a scalar multiple of $V^N$; the scalar is
polynomial when both solutions are polynomial. \begin{theorem}[Extensions with prescribed principal parts]\label{lem:prolongation}
Fix the quotient $N^*_{C/\PP^3}\twoheadrightarrow L_1$ of degree
$-w$ with kernel $E$, and a generic graph through order $i-1$,
$i\ge2$. In adapted regular coordinates prescribe upper poles for
the order-$i$ coefficient by an effective divisor $P_i$ on $C$.
Set $\mathcal B_i=\Hom(E,L_1^{\otimes i})$, of degree $14-(i+1)w$.
The extensions are empty or an affine space under
$H^0(C,\mathcal B_i(P_i))$. In particular they are unique, if
existent, when $\deg P_i<(i+1)w-14$, and at most one-dimensional
at equality.

Choose a rational reference extension, with coefficients $f_{i,p}$
in adapted frames, and an effective $T\ge P_i$ bounding its poles,
with $H^1(C,\mathcal B_i(T))=0$. Existence is equivalent to the
excess principal parts of $-f_{i,p}$ modulo
$\mathcal B_i(P_i)_p$ belonging to the image of
\[
 H^0(C,\mathcal B_i(T))\longrightarrow
 H^0(C,\mathcal B_i(T)/\mathcal B_i(P_i)).
\]
\end{theorem}
\begin{proof}
The order-$i$ difference of two graphs agreeing through order
$i-1$ transforms by $c/a^i$ for linear coordinate changes
$x'=ax+by$, $y'=cy$. Changes in parameter or $x$ resulting from
that difference affect lower terms only above order $i$.
Thus differences are rational sections of $\mathcal B_i$, and
any such section determines a rational extension. The degree
uses $\deg E=w-14$. The local pole conditions are the indicated
affine principal-part congruences, whose solutions differ by
$H^0(C,\mathcal B_i(P_i))$ by the exact sequence. On $\PP^1$
this space has dimension $\max(0,15-(i+1)w+\deg P_i)$.
In a rational frame the test is linear in polynomial coefficients
and includes multiple poles and infinity.
\end{proof}
For two pole bounds use their pointwise maximum to test agreement.
The two-chart calculation below implements this same test; the nonlinear
determinant conditions on the local algebras are also required.

\subsubsection{The case \texorpdfstring{$w=7$}{w=7}}
Now $E,L_1$ both have degree $-7$.

The symbol of $Q=X_0X_3-X_1X_2$ in $L_1(2)$ is nonzero.
Otherwise its conormal would give a nowhere vanishing section
of $E(2)$, of degree one. Put the zero of the symbol at infinity
and write
\[
 C(t)=[A:tA:B:tB],\qquad A=t^3+ct^2+at+b,\qquad
 B\ \text{monic},\quad d=\deg B\le2,\quad (A,B)=1 .
\]
Write $\divi_j$ for the zero divisor after homogenization to degree $j$.
For the homogenizations $A_3,B_2$ in $(X_2,X_3)$ put
\[
 U=X_0B_2-Q\partial_{X_3}B_2-A_3,\qquad \epsilon=[t^2]B .
\]
In the chart $X_0=1$ put $(X_1,X_2,X_3)=(t,s,ts+q)$, so $Q=q$.
In the chart $X_2=1$ put $(T,q')=(X_3,Q)$. Then
\begin{equation}\label{cub:charts}
 \begin{aligned}
 U_{(0)}&=-s^2(As-B+A'q)-q^2(\epsilon+(3t+c)s+q),\\
 U_{(2)}&=X_0B(T)-B'(T)q'-A(T).
 \end{aligned}
\end{equation}
The conormal of $U$ vanishes to order $2\ord B$ at finite roots
of $B$, with no other finite zeros. At infinity use $X_1=1$,
$z=X_0$, $\sigma=X_3$, $\bar q=z\sigma-X_2$. On $C$ its derivatives
in $\sigma,\bar q$ have orders $6-2d,5-2d$, respectively, by
substitution. Thus the saturated line has degree $5-12=-7$ and
agrees with $E$ at infinity. Since the conormal bundle is
$\OO_{\PP^1}(-7)^{\oplus2}$, one fibre determines this line.

Write $U_{(2)}=\sum_{i\ge2} r_i(T)(q')^i$ on the generic graph,
truncated to the required order. The moving rows $(0,1)$ and $(1,0)$
give respectively $r_i=-B c_i(t,(0,1))$ and the graph coefficients
$c_i(t,(1,0))$ for $i\ge2$. In the other chart write
$s=S+w_1q+\sum_{i\ge2}c_iq^i$ with $S=B/A$, $w_1=-A'/A$.
Substitute $T=t+q/s$, $q'=q/s^2$, $U_{(0)}=s^3U_{(2)}$ to get
\begin{equation}\label{cub:rec}
 c_i=-\frac1A[q^{i-2}]
 \left(\frac{\epsilon+(3t+c)s+q}{s^2}
       +\sum_{j=2}^i\frac{q^{j-2}r_j(t+q/s)}{s^{2j-1}}\right).
\end{equation}
The $r_i$ are adapted coefficients away from the finite roots of
$B$ and infinity, and the $c_i$ are adapted at the roots of $B$.
At infinity $z=1/t$, $\sigma=s+zq$, $\bar q=z^2q$.
Invert $x=\sigma-S=w_0 q+\sum c_iq^i$ with
$w_0=w_1+z=-2z+O(z^2)$ to express $y=\bar q-z^2x/w_0$ in $x$.
In particular
\begin{equation}\label{cub:inv}
 f=-z^2 c_2/w_0^3,\qquad g=z^2(2c_2^2-w_0c_3)/w_0^5.
\end{equation}

\subsubsection{The quadratic coefficient and the cone comparison}\label{cub:cone}
Put $F$ for a binary form cutting out $D_2$, of degree $e_2$.
Since the only zero of the quadric symbol is the simple zero at
infinity, $\omega$ of Lemma~\ref{lem:moving-row} has no finite poles
and its reversed expression has at most a simple pole. Thus $\omega=0$.
For $e_2\le4$ the row form $C=Fc_2$ has polynomial coefficients of
degree at most $e_2-1$. At finite points use $x=q,y=c-c_1q$ in
\eqref{cub:orders}, in constant rows with $V$ a unit; interpolation
gives regularity for every row. At infinity reverse the chart and
use $x=c^*,y=q^*-c^*/c_1^*$, where $c_1^*/t$ has limit $2$.
The inverse quadratic coefficient is $-c_2^*/(c_1^*)^3$,
giving the degree bound in the same way.

Write $C=(U_0\pi_1^2+2W\pi_1\pi_2+Z\pi_2^2)/2$. The moving-row
equation becomes
\[
 AW-BU_0=FA'',\qquad AZ-BW=FB''.
\]
In particular $e_2=0$ is impossible, since the left side then vanishes.
If $d\le1$, the second identity gives $Z=W=0$ by coprimality and
the degree bound (for $e_2=4$, a constant multiple of $(B,A)$ would
give $AW-BU_0=FA''$ with leading degree six unless that multiple
vanishes). Hence $r_2=-B Z/(2F)=0$: agreement with the quadratic
coefficient of $U=0$. Use the cone coordinates
\[
 Y_0=X_2,\quad Y_1=X_3+cX_2/3,\quad
 X=X_d-(a-c^2/3)X_3-(b-c^3/27)X_2
\]
giving $U=XY_0^2-Y_1^3$ and along $C$ the expressions
$Y_0=X\tau^3,Y_1=X\tau^2$, $\tau=1/(t+c/3)$.
Here for $d=1$ we first translate to $B=t$ and use the resulting coefficients of $A$. The order of $X$ on $C$ at infinity in $X_1=1$ is $1-d$.
For $d=1$ work in the chart $X=1$ and extend $\tau$ from $C$
using $X_0/X_1$. For $d=0$ stay in $X_1=1$ and extend $\tau$
as a power series in $X$ alone, possible since $X|_C$ is a parameter.
Thus in either chart $X$ is fixed in the normal expansion at fixed
$\tau$; $Y_0,Y_1$ and the base parameter are local coordinates.
The binomial expansion, with
$x=Y_1-X\tau^2$, $y=Y_0-X\tau^3-3\tau x/2$,
gives $f_0=3/(8X\tau)$, $g_0=-1/(16X^2\tau^3)$.
Their pole orders are $2-d,5-2d$.
For $d=1$, at the other possible pole $V=C(0)$,
take $x=q,y=As-B+A'q$. Equation~\eqref{cub:charts} gives
$f_0=-(3t+c)/S$,
$g_0=-(2Sw_1f_0+(3t+c)w_1+1)/S^2$.
Here $\rho(f_0)=1$ for $c\ne0$, zero otherwise, and
$\rho(g_0)\le2$, equality for $c=0$.
Consequently outside $d=1,c=0$ one has $e_2=2$, and a cubic pole
union of degree at most $e_3+3$ forces agreement for $e_3\le10$,
hence $e_3=3$. If $d=1,c=0$, then $D_2=[\infty]$ and the union
has degree at most $e_3+4$; agreement for $e_3\le9$ gives $e_3=4$.
For $e_3=10$ the entire pole bound is used, so $v_\infty=1,v_V=0$.

\subsubsection{The comparison at a simple point of the fibre}\label{cub:simple}
Suppose $d=2$. Translate and scale $t$, then add a multiple of $B$ to $A$, to obtain
\[
 B=t^2-\kappa,\qquad \kappa\in\{0,1\},\qquad
 A=t^3+at+b,\qquad D=3tB-A=2t^3+\alpha t+\beta .
\]
Put $\Delta=\divi_3D$. The preceding quadratic equations give
\[
 W-3tZ=kB,\qquad U_0-3tW=kA,\qquad
 2F=-DZ-kB^2.
\]
Comparing degrees gives $\deg k\le1$, $\deg Z\le2$.
In the bounds $\deg U_0\le3,\deg F\le4$, their top coefficients
force $9[t^2]Z+4[t]k=2[t^2]Z+[t]k=0$, hence $k$ is constant and
$Z$ linear. If $e_2\le3$, comparison at degrees three and four
similarly gives $Z$ constant, $k=0$. Thus $e_2=3$, $D_2=\Delta$,
and $r_2=B/D$. If $e_2=4$, $k\ne0$ (else the common scalar $Z$
cancels, giving the same degree-three pole divisor).
In this latter case scale to $F=B^2+PD$, $P=lt+l_0$ and
$Z=-2P$, $k=-2$. In particular $(F,D)=1$, and this gives
\begin{equation}\label{cub:H}
 H=B^2+PD,\qquad r_2=BP/H .
\end{equation}
For $e_2=3$ a cubic reference extension is
\[
 r_2^\circ=B/D,\qquad r_3^\circ=B(2tD-2B^2)/D^3 .
\]
The two pole divisors are $\Delta,3\Delta$. At the roots of $D$
this follows from $(B,D)=1$. In the other finite chart
\eqref{cub:rec} gives $Dc_2^\circ=-9t^2$ and $D^3c_3^\circ$
polynomial by substitution (see \texttt{RowCoefficients.py}).
At infinity $(c_2^\circ,c_3^\circ)=z(-9/2,-81/4)+O(z^3)$.
Thus $2(c_2^\circ)^2-w_0c_3^\circ=O(z^4)$ and \eqref{cub:inv}
is regular.

If $e_2\le3$, the cubic pole union is bounded by
$\max(\Delta+D_3,3\Delta)$ of degree at most $6+e_3$,
since $D_3\ge\Delta$. Thus $e_3\le7$ gives agreement and
$D_3=2D_2$ by \eqref{cub:orders}. 

\subsubsection{A binary quartic and the third coefficient}\label{cub:binary}
Suppose $e_2=4$, so \eqref{cub:H} holds.
Write $D_3-D_2=\divi_m L$, where $m=e_3-4$. Only $m=1$ is needed below. Put $R=-2DP(P+t)+B(lD-D'P)$.

\begin{lemma}\label{cub:system}
For $m=1$ one has $P\ne0$ and
\begin{equation}\label{cub:linear}
 \begin{gathered}
 r_3=\frac{BN}{H^2L},\qquad N=2tP^2L-B^2K,\qquad
 RL+D^2K\equiv0\pmod{B^2},\\
 \deg K\le m-1,\qquad [t^{m-1}]K=l^2[t^m]L .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Write $F=H$ temporarily for the quartic in \eqref{cub:H}, and
$C=Fc_2$, $T=F^2Lc_3$. The quadratic equations give
\[
 C=-\big(P(3t\pi_1+\pi_2)^2+(3tB+A)\pi_1^2+2B\pi_1\pi_2\big).
\]
Writing $D_{\rm row}$ for the row operator (the scalar $D=3tB-A$ stays unchanged), the moving-row identity reads $D_{\rm row}T=L S$, where
$S=-4FV'C-FVC'+F'VC$; write $S_i=[\pi_1^{3-i}\pi_2^i]S$.
Precisely as for the quadratic, interpolation and inverse series
in the reversed chart show $T$ polynomial of $t$-degree at most
$m+7$, with leading coefficient $-L_m C_3(\pi)^2$, where
$L_m=[t^m]L$ and $C_3(\pi)=[t^3]C$.
Indeed the reversed cubic coefficient is
$(2(c_2^*)^2-c_1^*c_3^*)/(c_1^*)^5$, and $c_1^*/t\to2$.
Put $T_i=[\pi_1^{4-i}\pi_2^i]T$, $N=-T_4$.
Applying \eqref{wt:eliminate} with $N=4$ gives
\[
 A^4T_4-B^4T_0=L\Phi,\qquad
 \Phi=\sum_{i=0}^3\frac{A^iB^{3-i}S_i}{4\binom3i}.
\]
In particular $N\equiv-L\Phi/A^4\pmod{B^4}$. Substitute
$A=3tB-D,F=B^2+PD$ in this expression, differentiate with
$B'=2t,P'=l$, and reduce modulo $B^4$. The resulting remainder is
\[
 \frac{-\Phi}{A^4}\equiv
 2tP^2-\frac{2P(P+t)B^2}{D}
                  +\frac{(lD-D'P)B^3}{D^2}\pmod{B^4}.
\]
This is the congruence in \eqref{cub:linear} (see \texttt{RowCoefficients.py} for the exact symbolic check).

For the degree condition use $\ell=t\pi_1,z=\pi_2$ at infinity.
After replacing the row by $(\ell/t,z)$, $C,V$ have respective
degrees at most one and two and the right side $LS$ has degree
at most $m+6$. The scaled row operator $t^{-3}D_{\rm row}$ has a unit
coefficient at infinity. Integrate at fixed $t^{-2}V$ over the
DVR there; evaluation at $(\ell,z)=(1,0)$ of $T$ has degree
at most $m+3$ by the preceding interpolation bound. Thus
$T(t,\ell/t,z)$ has this degree bound for all coefficients.
Its top form $T_*$ satisfies, with $c_*=-l(3\ell+z)^2-4\ell^2-2\ell z$,
\[
 (\partial_z-\partial_\ell)T_*
   =-L_m(1+2l)((9\ell+5z)c_*+(\ell+z)\ell\partial_\ell c_*),
 \qquad T_*(1,0)=-L_m(9l+4)^2.
\]
Integration on $\ell+z=1$ gives $T_*(0,1)=-L_m l^2$.
This proves $\deg N\le m+3$ and its asserted leading coefficient,
equivalently the two degree conditions on $K$.

Finally if $P=0$ then $K$ is divisible by $B^2$, so $r_2=r_3=0$.
At a finite zero of $B$ the orders of the poles of $c_2,c_3$ are
$2\ord B$ and at most $4\ord B$, by \eqref{cub:rec}. At infinity
$c_2=-4z+O(z^3)$ and $c_3=-16z+O(z^3)$, giving no poles in
\eqref{cub:inv}. Thus $D_3=D_2$, contrary to $m>0$.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{cub:contact}]
Only $m=1$ remains. The congruence gives, up to reflection,
the following possibilities with $R_2(t)=2t^2+4t+n-2$.
\begin{equation}\label{cub:rows}
\begin{array}{c|ccccc}
 & B&A&L&P&H\\ \hline
 {\rm I}&t^2-1&t^3+t+2n&t+n&-t/2&1+nt\\
 {\rm II}&t^2-1&t^3+3t+n&1&-(t-1)/2&(t-1)R_2(t)/2\\
 {\rm III}&t^2&t^3+n&1&-t/2&nt/2
\end{array}
\end{equation}
Here $n$ is a parameter in each row, with $n\ne\pm1$, $n\ne\pm4$,
$n\ne0$, respectively, by coprimality. To derive the table, first
$l\ne0$. Otherwise $P=l_0\ne0$ and $B\mid(l_0+t)L$.
This is impossible for $B=t^2$. For $B=t^2-1$ a root different
from $-l_0$ would have to be a double root of $L$, since $RL$
is divisible by $B^2$.

If $L=t+n$, then $K=l^2$ and $P,P+t,L$ are units modulo $B$.
Put $J=P(P+t)$. Reading the two highest coefficients gives
\[
 2JL-l^2D=Bq_0,\qquad q_0=2(lt+l(l+1)n+(2l+1)l_0).
\]
The remaining congruence is $(lL-q_0)D-PLD'\equiv0\bmod B$.
Multiply by $l^2/(2L)$ and use the differentiated identity to get
\[
 0\equiv(lL-q_0)J-P(J'L+J-tq_0)
       =-P^2((l+1)L+q_0+P+t)\pmod B.
\]
The linear factor therefore vanishes identically. Its coefficients
give $l=-1/2$, $l_0=0$, excluding $B=t^2$. Substitution gives row I.

If $L=1$, then $K=0$ and $B\mid P(P+t)$. For $B=t^2-1$ this
leaves $P=-t$ or $P=-(t-1)/2$ up to reflection. The first needs
$B\mid tD'-D=4t^3-\beta$, impossible. In the second case
$R'(-1)=0$ forces $D'(-1)=0$, giving row II.
For $B=t^2$ write $P=lt$. Then
$R=-lt^2((2l+1)D+tD')$, and $t^4\mid R$ gives $l=-1/2$,
$D'(0)=0$, hence row III.
In rows I and III the binary quartic has multiplicity at least three
at infinity. In row II both $H$ and $L$ vanish there after
homogenization. This proves the proposition.
\end{proof}

\subsubsection{Reading the poles at a rational double point}
\begin{lemma}\label{cub:ade}
At a marked point of type $A_{1,1}$ one has $u=1$.
At types $A_{2,1}$ and $A_{8,3}$ one has $u=0$ and $v>0$.
Consequently, in weight seven, $(e_2,e_3)=(3,6)$ excludes
either of the latter marks. The pair $(4,5)$ excludes the presence
of two $A_{1,1}$ marks together with an $A_{2,1}$ mark.
\end{lemma}
\begin{proof}
In the normal form $XY=T^N$ for $A_{N-1}$, the indicated smooth
branch of weight $a$ can be written
$X=T^a$, $Y=T^{N-a}$, up to interchanging the factors.
Indeed if $T$ has order greater than one on the branch,
one factor, say $X$, is a parameter. Replacing $T$ by $T+\lambda X$
and adjusting $Y$ by $((T+\lambda X)^N-T^N)/X$ makes its order one.
With $T$ a parameter the two orders add to $N$ and give the marking,
as seen in the resolution charts $X=u^j v^{j+1}$, $T=uv$,
$Y=u^{N-j}v^{N-j-1}$. A unit in $X$ is absorbed by inverse
rescalings of $X,Y$.

Use $x=X-T^a$ and $y=Y-T^{N-a}+T^{N-2a}x$. At the generic
point of the curve the surface gives
$y=T^{N-3a}x^2-T^{N-4a}x^3+\cdots$.
Taking $(N,a)=(2,1),(3,1),(9,3)$ in \eqref{cub:orders}
gives $(u,v)=(1,1),(0,1),(0,3)$.
In the last assertion the two simple poles prevent a triple pole
of the degree-four divisor. The $A_{2,1}$ mark accounts for the
whole degree-one divisor $D_3-D_2$ away from $D_2$.
Both assertions now follow from Proposition~\ref{cub:contact}.
\end{proof}

\section{Geometry of quintic surfaces}\label{quintic-geometry}
\subsection{Resolution of quintic surfaces}\label{sec:quintics}
Suppose an integral quintic admits a companion. We have just shown
that $S$ is smooth generically along $C$. Thus $b=4n$ and the
intersection cycle is $5n[C]$, with $n\ge2$ by
\cite[Theorem~1.1]{D}. We place no upper bound on $n$.
On the finite normalization the pullback of the companion
is Cartier with pure support. Every component maps onto $C$, and
there is just one over its generic point. This reduced component is
isomorphic to $C$ by finiteness and smoothness of $C$; the multiplicity
is still $5n$.

We recall the descent used below \cite[Lemma~4.2 and Proposition~4.3]{D}.
At a codimension-one point write $A\subset\bar A$ for the local ring
and its normalization, with conductor $\mathfrak c$. If a unit
$h\in\bar A$ has $h^n\in A$ and residues given by one element of
the residue field of $A$, divide by a lifting unit of $A$ to obtain
$u$ with residues one. Modulo $\mathfrak c$ the element $u-1$ is
nilpotent; the finite binomial expansion of $(1+(u^n-1))^{1/n}$
equals $u$ there, in characteristic zero. Thus $u$, and hence $h$,
belongs to $A$. A section descending in codimension one extends by
$S_2$ on the hypersurface.

\subsubsection{The common numerical pullback}
On the minimal resolution $M$ of the normalization let $D$ be the
strict transform and $X$ the exceptional part of the divisor divided
by $5n$. From now on $X$ may denote this exceptional cycle when the
intersection scheme is not in use. Then $D\simeq C$ and
\[
 D+X\sim_{\QQ}\tfrac45H,\qquad (D+X)E=0
       \quad\text{for every exceptional curve }E .
\]
On normal intermediate models we also pull back a Weil curve
numerically, by solving the same orthogonality equations. The solution
is unique, effective for an effective curve and transitive by negative
definiteness and the signs of the inverse matrix.
If $g$ is the genus of a general plane section after normalization,
adjunction gives
\begin{equation}\label{cost}
 K_MH=2g-7,\quad D^2=16/5+X^2,\qquad
                 -X^2+K_M X=(8g-2)/5 .
\end{equation}
The left side is nonnegative by relative minimality. Thus $g\ge1$.
The gradient bound $r\le13$ follows from \eqref{rformula}.

\subsubsection{Divisorial sheaves and curves}
\begin{lemma}\label{residual-curve}
Let $S$ be an integral quintic, not necessarily normal, and let
$\mathcal M$ be a rank-one maximal Cohen--Macaulay sheaf of degree
$d>0$, where $d$ is the coefficient of $t$ in
$\chi(\mathcal M(t))-\chi(\OO_S(t))$.
If $h^0(\mathcal M)>0$, there is a locally Cohen--Macaulay curve
$B\subset S$ of degree $d$ with
\[
 \mathcal M^\vee=\mathcal I_{B/S},\qquad
 \chi(\mathcal M)=4-d+p_a(B),\qquad
 h^2(\mathcal M)=h^0(\mathcal I_{B/S}(1)).
\]
For $1\le d\le4$ the possible Euler characteristics satisfy
\[
\begin{array}{c|rrrr}
d&1&2&3&4\\\hline
B\text{ planar}&3&2&2&3\\
B\text{ nonplanar}&\text{--}&\le1&\le1&\le1 .
\end{array}
\]
\end{lemma}
\begin{proof}
A nonzero section gives $0\to\OO_S\to\mathcal M\to\mathcal Q\to0$,
where $\mathcal Q$ is Cohen--Macaulay of dimension one by the depth
lemma. Since $S$ is Gorenstein, dualizing identifies
$\mathcal Ext^1_S(\mathcal Q,\OO_S)$ with a quotient $\OO_B$ of
$\OO_S$, and $\mathcal M^\vee$ with its kernel. Indeed
$\mathcal Ext^1_S(\mathcal M,\OO_S)=0$ by local duality.
The ideal $\mathcal M^\vee$ is maximal Cohen--Macaulay, so the
depth lemma makes $B$ locally Cohen--Macaulay. Dualizing the
ideal sequence again and using biduality gives
$\mathcal Q=\omega_B(-1)$ (compare \cite[Proposition~2.6]{HartshorneGD}).
Thus $\deg B=d$, and the two cohomological identities follow from
$\chi(\OO_S)=5$ and $\omega_S=\OO_S(1)$.

For planar curves use the plane genus formula. We give the short
argument in the degrees needed here (compare
\cite{HartshorneGenus}). A degree-one curve is a line
by purity. If $B$ is nonplanar let $h(n)$ be the first difference of
the Hilbert function of its homogeneous coordinate ring. Then
$h(1)=3$. A general linear form is regular, so $h(n)$ dominates
the Hilbert function of the saturated plane section of length $d$.
The latter starts at one and increases strictly up to $d$:
modulo a further regular linear form its first differences are the
Hilbert function of a standard graded Artin algebra. Thus
$h(n)\ge\min(n+1,d)$, giving
$p_a(B)=\sum_{n\ge1}(d-h(n))$. This is at most $-1$ for $d=2$
and at most zero for $d=3$.

For $d=4$ we claim $h(2)\ge4$. Otherwise $h(2)=3$ and a general
plane section is collinear. The three independent quadrics through
$B$ restrict injectively to that plane by nonplanarity, and all
contain the line since $4>2$. Their base locus thus meets a general
plane in dimension at least one, so they have a common surface
component, necessarily a plane. After division their three independent
linear factors vanish together only at a point. Hence $B$ lies
scheme-theoretically in that plane away from a finite set, and
everywhere by purity. This contradiction gives $p_a(B)\le1$.
\end{proof}

Serre duality gives $\chi(\mathcal M)=\chi(\mathcal M^\vee(1))$,
and the latter sheaf has degree $5-d$. If $1\le d\le4$ and
$\chi(\mathcal M)\ge2$, at least one of these dual sheaves has a
section. Its curve in Lemma~\ref{residual-curve} is planar, so the
other sheaf has a section as well. Consequently $\chi(\mathcal M)$
is exactly three for $d=1,4$ and exactly two for $d=2,3$.
The dimensions of sections of the dual pair are $(1,2),(2,1)$ for
$d=1,4$ respectively, and $(1,1)$ for $d=2,3$, by the dimensions
of linear forms vanishing on their planar curves.

\subsubsection{A denominator on every intermediate model}\label{sec:denominator}
Let $Y\to S$ be any normal projective birational model and let
$R_1,\ldots,R_l$ be precisely the curves contracted to points of $C$.
Use numerical intersections on $Y$, and denote the strict transform by
$D$ again. Write $B=-(R_iR_j)$ and $v=(DR_i)$. The comparison of
Cartier divisors on $Y$ gives
\begin{equation}\label{univ}
 D+\sum_i\lambda_iR_i\sim_{\QQ}\tfrac45H,\qquad
 B\lambda=v,\qquad \lambda_i>0.
\end{equation}
Indeed the pullback of the companion has exactly this support. These
identities imply a useful test before computing any singularity graphs.

\begin{proposition}\label{fivepart}
If $A$ is Cartier on $Y$ and $5\nmid AH$, then some $\lambda_i$
has reduced denominator divisible by five. In particular, for
$2\le g\le5$ this holds on every model Gorenstein in a neighbourhood
of the inverse image of $C$, using $A=K_Y$ there. The normalization
cannot be Gorenstein along the lifted curve in this range.
\end{proposition}
\begin{proof}
Intersect \eqref{univ} with $A$. The left side has denominator
dividing the common denominator of the $\lambda_i$. For the canonical
class all intersections on the left are integral before multiplication
by the coefficients if $K_Y$ is Cartier near the indicated curves.
On the right $K_YH=2g-7$ by adjunction along a general section
avoiding the finitely many exceptional images and singular points.
For the finite normalization there are no $R_i$.
\end{proof}
If the only singular curve is a line $B$ and $2\le g\le5$, a
model Gorenstein over $C$ must contract a curve over $C\cap B$.
Otherwise the model agrees with the normalization near those points
by finiteness and normality. Away from $B$ the normalization already
agrees with the hypersurface, contradicting Proposition~\ref{fivepart}.

\subsubsection{A contracted fibre over the double curve}
Three of the nonnormal models below have the same local equation.
We record the two computations that do not depend on the model.
Let $R$ be the fibre parametrized by $v$ over a smooth point
of the centre with base parameter $z$. Suppose the normal surface
has local equation
\[
 W=z^k q(z,v)+t r(z,v,t)=0,\qquad R=(z=t=0),\qquad
 \divi(t)=kR+B',\qquad k\ge1 ,
\]
where $q(0,v)$ is not identically zero. At $y\in R$ write
$d_y=\ord_y q(0,v)$, $l_y=\ord_y(\nabla W|_R)$ and $p_y=(RB')_y$.

\begin{lemma}\label{trace}
In this chart
\begin{equation}\label{residue}
  k c_R(y)+p_y=d_y+(k-1)l_y,\qquad
  0\le p_y\le d_y,\qquad p_y>0\ \Longleftrightarrow\ d_y>0.
\end{equation}
If $k=d_y=1$, there is a local model $ab=t^N$, with $R,B'$
the two axes of $t=0$, and $p_y=1/N$.
\end{lemma}
\begin{proof}
When $k=1$, Lemma~\ref{leading} gives
$\beta_y(t)=d_y-(Z\widetilde R)_y$. When $k>1$, normality makes
$r(0,v,0)$ generically nonzero and its order is $l_y$. The equation
gives $\beta_y(t)=k\beta_y(z)+d_y-l_y$. Apply Lemma~\ref{leading}
to $z$ and to $\divi(t)$ to obtain the same formula
\eqref{residue}. If $d_y=0$ there is no residual germ. Otherwise $B'=(t=q=0)$
with multiplicities, and $\divi(z)\ge R$ cuts it in length $d_y$,
so $0<p_y\le d_y$.
For a simple root with $k=1$, split the nondegenerate pair
$z,q$ with parameter $t$. The remaining function has finite order
$N\ge1$ by normality. In this model the divisor of one coordinate
is $NR$, and its restriction to the opposite axis has order one.
\end{proof}

We also use the following rule for a Cartier divisor $E$ above a
curve with no component equal to $C$. Let $W_G=\divi(G)/(5n)$ as in \eqref{univ}. At a point $p$
of the centre expand $E$ into its horizontal branches $B_j$ and
vertical components $R_i$ with multiplicities $k_i$. In the sum
include every contracted curve over $p$, putting $k_i=0$ for those
outside $E$: even then $ER_i$ need not vanish. Count
horizontal branches with multiplicity, and write $B(j)$ for the
branch of the centre covered by $B_j$ with local degree $d_j$.
Let $\lambda_i$ be the coefficient of $R_i$ in $W_G$, zero for
an unmarked component. Then
\begin{equation}\label{horizontal}
 \sum_j d_j\frac{\ord_p(G|_{B(j)})}{5n}
     =(ED)_p+\sum_i\lambda_i(ER_i).
\end{equation}
Indeed in $EW_G$ the vertical components of $E$ contribute zero
by orthogonality. On the horizontal branches the orders are
computed on their normalizations. Expanding $W_G$ instead gives
the right side. All intersections with common components are
computed by numerical pullback over the full fibre. This is why
the formula also works for a nonreduced exceptional divisor.

A point of multiplicity five would give a cone. Projection from
its vertex would then map $C$ onto a plane quintic by a system of
degree at most four. Thus it remains to consider multiplicity four
before separating normal and nonnormal surfaces.

\subsection{Projection from a quadruple point}\label{sec:multfour}

\begin{theorem}\label{thm:multfour}
An integral quintic with a point $O$ of multiplicity four cannot
carry $C$ as a set-theoretic hypersurface section.
\end{theorem}
\begin{proof}
Assume a companion $G$ of degree $4n$ exists. In coordinates
$[x_0:X]$ centred at $O$ the equation is
$x_0 f_4(X)+f_5(X)=0$ with coprime coefficients. Resolve the
inverse projection $[-f_5:Xf_4]$ by blowing up its base points,
of multiplicities $b_i>0$. In the plane basis of the line $h$
and total exceptional classes $E_i$ write
\[
 H=5h-bE,\quad b^2=20,\qquad D=dh-mE,\qquad
 B_j=k_jh-t_jE .
\]
Here $vE=\sum v_iE_i$, vector products are Euclidean, $D$ is the
strict quartic transform and $B_j$ correspond to the distinct
irreducible factors of $f_4$, of degrees $k_j$ and multiplicities
$u_j$. Indeed $H^2=5$, and projection is an isomorphism over
$f_4\ne0$. In particular $D$ comes from a plane curve and maps
isomorphically to $C$ by finiteness and normality. The planes
through $O$ have residual system $|h|$, so their fixed part
$Y=H-h$ defines the pulled-back ideal of $O$. Thus
$\epsilon=YD=\mathbf1_{O\in C}$ and $d=4-\epsilon$.

Write $U_i$ for the strict exceptional curves, $p_i$ for the
older curves through centre $i$, and put
\[
 P(v)_i=v_i-\sum_{j:\,i\in p_j}v_j,\qquad
 T(v)_i=v_i+\sum_{j\in p_i}T(v)_j .
\]
Thus $vE=\sum T(v)_iU_i$, $w_i=HU_i=P(b)_i$,
$c_i=DU_i=P(m)_i$. The $U_i$ with $w_i>0$ over one proper
centre map with degrees $w_i$ to the same line $L$ through $O$.
The contracted curves are the other $U_i$ and the $B_j$.
By Section~\ref{sec:quintics} we have
\[
 Y=\sum u_jB_j+\sum\beta_iU_i,\qquad
 A=\divi(G)/n-5D=\sum a_j B_j+\sum\lambda_iU_i\sim_{\QQ}4H-5D ,
\]
using pulled-back divisors. Indeed the support of $A$ consists
precisely of contracted curves mapping into $C$.
Comparing coefficients gives
\begin{equation}\label{eq:mfcoeff}
 \beta=T(\textstyle\sum u_jt_j-b),\qquad
 \lambda=T(5m-4b+\textstyle\sum a_jt_j).
\end{equation}
Both vectors are nonnegative and vanish where $w_i>0$, with
$\lambda_i>0$ if $\epsilon\beta_i>0$ or $w_i=0<c_i$. Also $a_j>0$
for $\epsilon=1$ and $a_j=0$ otherwise. Intersections and
adjunction give
\begin{align}
 P(b),P(m)&\ge0,\quad bm=5d-4,\quad
 \sum m_i(m_i-1)=(d-1)(d-2),\label{eq:mfmarks}\\
 5c_i&\le4w_i\quad(w_i>0).\label{eq:mfdic}
\end{align}
Here \eqref{eq:mfdic} follows from $AU_i\ge0$.
In each connected set of contracted $U_i$, take the least
positive cycle $R$ with $RU_i\le0$ on that set. Then $RD\le1$.
Indeed, starting with all ones, increase a coefficient when the
intersection is positive. These steps are bounded by the
coefficients of a general plane through the image, cutting $C$
at most simply there, and by any such cycle.

\subhead{The enumeration}
The program \texttt{quadruple.py} generates $539$ clusters
over a single proper centre. Start with $1\le b_1\le4$ and add
free children or blow up either older corner, once per corner.
A free child adds a leaf, a corner subdivides the edge. Subtract
$b_i$ from every parent's remaining multiplicity and $b_i^2$
from the remaining allowance of $20$. Keep nonnegative balances.
Disjoint free subtrees are unordered. This exhausts the choices by
proximity. For the cycle test $-U_i^2=1+\#\{j:i\in p_j\}$.
List nonnegative $m$ by \eqref{eq:mfmarks}--\eqref{eq:mfdic}
using upper bounds for partial sums. For any irreducible plane
curve of degree $k$ each multiplicity is at most $\max(1,k-1)$.

For $\epsilon=0$ test $\lambda$ alone in \eqref{eq:mfcoeff}.
The lists include no cluster with all $m_i=0$. Four surviving clusters have $\max m_i=1$. Together these cannot give $\sum m_i(m_i-1)=6$. The only other
cluster is the free chain $b=(2,2,2,2,2)$, $m=(2,2,2,1,1)$, forced by
adjunction and using all $20$. Since $HB_j=0$, $2\sum t_{ji}=5k_j$.
Degree four would give $\sum t_{ji}(t_{ji}-1)\ge10>6$.
Thus all factors are conics through the five centres, necessarily
equal by B\'ezout. Comparing classes gives $Y=2B_1$.
The double cover $U_5\to L$ has a single point over $O$.
The contracted chain and $D$ meet $U_5$ at two further points
with distinct images, since $D$ meets $U_3,U_5$ once each
and maps isomorphically to $C$. These are the only zeros on
$U_5$ of the pulled-back $G$. Both fibres are therefore singletons,
giving three branch values, impossible by Riemann--Hurwitz.

For $\epsilon=1$ impose also
\begin{align}
 \sum k_j u_j&=4,\quad \sum k_j a_j=5,\quad
 P(t_j)\ge0,\quad bt_j=5k_j,\label{eq:mfdegree}\\
 \sum_i t_{ji}(t_{ji}-1)&\le(k_j-1)(k_j-2),\quad
 t_jt_l\le k_jk_l\quad(j\ne l),\label{eq:mffactors}\\
 z_j&=3k_j-mt_j\ge0,\qquad \sum u_jz_j+\beta c=1.\label{eq:mfcontact}
\end{align}
These follow from the plane genus bound, $HB_j=0$ and
$z_j=DB_j$. For each factorization enumerate $t_j$ by proximity
and these bounds. On each cluster $\sum u_j(bt_j)=b^2$ by
$w\beta=0$, so its remaining $5k_j-bt_j$ cannot exceed $20-b^2$.
Combine one cluster rooted at the unique double point of the cubic
with a multiset of others, retaining all factor labellings.
Solve $\sum k_ja_j=5$ and $\lambda_i=0$ for $w_i>0$ over
$\QQ$, retaining underdetermined systems until completion, when
none remains. Checking positivity and \eqref{eq:mfcoeff} gives
$19$ labelled lists ($14$ modulo permutations of factors
of equal degree and multiplicity). Here \texttt{describe} checks
the following alternatives on the labelled lists.

In four lists all $a_j$ are integral and each cluster has
$\sum w_i=1$. Thus $5D+A$ is integral and linearly equivalent to
$4H$ by the free plane basis. The corresponding section has power
$G$ up to scalar. Every singular curve is a line over a base
direction by differentiation in $x_0$, with a single branch of
degree one by the condition on $w$. Our section descends to
the normalization by proper birationality. It is a unit over the
generic points of these lines, so descends further by
\cite[Lemma~4.2]{D} and $S_2$. Lifting to a quartic contradicts
\cite[Theorem~1.1]{D}.

In the remaining lists use the cluster of the double point.
If $w_i c_i>0$, every component of $Y$ touching $U_i$ has
multiplicity at least two, so $D\cap U_i$ avoids $Y$.
Consequently
\[
 \frac{\ord_O(G|_L)}n=
 \frac{\sum_j a_jP(t_j)_i+\sum_{l:\,\beta_l>0}\lambda_l U_lU_i}{w_i}
 \qquad(w_i>0)
\]
by restriction to $U_i$, since the numerator counts all zeros
over $O$ divided by $n$. Nine lists give inconsistent values.

In two lists $p_2,p_3,p_4$ are respectively $\{1\},\{2\},\{1\}$,
$w=(0,0,1,2)$, $c=(0,1,0,1)$, $\beta=0$, $\lambda=(1,3,0,0)$.
The disjoint $U_2,U_4$ give distinct points of $C\cap L$ off $O$,
yet $G|_{U_3}$ can vanish off $Y$ only at $U_2$.
One list gives a single $U_1$ with $w_1=3,c_1=2$ and a singleton
fibre over $O$. The zeros off $O$ are precisely $D|_{U_1}$,
with distinct points having distinct images. Two such points
give three totally ramified values, impossible by Riemann--Hurwitz.
One gives tangency to $D$
where the map kills the tangent of $U_1$, contradicting $D\simeq C$.

In the last three lists, with $e_i$ the unit vectors,
\[
 (p_2,p_3,p_4,p_5)=(\{1\},\{1,2\},\{2,3\},\{4\}),\qquad
 w=e_5,\quad c=e_3,\quad\beta=(1,1,1,1,0),\quad
 \lambda=(3,2,6,4,0).
\]
No $B_j$ meets $U_4$ or $U_5$. Thus $U_5\simeq L$ and $G|_L$
vanishes only at $O$. Take plane coordinates $(x,y)$ at the root
and put $R=G(-f_5/f_4,x,y,1)$. Its divisor in this chart is
$n(5D+A-4Y)$. Just before the last blowup $R$ is a unit at
its free centre on $U_4$ and restricts there to a function on
$U_4$ with divisor $2n[U_3\cap U_4]-2n[U_2\cap U_4]$.
Its derivative at the centre is therefore nonzero. Yet
$G(T,0,0,1)$ is constant and both $x,y$ vanish at least twice
on $U_5$ by proximity. Since $-f_5/f_4$ is generically regular
there, $R$ differs from that constant by an element of the
square of the centre ideal, a contradiction.
\end{proof}
Henceforth all multiplicities are at most three.

\section{Normal quintic surfaces}\label{normal-quintics}
\subsection{Normal quintics: numerical constraints}\label{sec:normal}
Let $\pi:M\to S$ be the minimal resolution of a normal quintic
carrying $C$. A mark is a singular point on $C$. At a singularity
$p$ write $g_p=p_g(S,p)$, $N_p$ for the number of exceptional
primes and $Z_p,X_p$ for the local parts of $Z=\pi^*K_S-K_M$
and $X=\pi^*C-D$. Set
\[
 c_p=(Z_p+X_p)D,\qquad M_p=10g_p+Z_p^2+N_p,\qquad
 \delta_p=M_p+6r_p-12c_p .
\]
Off $C$ both $r_p,c_p$ vanish. By \cite[Propositions~8.1, 8.3
and Corollary~8.2]{D}, $\sum c_p=46/5$, $r=\sum r_p\le13$,
and the least common multiple $i$ of the local Cartier indices
satisfies $5\mid i$, $i\ge10$, $iC\sim(4i/5)H$.

\subsubsection{The irregularity}
For the exceptional primes $Q_j$ write $B=(-Q_jQ_k)$, $I=B^{-1}$,
$b_j=-Q_j^2$, $u_j=K_MQ_j\ge0$, $v_j=DQ_j$. Then $Z,X$ have
vectors $z=Iu,Iv$. The inverse is positive on each connected
block by the geometric series in $1-B/t$ for large $t$.
In particular $Z$ contains every block it meets. A smooth curve
through a singularity meets the fibre once on a single component
by restriction of a general plane. We shall use
\begin{equation}\label{norm:common}
 v^tIv=16/5-D^2,\qquad ZD=6+D^2,\qquad
 Z_pD\le g_p,\qquad \sum g_p=5-\chi(\OO_M).
\end{equation}
The first identities follow by adjunction and the last by Leray.
Indeed $H^1(\OO_{Z_p})$ is a quotient of $(R^1\pi_*\OO_M)_p$
by the fibre dimension bound, $\chi(\OO_{Z_p})=0$ by adjunction,
and restriction to $Z_p|_D$ is onto since functions from $\OO_{S,p}$ already surject through $\OO_{C,p}$ onto the finite intersection.

\begin{proposition}\label{ruled}
One has $q(M)=0$.
\end{proposition}
\begin{proof}
Suppose $q>0$. Umezu's theorem excludes general type
\cite{Umezu,Gallardo}. Contract to a minimal model $Y$ and
denote by $m_j$ the successive multiplicities of the plane system
in the reverse blowups. They are positive, since a zero would
leave a contracted $(-1)$-curve by proximity. Thus
$H_Y^2=5+\sum m_j^2$, $K_YH_Y=5-\sum m_j$.
Contracting $D$ requires some $m_j\ge4$.

\subhead{Nonnegative Kodaira dimension}
If $\kappa(Y)=0$, then $q>0$ makes $Y$ abelian or bielliptic,
contrary to the main theorem of Nakamura and Umezu \cite{NU}.

For Kodaira dimension one let $F$ be the elliptic fibre, $a=HF\ge3$
by birationality, and $g$ the base genus. The canonical bundle
formula gives $K_Y\equiv\eta F$ with
$\eta=2g-2+\chi+\sum(1-1/r_j)>0$, where $\chi=\chi(\OO_M)\ge0$
and $r_j$ are multiple-fibre multiplicities.
For $\chi=0$ every reduced fibre is smooth elliptic by the Euler
number. Hurwitz excludes rational multisections, since a degree-$e$
map would have ramification at least $e(1-1/r_j)$ over each
multiple fibre. Thus the only blowup has exceptional curve $D$,
and $K_YH_Y=1$. All $Q_j$ are nonrational. As $K_YZ_Y=1$, exactly
one is horizontal, with $b_j\le u_j\le2$. The only possible
vertical one comes from the fibre through the centre, with $b_j=1$.
Here $K_Y$ has intersection one with the horizontal curve,
and $D$ meets it at most once. Two intersecting vertices would
both have diagonal one, impossible by definiteness. No block
determinant is divisible by five, contrary to $v^tIv=16/5-D^2$.

If $\chi>0$, then $g=q\ge1$ by the elliptic surface formula.
Since $a\eta\ge3$, $D$ survives and is vertical. Thus $a\ge4$,
forcing $g=\chi=\eta=1$. Put $s=5-a\in\{0,1\}$. For $s=1$
the blowup gives a line $L$ in another fibre. For $s=0$ take the
degree-one remainder in the fibre containing $D$. In either case
$K_M\equiv F+sL$, so $H\equiv D+L$ modulo exceptional curves.
The numerical pullback of the line is therefore equivalent to
$H/5$. Its intersection with $\pi^*C$ is $4/5$, whence $DL=0$.
By adjunction $D^2=-2$, $L^2=s-2$. With $l_j=LQ_j$ we get
\[
 (v^tIv,l^tIl,v^tIl)=(26/5,11/5-s,4/5),\qquad
 (z^tv,z^tl,z^tu)=(4,1+s,5+s).
\]
There are at most $11+s$ vertices by $h^{1,1}=12+s$.
Since $ZD=4=\sum g_p$, equality holds pointwise in
\eqref{norm:common}. Every block of $Z$ thus meets $D$, since
$Z_p\ne0$ implies $g_p\ge h^0(\OO_{Z_p})\ge1$.

Here is the exact test in \texttt{irregular.py}.
On $\operatorname{Supp} Z$ partition $5+s=\sum z_ju_j$ over
$u_j>0$, recording $e_j=sl_j\le u_j$ with $\sum z_je_j=2s$.
Take $1\le b_j\le u_j+2$ of the parity of $u_j$, with
$b_j\le u_j$ if $u_j>e_j$ since then $Q_j$ is horizontal.
The other vertices form ADE pieces. For each piece of matrix $A$
and attachment matrix $P\ge0$ its coefficients $A^{-1}P^tz'$
must be integral, where $z'$ denotes the listed coefficients.
Fill $b_jz_j-u_j$ by direct edges and the contributions
$PA^{-1}P^tz'$, increasing entrywise with attachments. Require
positive definiteness. On this support try $v,l$ marking at
most one vertex each per block with the prescribed $z$-products,
requiring $v$ to mark every block. Require nonnegative
remainders in the three inverse products, zero in the last two
for $s=1$ since $l\le u$ then. Of $2994,31$ matrices for $s=1,0$
respectively, only four labelled choices survive, all for $s=0$,
using four vertices with mixed remainder $3/10$. The remaining
ADE rank is at most seven. Some contributing determinant is
divisible by five, forcing $A_4$. Its only possible positive
contribution is $1/5$, leaving $1/10$ in rank at most three
where every positive inverse entry is at least $1/4$.

\subhead{Ruled surfaces}
Let $f$ be the ruling fibre and $d=Hf\ge4$ since $D$ is vertical.
At each contraction the class stays positive on $(-1)$-curves:
any newly created one meets the contracted curve and gains positive
degree. Thus the first blowup in each fibre has multiplicity $<d$
by positivity on both components, and subsequent multiplicities
are no larger by proximity. For base genus $g$, the ruled intersection
form gives $dK_YH_Y=2(g-1)d^2-H_Y^2$, whence
\[
 5d+5=2(g-1)d^2+\sum m_j(d-m_j).
\]
Since $2d^2>5d+5$ and $g>0$, we obtain $g=1$. Now
\eqref{norm:common} gives $6+D^2\le4+g=5$. Thus the fibre containing
$D$ splits. Each component then has degree $<d$ by induction on
blowups, so $d\ge5$. Arrange $m_j\le d/2$: otherwise a proper
centre violates this by proximity. Blow it up first and contract the
other fibre component, replacing $m_j$ by $d-m_j$ and decreasing
the sum. This preserves the displayed identity.
Writing $L=\sum m_j$ gives $Ld/2\le5d+5$ and
$d(L-5)=5+\sum m_j^2$. Thus $6\le L\le12$ and
$d\le(5+L^2)/(L-5)\le41$.

Let $n$ count the blowups with total exceptional basis $E_j$.
Use $(a,c,h)$ for $aC_0+(c+ae)f/2-\sum h_jE_j$, with minimal
section $C_0^2=-e$ and $c+ae$ even. Then $H=(d,L-5,m)$ and
$-1\le e\le(L-5)/d$ by the invariant bound and nefness.
Enumerate $D$ and the vertical exceptional primes by subtracting
subsets of later $E_j$ from a fibre or an $E_i$, requiring the
given degrees and square at most $-2$ for exceptional primes.

For a horizontal exceptional prime $Q=(a,c,h)$,
$0\le h_i\le a$ by proximity, and $HQ=0$ fixes $c$.
Intersecting the minimal section gives $c\ge ae$ unless $Q$
comes from that section. For $e=-1$ use $c\ge0$ by minimality
for sections and adjunction on $Y$ otherwise. By adjunction
$1\le b\le u=\sum h_i-c$, with $u-b$ even and zero for sections.
Choose positive integral horizontal coefficients with
\[
 \sum z_ja_j=Zf=d+2,\quad \sum z_ju_j\le-Z^2=n+5,\quad
 \sum z_jv_j\le6+D^2 .
\]
For $z_j=1$ the equation $ZQ_j=-u_j$ forces $b_j=u_j$ and
an isolated smooth elliptic curve. Then $b_j\le3$ by
Lemma~\ref{elm:cycle}, since the positive powers of its conormal
have vanishing $H^1$ and formal functions gives genus one.

In \texttt{ruled.py} require nonnegative pairwise
intersections, positive definite $B$ and at most one mark per
block. Adjoin vertical primes to fill the horizontal equations
$Bz=u$, allowing at least coefficient one on every neighbour.
On partial lists $Iu$ increases componentwise, so any deficient
horizontal coefficient requires an addition touching its block.
Otherwise add a prime touching the list or $D$, or with $u_j>0$,
since other disjoint blocks affect neither cycle. Require
$u^tIu=n+5$ and \eqref{norm:common} for $v^tIv$. Equality suffices
by negative definiteness on $H^\perp$. Sorting centres of equal multiplicity and identifying permutations of
weighted horizontal primes gives $858$ choices before the block mark
test, $814$ after it and four labelled lists after completion.
Each has a chain $T$ of four $(-2)$-curves with smooth elliptic
ends and rational interior, $Z=2T$ there, and $D$ meeting an
interior curve. A function vanishing at the point induces a
section of $\OO_T(-T)=\omega_T$. On either elliptic end it
vanishes at the attaching point, hence vanishes identically on
the degree-zero interior. This forces order at least two on $D$,
contradicting a general linear form.
\end{proof}

\subsubsection{Rank and sections}
Since $q=0$, compare $1+\sum N_p$ independent classes with
$h^{1,1}=10\chi(\OO_M)-K_M^2$, where $K_M^2=5+\sum Z_p^2$.
Equation~\eqref{norm:common} gives
\begin{equation}\label{ranks}
 \sum g_p\le4,\qquad \sum M_p\le44,\qquad
 \sum\delta_p\le44+6\cdot13-12\cdot46/5=58/5 .
\end{equation}
On a good resolution $M_p=\mu_p-2g_p+b_1(E_{\red})\ge0$
by \cite[pp.~788--789]{KN}, with Milnor number $\mu_p$ and
reduced exceptional divisor $E_{\red}$. Further blowups preserve
$Z_p^2+N_p$. Moreover
\begin{equation}\label{omitted}
 M_p\ge6\quad\text{if }g_p>0.
\end{equation}
For double points Section~\ref{sec:high} gives
$M_p=\sum(3k_j^2-k_j-1+s_j)$ with $s_j\ge0$,
$g_p=\sum\binom{k_j}2$, independently of the mark.
Otherwise perturb to an ordinary triple point. Its smooth cubic
exceptional curve gives genus one and its initial partials a
regular sequence, hence $\mu=8$. Thus its negative Milnor index
$\mu-2g_p$ is six. A negative subspace injects into the original
Milnor lattice since a nearby regular fibre in the original
Milnor ball contains the local smoothing with its pairing, and
is diffeomorphic to the original fibre by boundary transversality
and a path off the discriminant.

On the normal surface put $B'=hC+tH$, $d=4h+5t$, $K_h=5\kappa_h$.
By \eqref{bridge} and periodicity,
$\chi(d,h)=\chi(\OO_S(B'))=5+(d(d-5)-K_h)/10$.
For the bound $U(d,h)$ on $h^0(B')$ take $U(d,h)=0$ if $d<0$,
$U(0,h)=\mathbf1_{i\mid h}$, and otherwise
\[
 U(d,h)=\min\{m_d,U(d-4,h-1)+(\chi(d,h)-\chi(d-4,h-1))_+\},
\]
where $(m_1,\ldots,m_4)=(1,1,1,2)$ and $m_d=\infty$ afterwards.
For $d<5$ sections inject on a smooth plane quintic, whose canonical
conics separate divisors of length at most three, giving these bounds
by Riemann--Roch. Lemma~\ref{restriction} and duality give
\begin{equation}\label{sieve}
 \chi(d,h)\le U(d,h)+U(5-d,-h).
\end{equation}
In addition, if $1\le d\le4$ and $\chi(d,h)\ge2$, Lemma~\ref{residual-curve} forces the indicated planar value and
$U(d,h)\ge m_d$, $U(5-d,-h)\ge m_{5-d}$.

For $j=3,4$, $B'=jH-jC$ and $H-B'$ cannot both be effective.
Indeed, for effective representatives $B_0,E$, lift $B_0+E$ and
$B_0+jC$ to forms $l,R$ of degrees $1,j$. They are coprime since
$E\le jC$ is impossible in a plane. By purity and equal degrees
$V(l,R)=B_0$ as schemes. Write $F=lP+RQ$; cancellation of $[B_0]$
from its intersection cycle with $R$ gives $[V(P,R)]=j[C]$,
contrary to \cite[Theorem~1.1]{D}.
Thus $\chi(3,-3),\chi(4,-4)\le1$ by
Lemma~\ref{residual-curve}. For the numerical tests below we keep
the weaker original bounds on $K_h$:
\begin{equation}\label{smallK}
 K_1=46,\quad K_2=124-10w\ge54,\quad K_3\ge34,\quad K_4\ge26 .
\end{equation}

In fact $\chi(4,-4)\le1$ gives $K_4\ge36$; using $26$
only enlarges the lists.

For $5\mid h$, $i\nmid h$ let $T=hC-(4h/5)H\in\Cl(S)$.
We have $10\mid K_h$ and $h^0(H\pm T)\ge5-K_h/10$, since $T$
is nontrivial of degree zero.
\begin{lemma}\label{torsion-bound}
One has $K_h\ge30$, and $K_h\ge40$ if $T$ has order two or three.
\end{lemma}
\begin{proof}
If both dimensions are at least two, lift the matrix of products
of bases to homogeneous quadrics. Its $2$ by $2$ minors vanish
identically, having degree four and vanishing on the quintic.
Unique factorization writes the matrix as $(u_i v_j)$, where
both families consist of independent linear forms.
If $D_i^+$ and $D_j^-$ are the divisors of the respective sections,
comparison of $D_i^++D_j^-$ with $\divi(u_i)+\divi(v_j)$ gives a
Weil divisor $R=D_i^+-\divi(u_i)=\divi(v_j)-D_j^-$ representing
$T$. Its negative and positive parts lie in the fixed divisors of
the respective plane families. Each is bounded by a line (with
coefficient one by normality) and both vanish if each family has
at least three members. Thus $T\ne0$ implies $K_h\ge30$; equality
forces $T\sim L_1-L_2$ for distinct lines, because $\deg R=0$.
Restrict to a smooth general plane quintic avoiding singular
points and the intersection of the lines. If $mT=0$ with
$m\in\{2,3\}$, this would give $mp\sim mq$ for distinct points
$p,q$ on that plane curve, impossible since its canonical conics
separate every divisor of length $m$ and hence $h^0(mp)=1$ by
Riemann--Roch. This proves the improved bound.
\end{proof}

In Corollary~\ref{lift}, replacing $W$ by $z-W$ allows either sign
of the residue. Five times the sum of lifted bounds exceeds $K_h$
by a nonnegative multiple of ten. We have $K_5\ge30$ since $i\ge10$.
For $w=7$ the identities are
$K_2=54$, $K_3=24+10e_2$, $K_4=-44+10(e_2+e_3)$.

\subsection{Points of geometric genus at most one}\label{sec:lowblock}

\subsubsection{The local calculation}
The local results need no Cartier multiple of the smooth curve.
Suppress $p$ in the notation. A general plane through the point
cuts the curve simply, so the strict curve transform meets a single
exceptional prime $Q_j$ once. Thus $X=B^{-1}e_j$. The exceptional
part of the plane dominates the fundamental cycle, which therefore
has coefficient one at $j$.

\begin{lemma}\label{elm:cycle}
At a normal hypersurface point of genus one, $Z$ on the minimal
resolution is fundamental. Every $0<Y<Z$ has $h^1(\OO_Y)=0$.
For $d=-Z^2$ one has $1\le d\le3$, multiplicity $\max(2,d)$
and $\mm\OO_M=\OO_M(-Z)$ if $d\ge2$.
\end{lemma}
\begin{proof}
Work over an affine neighbourhood. By adjunction $Z$ is integral
anti-nef, positive since the point is not Du Val. We have
$\omega_Z=\OO_Z$ and $h^0(\OO_Z)=h^1(\OO_Z)=1$ by the fibre
dimension bound. For $0<Y<Z$ the kernel of restriction to $Z-Y$
is $\omega_Y=\OO_Y(Y-Z)$. Thus $h^1(\OO_Y)=0$ and
$Y(Z-Y)=2\chi(\OO_Y)\ge2$, excluding anti-nefness.
Taking componentwise minima, which preserve anti-nefness, proves
fundamentality and $\pi_*\OO_M(-Z)=\mm$.

For any line bundle $A$ on $Z$ a nonzero map $I\to A^{-1}$,
with $I=\OO_Z$ or a point ideal, induces
\[
 I\OO_Y\hookrightarrow A^{-1}|_Y\otimes\omega_Y\qquad(0<Y\le Z).
\]
Indeed subtract from $Z$ the generic vanishing orders in the
truncated discrete valuation rings, using full multiplicity for
zero maps. The image vanishes on $Z-Y$ by purity, and factors
injectively through the image $I\OO_Y\subset\OO_Y$ by the
generic calculation and purity. Thus $2\chi(\OO_Y)+\deg_Y A\le1$,
with bound zero for $I=\OO_Z$. By duality, if component degrees
are nonnegative then $H^1(A)=0$ unless $A$ is trivial, and $A$
is generated in degree at least two.

For $L=\OO_Z(-Z)$ apply this to $L^a$, $a>0$. Formal functions
along the cofinal cycles $nZ$ gives $R^1\pi_*\OO_M(-aZ)=0$,
so all sections of $L^a$ lift. Thus $\mm/\mm^2$ surjects onto
$H^0(L)$, giving $d\le3$ and the ideal assertion by generation.
If $d=1$, apply the injection with $A=L^{-1}$ and $I=\OO_Z$.
It forces $Y=Z$, so the section of $L$ cuts a Cartier point
$P$ of length one, smooth on $Z$. Lifts for $L,L^2$ give $zu,z^2$
up to units for parameters $(z,u)$ with $Z=(z=0)$. Thus
$\mm\OO_M=\OO_M(-Z)I_P$. Blowing up $P$ replaces $Z$ by its
pullback plus the new exceptional curve. In either case two general
linear sections now have disjoint strict transforms over the point,
so their local intersection is minus the square of the resulting
fixed divisor, as asserted.
\end{proof}

For $h>0$ let $W_h$ be the least vector in $-hX+\ZZ^N$ with
$BW_h\ge0$. Start with fractional parts and add $e_i$ whenever
$(BW)_i<0$. Nonpositive off-diagonals prevent overshooting any
solution, and a large integral strictly anti-nef translate suffices.
Put $a(h)=2g+W_h^tB(W_h-z)$, $r_0=2c-a(2)/2$.

\begin{lemma}\label{elm:local}
For $g\le1$, with numerical denominator $o$ of $X$ and local
Cartier index $t$ (possibly infinite), one has $t>1$, $o\mid t$
when finite, $t=o$ in genus zero, and
\[
 c_p(h)=a(h)-2g\,\mathbf1_{t\mid h},\qquad r_p\ge r_0 .
\]
\end{lemma}
\begin{proof}
A smooth Cartier curve forces smoothness by embedding dimension,
and Cartier multiples pull back integrally. The bundle $\mathcal L$
of Corollary~\ref{lift} has degrees $BW_h\ge0$ and $q_{W_h}=0$.
Indeed a local function vanishing $h$ times on $C$ has exceptional
part $A$ with $B(A-hX)\ge0$ by the residual strict transform,
hence $A-hX\ge W_h$.
For $g=1$ the preceding vanishing applied to
$\mathcal L|_Z\otimes L^a$, $a>0$, gives
$R^1\pi_*\mathcal L(-Z)=0$. Thus $l_{W_h}=h^1(\mathcal L|_Z)$
is one for trivial restriction and zero otherwise. A trivializing
section lifts and trivializes the bundle near the fibre,
giving Cartierness, and conversely a Cartier equation
gives $W_h=0$ and trivial restriction.

For $g=0$ every positive exceptional cycle $Y$ has $h^1(\OO_Y)=0$.
The same generic argument excludes a nonzero map
$\mathcal L|_Y\to\omega_Y$, since on some subcycle $T$
it would imply $2\chi(\OO_T)+\deg_T\mathcal L\le0$.
Thus $l_{W_h}=0$ by formal functions. If $o\mid h$, component
degrees are zero. Restriction to the fundamental cycle is trivial
by the exponential sequence since degrees detect $H^2$ on the tree
of spheres. Subtracting that cycle preserves nonnegative degrees,
so the generator lifts. The same argument applies at a rational
point to any integral Weil divisor whose numerical pullback is
integral: the pullback line bundle has multidegree zero, a generator
on the fundamental cycle lifts, and its local trivialization makes
the divisor Cartier by pushing down a rational function.
Corollary~\ref{lift} at $h=2$ gives the
order bound.
\end{proof}

\subsubsection{The marked graphs}
\begin{lemma}\label{elm:gap}
For $g\le1$, $M_p\le44$ and $m=M_p-2g$,
\[
 r_0\ge1+g,\qquad c(r_0+m)\le r_0m,\qquad
 \delta_p\ge M_p-3a(2)\ge14g/5 .
\]
\end{lemma}
\begin{proof}
We specify the exact verification in \texttt{low.py}.
Root every Dynkin diagram of rank at most $44$ at each
coefficient-one vertex of its fundamental cycle modulo symmetries.
Compute this cycle by addition from the reduced fibre. Here $z=0$.
In genus one $z_j=1$, $N\le34+d$. A component of positive
arithmetic genus exhausts $Z$ by Lemma~\ref{elm:cycle},
giving $B=(d)$, $z=1$. Otherwise all components are smooth rational,
and for $u_i=b_i-2\ge0$ adjunction gives
\begin{equation}\label{elm:adj}
 \sum u_i z_i=d,\qquad
 \sum_{b\sim i} z_b=2z_i+u_i(z_i-1)
\end{equation}
counting edge multiplicities. A cycle, including a double edge,
forces the reduced fibre to have arithmetic genus at least one,
hence to equal $Z$. Every valency is then two. List weak
compositions of $d$ into $N$ parts starting at the mark, identifying
reversals. This gives $50724$ cycles.

For trees prescribe parent and current coefficients $p,b$, subtree
size $n$ and weight $d'$, initially $0,1,N,d$. Choose
$0\le u\le d'/b$. Split $2b+u(b-1)-p,n-1,d'-ub$ respectively
into child coefficients, sizes and weights, the first two positive,
the third nonnegative. Recurse with parent $b$, sorting whole
subtrees to remove permutations. Of $4886$ trees, $4783$ give
$z$ by addition from $e_j$. All matrices are positive definite
since scaling rows and columns by $z_i$ in genus one gives
connected diagonal dominance with a strict row. Solving $BX=e_j$
and computing $W_1,W_2$ verifies $a(1)=c$ and the inequalities,
using $r_p\ge r_0$.
\end{proof}

\begin{corollary}\label{elm:affine}
In genus one, if $Bz$ is supported on coefficient-one vertices,
the graph is a point, cycle or affine $D,E$ tree.
\end{corollary}
\begin{proof}
In a tree \eqref{elm:adj} gives spectral radius two. A four-armed
star or a path between two trivalent vertices with two leaves
at either end already attains two and cannot be proper. A path
alone is impossible. At one trivalent vertex the arm lengths plus
one have reciprocals summing to one by linearity on each arm,
giving $(3,3,3),(2,4,4),(2,3,6)$.
\end{proof}

\begin{proposition}\label{elm:alternatives}
A normal quintic carrier has a mark of genus at least two.
\end{proposition}
\begin{proof}
Otherwise take $k=0,\ldots,4$ genus-one marks and impose
\begin{equation}\label{elm:budgets}
 \sum r_0\le13,\qquad \sum m\le M_*:=44-2k,\qquad
 \sum c=46/5 .
\end{equation}
For remaining allowances $R,U$ and required correction $V$,
Lemma~\ref{elm:gap} and Cauchy--Schwarz give $V\le RU/(R+U)$,
zero at the origin. There are $482$ Du Val entries with $r_0\le13$,
and $3324$ genus-one entries passing this remainder test for
$M_*=42$. Group the latter by $(r_0,m,c,d,o)$. Take multisets
of $k$ groups, complete by Du Val multisets, then expand each group
occurrence independently. To accelerate \texttt{low.py}, order
groups by $s=M_*^2r_0+169m-(M_*+13)^2c\ge0$ by the same bound.
With $b$ groups left require $bs\le s(R,U,V)$ at the next choice.
The first count below excludes $k=4$.

Put $n=\lcm o_p$, so $5\mid n$ by $\sum c=46/5$ and $n\mid i$.
If $n<i$ then all $W_n=0$ and
$30\le K_n=10\#\{p:g_p=1,\ t_p\nmid n\}\le30$.
By the degree-zero argument $nC-(4n/5)H$ is a difference of lines
up to linear equivalence. Both lines must pass through all three
non-Cartier points. Otherwise a lone line has integral numerical
pullback there, hence positive integral exceptional coefficients,
giving intersection at least one with $C$ instead of $4/5$.
This is impossible, so $n=i\ge10$.

Try every $t_p>1$ with $o_p\mid t_p\mid n$ at genus-one marks.
Compute $K_h=5\sum c_p(h)$ by Lemma~\ref{elm:local} for $1\le h<n$,
requiring \eqref{smallK} and $K_h\ge30$ for $5\mid h$, raised
to $40$ if $2h=n$. Finally test \eqref{sieve} at each such $h$
(including $5\nmid h$) with $0\le d\le4$, $d\equiv-h\bmod5$.
Keeping the weaker bounds first gives
\[
\begin{array}{c|rrrrr}
 k&0&1&2&3&4\\ \hline
 \eqref{elm:budgets}&10709&48892&22270&661&0\\
 \text{indices and bounds}&466&6130&19698&6163&0\\
 \eqref{sieve}&1&219&166&13&0
\end{array}
\]
The residual-curve bounds of Lemma~\ref{residual-curve} leave
$162$ entries, and the order-three bound of Lemma~\ref{torsion-bound}
leaves $103$. We exclude even the larger list.
All $399$ entries surviving the weaker tests have $K_2=54$, hence $w=7$. Reading the contact
orders from $K_3,K_4$ gives
\[
 (e_2,e_3)\in
 \{(1,9),(2,5),(2,6),(2,7),(2,8),(3,4),(3,6),(4,5)\}.
\]
Proposition~\ref{cub:contact} leaves only the last two
($112$ and $3$ labelled entries, respectively).
Every $(3,6)$ entry contains $A_{2,1}$ or $A_{8,3}$ and every
$(4,5)$ contains two $A_{1,1}$ and an $A_{2,1}$, numbering from
a nearer end. Lemma~\ref{cub:ade} excludes both.
\end{proof}

\subsection{Points of geometric genus at least two}\label{sec:high}
On a normal quintic carrier of multiplicity at most three, we show
that if some mark has genus at least two, then one such
mark is triple with a nonreduced tangent cubic. Suppose to the
contrary that all the triple marks of genus at least two have
reduced tangent cubics. We suppress local subscripts when working
at one point. We shall use \eqref{ranks} and the identity
$c_p(2)=4c_p-2r_p$. Thus any upper bound $a(2)$ in
Corollary~\ref{lift} gives $\delta_p\ge M_p-3a(2)$.
We can take lifts of either sign, since $W\mapsto z-W$ preserves
the quadratic expression.

\subsubsection{Double planes}\label{sec:dp}
Write the germ as $y^2=f(x,t)$ with reduced branch. Resolve by
blowing up singular points of the current branch and normalizing.
At the $i$th centre put $k_i=\lfloor\mult_i(f)/2\rfloor$,
using the current equation. In a chart $x=s,t=su,y=s^{k_i}v$
the new branch is $s^{-2k_i}f(s,su)$. Embedded resolution followed
by separation of branch crossings suffices, omitting centres where
the branch is already smooth or absent.
On the final plane write $E_i,E_i^*$ for strict and total exceptional
curves and $j\succ i$ if the $j$th centre was on the strict $E_i$.
Thus $E_i=E_i^*-\sum_{j\succ i}E_j^*$. For the final cover $\pi$
write $T_i=\pi^*E_i^*$ and $s_i=1$ if $E_i$ splits into two
components, zero otherwise. Then
\begin{equation}\label{db:cost}
 Z=\sum(k_i-1)T_i,\qquad g=\sum\binom{k_i}2,\qquad
 M=\sum(3k_i^2-k_i-1+s_i).
\end{equation}
Indeed $dx\wedge dt/y$ gives the first formula. The trace-free
summand of the cover algebra gains $k_i$ times the exceptional
curve on each blowup. The divisor sequences give higher direct
image length $\sum_{j=1}^{k_i}h^1(\OO_{\PP^1}(-j))$, additive by
Leray and normality. Now $T_iT_j=-2\delta_{ij}$ and $N=\sum(1+s_i)$.
These calculations need no mark.

Now suppose the double point is marked. The projected mark is smooth since a vertical direction misses
the tangent cone. Its centres, indicated by $P_i$, are free, and
its strict transform meets only the last exceptional $E_a$,
transversely. At a marked blowup $s$ is a parameter. For the new
equation $W=0$ the old partials become $s^{k_i}W_v$,
$s^{2k_i-1}W_u$, $s^{2k_i-1}(sW_s-uW_u-k_ivW_v)$ on the surface.
Hence $r\ge r_*=\sum k_iP_i$.

On a split $E_i$ the branch cuts twice a divisor of degree
$d_i=k_i-\sum_{j\succ i}k_j\ge0$, by its class $-2\sum k_jE_j^*$.
At contact $2b$ the two sheets restrict locally to $v=\pm u^b$
after removing a unit, so $R_i^+R_i^-=d_i$.
A crossing of split curves avoids the branch, which cannot be
tangent to both. Label the sheets consistently along the tree.
Similarly if $E_a$ splits, the mark meets just one sheet, since
a transverse arc through a branch tangency would not lift.
The $T_i$ span the invariant space, including the ramified vertices.
The differences $\Delta_i=R_i^+-R_i^-$ give the orthogonal
complement, with negative intersection matrix
$2L=2(-E_iE_j)_{\rm split}+4\diag(d_i)$.
Let $A$ be the connected split component containing $a$ and
$w=L_A^{-1}e_a$, taking $A$ empty and $w=0$ if $E_a$ does not split.
Extend vectors by zero. Orthogonal projection gives
\begin{equation}\label{db:corr}
 X=\tfrac12\Big(\sum P_jT_j+\sum w_i\Delta_i\Big),\qquad
 c=\sum (k_j-\tfrac12)P_j+w_a/2.
\end{equation}

Group $A$ with the outside centres $H$ proximate to it, giving
$U=A\cup H$. Count all other centres singly, dropping $s_i$
outside $A$. With $\phi_j(v)=v_j-\sum_{i:\,j\succ i}v_i$ we have
\[
 w^tLw=\sum_U\phi_j(w)^2+2\sum_A d_iw_i^2=w_a,\quad
 \sum P_j\phi_j(w)=w_a,\qquad \sum k_j\phi_j(w)=\sum_A d_iw_i .
\]
These follow by expansion in total transforms. Each group contributes
nonnegatively to $M+6r_*-12c-2g$, even without a genus bound.
Indeed a singleton gives $2k^2-1-6(k-1)P\ge1$. On $U$ completing
squares gives
\[
 \tfrac12\sum_U k_j^2-|H|-\tfrac34\sum_A d_i
 +6\sum_U(\phi_j(w)-P_j+k_j/2)^2+12\sum_A d_i(w_i-1/4)^2 .
\]
Since $\sum_A d_i+\sum_H k_j+|A|-1\le\sum_A k_i$ by connectivity,
the first three terms are at least
$\sum_A k_i(2k_i-3)/4+3(|A|-1)/4+\sum_H(2k_j^2+3k_j-4)/4$.
Only a single split vertex of weight one needs checking.
For $d=0$ the original expression suffices, and for $d=1$ we have
$L=(3)$ and equality.

\subhead{Integral lifts}\label{sec:blocks}
The relation $2R_i^+=T_i-\sum_{j\succ i}T_j+\Delta_i$ separates
the sublattice generated by $T_j$ and $R_i^+$ ($i\in A$) into the
same groups. In a group of genus $p$, subtract $\sum y_i R_i^+$
from $hX$ and adjust the $T_j$ coefficients to be nearest those
of $Z/2$. Corollary~\ref{lift} gives the upper contribution
\[
 2p+\tfrac12\left((hw-y)^tL(hw-y)+
  \sum_j\big(\epsilon_j-(k_j-1)^2\big)\right),\qquad
 \epsilon_j=(hP_j-\phi_j(y)-k_j+1)\bmod2 .
\]
Here $y$ is integral on $A$ and zero elsewhere. Minimize over
coordinatewise floors and ceilings of $hw$, first
reducing $h$ modulo any $b$ with $bw$ integral and $bP-\phi(bw)$
even, which makes $bX$ integral in the chosen sublattice.
This uses no assumption on the Cartier index.

A marked singleton of weight one has the numerical data of $A_1$;
an unmarked one can be omitted. If the oldest vertex of $A$ has weight one, the
inequalities $d_i\ge0$ force a chain of $s$ split vertices ending
with $d=1$ or with one outside child. Its lattice is $A_{2s}$ or
$A_{2s+1}$. Indeed join the two chains of sheets directly or through
the child's total pullback. The generators above give these chains
of $(-2)$-vectors and the marked functional takes value one only
on the $j$th sheet from one end, where $j$ is the marked path
length in $A$. Thus the Du Val formula supplies a lift and $r_*=j$.

For positive genus \texttt{audit\_high.py} starts $A$ at weight
two or three, since $g\le4$. Each child consumes its weight from
each parent in $A$, leaving $d_i$ unused. Generate children breadth first at their youngest selected parent,
with single-parent selected children before outside siblings.
An outside child cannot subdivide an edge joining two selected
vertices: it would disconnect the selected tree permanently.
Every vertex of $A$ except the oldest has one or two earlier parents
in $A$, the younger proximate to the older if both occur. Indeed
reversing the blowups deletes leaves or suppresses subdivisions,
preserving connectivity of the remaining selected vertices.
An unselected second parent has zero $w,y$ coordinates; its
omission from the parent set does not alter the formulas, since
every centre proximate to $A$ is retained in $U$. Require the final
split tree and try each $a$ whose path back to the oldest uses
single selected parents. Indeed the projected mark gives a free
chain. Reverse to the birth of $a$: if older selected vertices
remain, its unique parent must be selected by connectivity.
Repeating gives a terminal interval of marked centres in $A$;
none in $H$ is marked.

For the local lower bound on a double, it suffices to test groups
with $M\le44$, $r_*\le13$, $c\le46/5$ and
$\delta_*=M+6r_*-12c\le58/5$. Indeed the first three quantities
have nonnegative summands, and a group exceeding the last threshold
already proves the bound by the preceding squares. Likewise, for
a genus-two reduced triple we may discard larger gaps when proving
the minimum seven below. These local lower bounds do not assume
uniqueness of a high-genus mark. A mark of genus at least three
leaves at most one unit of genus elsewhere. A genus-one group at a double of higher genus
must leave $M\ge9$ for the others. Including singletons on and
off the mark, even retaining the unmarked weight-three singleton,
the counts for genera $1,2,3,4$ are $800,202,7,0$, with respective
minima $14/5,20/3,138/13$ in the nonempty lists.
Thus a double of genus at least two costs $\delta\ge29/5$, as only
one group can contain $A$ and a genus-one singleton costs at least
three. Equality in genus two requires the unique pair with
$(M,r_*,c)=(19,4,31/10)$ in total. Two such doubles would leave
Du Val correction $3$ with $M\le6$, $r\le5$, contrary to the
bound $30/11$ of Lemma~\ref{elm:gap} and concavity of $Mr/(M+r)$.

\subsubsection{Successive triple points}\label{sec:redcubic}
Blow up a triple point of genus $g\ge2$ with reduced exceptional
cubic $E$. The blowup is a hypersurface smooth off finitely many
points near $E$, hence normal. Formal functions gives a genus
drop of one, since $h^1(\OO_E)=1$ and $h^1(\OO_E(j))=0$ for
$j>0$. A node gives at worst a rational double point by quadratic
rank. Thus $E$ is cuspidal, a conic with its tangent line, or
three concurrent lines, with a unique singular point $p$ carrying
all residual genus. In the first two cases $p$ is double.
In the third it is triple with reduced tangent cubic. Indeed a
quadratic term would be divisible by the exceptional parameter.
Rank one would leave after splitting a plane cubic initial form
with three distinct factors, giving $D_4$, and higher rank also
gives genus zero. The restriction to the old plane has three
distinct factors.

For $a$ components of $E$ the increment of $M$ is $7+a$ by
adjunction, since $E^2=-3$ and the relative canonical divisor is
$-E$. The gradient drops by at least two along the mark as follows
by differentiating the chart equation $t^3W(t,u,v)$ in the old
coordinates. A mark missing $p$ has residual $c=r=0$.
If $g\ge3$, it must pass through $p$. Indeed $M\ge24$, since
a residual double costs at least eighteen by \eqref{db:cost},
and a residual triple contributes at least eight plus six by
\eqref{omitted}. If the mark meets a smooth point of $E$ its discrepancy
coefficient is one and the marked inverse diagonal is at most
one. The total pullback of $E$ solves the positive matrix with
right side the plane degrees on its components and zero elsewhere,
and the inverse is nonnegative. Thus missing $p$ would give
$\delta\ge24+12-24>58/5$, with all other marks of genus at most one.

\subhead{The last triple point of genus two}\label{spl}
On the minimal resolution of its residual genus-one point write
the pullback of $E$ as $R+Y$, with strict components $R_j$ of
plane degree $e_j$ and $R=\sum R_j$. Write $z$ for the residual
negative discrepancy. Since $Y$ is nonzero and anti-nef,
$Y\ge z$ by Lemma~\ref{elm:cycle}. Adjunction gives
\[
 2p_a(R_j)-2=-R_j(Y+z)-\sum_{k\ne j}R_jR_k .
\]
Each $R_jz\ge1$, so the curves are smooth rational, disjoint and
$R_jY=R_jz=1$. Thus $Y(Y-z)=-R(Y-z)=0$ while $z(Y-z)\le0$,
forcing $Y=z$ by negative definiteness. Consequently
$-z^2=a$, $R_j^2=-1-e_j$, and the residual positive matrix
$B_0$ satisfies $B_0z=$ the vector of attachment counts.

By Corollary~\ref{elm:affine} take a single vertex of diagonal
$a$, or a cycle or affine $D,E$ tree with diagonal two plus
the attachment counts. Try every multiset of $a$ attachments on
vertices of coefficient one in $z$, distinguishing the conic and
rotating cycles to start at an attachment. For residual rank $N$
the full discrepancy vector is $(2z,1,\ldots,1)$ and $M=17+N$.
Try marks on a cubic component or a coefficient-one vertex of $z$,
since the total pullback meets the mark once. For the full
positive matrix $B$ and marked vertex $j$, use $X=B^{-1}e_j$,
$c=X_j+Z_j$ and $a(h)=2g+W^tB(W-Z)$ with $W$ the least
vector in $-hX+\ZZ^{\dim B}$ satisfying $BW\ge0$, by addition as in
Lemma~\ref{elm:local}. Take $r_*=\max(2c-a(2)/2,2)$, increasing
the second argument to four on the residual graph by
Lemma~\ref{elm:gap}. Under the individual bounds above,
\texttt{audit\_high.py} gives
$82$ cuspidal and $1699$ reducible choices with minimum
$\delta_*$ respectively eight and seven.

\subhead{Earlier concurrent triples}\label{sec:redhigher}\label{concurrent}
Each preceding blowup with three concurrent lines adds three
$(-2)$-vertices. Indeed the old directions cut the next cubic in
three distinct smooth points, giving $e_j$ transverse attachments
to a component of degree $e_j$. The pullback of the old cubic is
its three disjoint transforms plus the next cubic, giving the
stated squares. Thus for total genus $g=3,4$ and final triple
of genus two the discrepancy coefficients are $gz$ on the residual
graph and $g-1,\ldots,1$ on successive cubic layers from inside out.
We have $M=17+N+10(g-2)$. Test every mark as above, also allowing
the intermediate layers. Only the outermost is excluded since
the mark passes through the first residual point and is transverse
to the first exceptional plane. With $M\le44$,
\texttt{audit\_high.py} gives
\[
\begin{array}{c|rrr}
g&\text{graphs}&\text{placements}&\min(M-3a(2))\\\hline
3&1830&23165&62/5\\
4&282&2830&232/13
\end{array}
\]
Both minima exceed $58/5$.

\subsubsection{A residual double point of genus at least two}\label{tangent}
There are now $b=1$ or $2$ successive triple blowups, the last
with cuspidal or tangent line--conic cubic $E$. For $b=2$ the
first has three concurrent lines. Denote the residual double point
by $p$ and the strict mark by $D'$. Eliminate the three outer
vertices if present. Each contributes $1/2$ on the corresponding
diagonal in the Schur complement subtraction. Thus the resulting
negative intersection matrix of $E$ has row sums $e_j/b$.
The discrepancy contribution to $c$ is $b$ since the mark crosses
each exceptional plane once. The remaining increment is the inverse
quadratic form on the vector $(D'E_j)$ of numerical intersections.

For a cusp this gives increments $(10b-2,2b,4b/3)$
in $(M,r_*,c)$. Thus for $b=2$ the increment
in $\delta_*$ is ten, and the residual double adds at least four,
even if missed. For $b=1$ the step is numerically the genus-one
entry of matrix $(3)$. Indeed for $u=h\bmod3$ one can add $u/3$
times the total pullback of $E$ to a residual lift of
positive sign (replace $W$ by $z-W$ if necessary), by
orthogonality and $D'E=1$. The additional upper correction is
$2-u(3-u)/3$. A missed residual double costs eighteen, so we
include this case with the marked doubles below.

In the line--conic case write $E=E_1+E_2$ in order of degree.
If the mark misses $p$, then $c\le2b$ by the row sums and
nonnegative inverse, so $\delta\ge10b-1+18+12b-24b>58/5$.
At $p$ complete the square preserving the exceptional parameter
$t$, obtaining $y^2=f(x,t)$ with $f(x,0)=x^4$. The branch has
multiplicity four. Lower multiplicity gives quadratic rank at
least two or a cubic initial form. A simple factor of the latter
can be straightened, leaving a Weierstrass quadratic and hence
type $D$ after completing its square. A pure cube is proportional
to $t^3$, giving $E_6$ by the weighted normal form.

The two branches over $t=0$ meet opposite unramified sheets
of the first exceptional curve after the first double-plane step
($k_1=2$), away from later centres and the projected mark,
on which $t$ is a parameter. Put $\rho=(L^{-1})_{11}$ if the
first vertex splits and zero otherwise. Put $\sigma=\pm w_1$,
the sign according to the sheet of $E_1$. The two exceptional
pullbacks have invariant part $T_1/2$ and opposite anti-invariant
parts given by the first inverse column as in \eqref{db:corr}.
Hence $E_1E_2=(1-\rho)/2$ and $D'E_1=(1+\sigma)/2$.
In particular $0\le\rho\le1$ and $|\sigma|\le1$.
After elimination the negative matrix is
\[
 b^{-1}\diag(1,2)+\tfrac{1-\rho}2
       \begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Projection in the orthogonal basis $E,2E_1-E_2$ now gives
\[
 c-c_p=\frac{4b}3+\frac{(1+3\sigma)^2}{6(4/b+3-3\rho)},\quad
 \delta-\delta_p\ge6b-1-\frac{2(1+3\sigma)^2}{4/b+3-3\rho},
\]
using increments $10b-1$ in $M$ and at least $2b$ in $r$.

If $1\in A$, all marked centres are in $U$. Generate $U$ starting
at weight two, with genus at most $4-b$, $M\le45-10b$,
$r_*\le13-2b$, and gap $\delta_*\le58/5+3$ or $58/5+5$
for $b=1,2$ respectively by the last inequality. Add unmarked
weight-two singletons to reach residual genus between two and
$4-b$. Testing both signs gives no choices for $b=2$ and three
for $b=1$, of minimum gap eleven.

Otherwise $\sigma=0$, excluding $b=2$ immediately. For $b=1$
a nonsplit first vertex adds $19/14$ to $c_p$ and at least
$33/7$ to $\delta_p$. Starting the double-plane lists with the
marked weight-two singleton gives six choices of minimum gap
$368/35$. In both finite tests \texttt{audit\_high.py} finds
no Du Val completion to $\sum c=46/5$ within the remaining
$M,r_*$ bounds. No genus-one mark fits by Lemma~\ref{elm:gap}.

Finally a split first vertex outside $A$ adds a further unit
to the singleton cost, and the blowup adds at least $9/2$.
Above $29/5+1+9/2$ there is room for less than one unit.
The next positive-genus centre must be marked of weight two:
an unmarked singleton costs at least nine, and if the first such
remaining centre belongs to $U$ it is the oldest vertex of $A$,
by nonincreasing weights along selected parent edges. No intervening
weight-one singleton fits, and a split group starting with weight
one cannot contain a later weight-two centre. Thus the second centre consumes the
entire first capacity and the edge cannot be subdivided.
It is nonsplit, since otherwise it either joins the first vertex
to $A$ or costs another unit. Hence $\rho=1/2$, both marked
singletons cost at least three before the extra unit, and
$\delta\ge7+5-2/(7-3/2)=128/11>58/5$.

\subsubsection{The contact test}\label{sec:shortfilter}
The remaining cases are a double of genus at least two, possibly
after a cuspidal blowup, or a triple of genus two. Uniqueness
follows from the minima $29/5$ and seven and the equality test
for two doubles. Add genus-one entries from Lemma~\ref{elm:gap}
up to total genus four, counting the possible cuspidal step as
one entry. Use their upper corrections, and complete to
$\sum c=46/5$ with Du Val entries, including the weight-one
groups, within $\sum M\le44$, $\sum r_*\le13$, $\sum\delta_*\le58/5$. The point of genus at least two already
contributes $M\ge18$ and $\delta\ge29/5$, so the additional
genus-one entries have $M\le26$ and $\delta\le6$.
\texttt{audit\_high.py} compares inverse columns and least lifts
with \texttt{low.py} at $h=2,3,4,5,15,30$. The $224$ labelled
genus-one entries give $200$ numerical signatures; there are $482$
Du Val labels. For doubles take at most one positive-genus split
block and multisets of singleton centres, auxiliary genus-one labels
and Du Val labels. A weight-one split block uses its type $A$ label.

For $P_h$ equal to five times the sum of the indicated upper
corrections, \texttt{audit\_high.py} requires $P_5\ge30$ and tries
$K_h\in P_h-10\ZZ_{\ge0}$ for $h=2,3,4$ with respective minima
$54,34,26$. Compute
\[
 10w=124-K_2,\qquad 10e_2=K_3-234+30w,\qquad
 10(e_2+e_3)=K_4-376+60w .
\]
Require $0\le e_2\le e_3$ and at $w=7$ apply
Proposition~\ref{cub:contact} and Lemma~\ref{cub:ade}.
For triples all Du Val entries are genuine. For doubles use
only that two $A_{2,1}$ entries imply at least one genuine mark,
since at most one can arise from the split component $A$.
The counts of labelled lists are
\[
\begin{array}{l|rrr}
 &\text{completions}&\text{after bounds}&\text{after contact}\\\hline
 \text{double, including residual}&747&681&2\\
 \text{cuspidal triple of genus two}&180&173&0\\
 \text{reducible cubic at genus two}&840&715&0
\end{array}
\]
Both remaining lists have $(K_2,K_3,K_4)=(54,54,46)$, hence
$(w,e_2,e_3)=(7,3,6)$, with one $A_{5,1}$ and one $A_{2,1}$.
The same lifts give $P_{30}=20$ and $P_{15}=30$.
The degree-zero bound forces $i\mid30$ and the order-two bound
then forces $i\mid15$. Since a genuine $A_{5,1}$ has index six
by Lemma~\ref{elm:local}, it must come from $A$. Thus $A_{2,1}$
is genuine, contradicting $D_3=2D_2$ by Lemma~\ref{cub:ade}.
This proves the asserted reduction.

\subsection{Triple points with nonreduced tangent cones}\label{tpl:sec}
\begin{proposition}\label{tpl:prop}
An integral normal quintic carrier of multiplicity at most three
has no triple mark of genus at least two with nonreduced tangent cubic.
\end{proposition}
At such a triple mark $O=[1:0:0:0]$ write the equation
$w^2x^2\ell+wF_4+F_5=0$, with $\ell=x$ or $y$.
Every line $T$ on $S$ has $CT=4/5$, so all contacts are at
singularities. We use \eqref{ranks}, Lemma~\ref{elm:gap} and
the double point bounds also for residual germs. To clarify the
order of the argument, a mark of genus at least three leaves at most
one unit of genus. For two genus-two marks use first the local lower
bounds: $29/5$ for a double, seven for a reduced triple, $73/10$
at a smooth or Du Val crossing and $56/5$ at a nonrational crossing
in the case $2A+R$ below. The weighted case has genus at least three;
the triple line precludes any second triple by the joining line. In particular,
if all gaps are nonnegative and one exceeds $28/5$, then $r=13$
and $w=7$ in the filtration. In this case
\begin{equation}\label{tpl:contact}
                 K_3>44\quad\text{or}\quad K_4>56 ,
\end{equation}
by \eqref{smallK} and Proposition~\ref{cub:contact}, since otherwise
$e_2\le2$ and $7\le e_2+e_3\le10$.

\subsubsection{A nonnormal first blowup}\label{tpl:weighted}
This occurs exactly when $F_4=xA$, by the Jacobian criterion on
the repeated line. Put $B=F_5$ and use the model
\[
 Y=(\ell u^2+uA+B=0)\subset\PP(1,1,1,2),\qquad
 u=xw,\quad [w:x:y:z]=[u:x^2:xy:xz].
\]
Write $E=(x=0)$, $h=[E]$ and use subscript zero for restriction
to $x=0$. The vertex $R$ is $A_1$ since one can solve for $\ell$
on the cover. The bases $u=0$ on $E$ are the roots of $B_0\ne0$
of multiplicities $s$. Call a root common if $A_0$ vanishes there.
All bases are smooth. Indeed at repeated common roots $B_x$ is
a unit, else the corresponding line on $S$ is singular throughout.
Every component of $E$ contains a base by ampleness. Off $E$ the
map is an isomorphism, proving normality. We have $K_Y=0$,
$h^2=5/2$, $\chi(\OO_Y)=2$ by weighted adjunction and the
quintic cover $u=t^2$ (the invariant canonical forms correspond
to odd linear forms in $t$).

Let $W$ be the graph over $Y$, $\Gamma$ the strict transform of
$E$, $T=\sum sF$ the base divisor, $F$ the reduced curve over a
root. The ideal is maximal at simple roots. At repeated roots
it is $(u,v^s)$ for a common root and $(x,v^s)$ otherwise,
with $v$ a direction parameter. Thus $F^2=-1/s$ by $s$ free
blowups followed by contraction of the first $s-1$ curves.
For $s>1$ the chain point $ab=v^s$ lies over $O$ precisely in
the common case, as seen from $[u:x]$. Each $F$ maps birationally
to the corresponding line. The graph contracts only $\Gamma$
and is an isomorphism off it by normality. Since $x$ has order
$s$ along $F$, we have
$\Gamma\sim_{\QQ} h-T$, $H=2h-T$, $K_W\sim T$.
Thus the negative discrepancy is $2\Gamma$ of square $-10$.
Leray gives $g_O=3+\sum_{q\mapsto O}g_q$ since $\chi(\OO_W)=2$.
Counting the $e$ components and $R$ gives
$M_O=21+e+\sum_{q\mapsto O,\ q\ne R}M_q$. All remaining genera
are at most one.

Write $E=\sum m_iE_i$, $b_i=2hE_i$ and use $D$ for the image
of the mark on each model. On $W$ write $5C^*=5D+\sum m_i\lambda_i\Gamma_i$.
At each base put $a_i=(E_i\cdot(u=0))_{\rm loc}$ and let $j$
be the total order of the base ideal on the normalized mark.
Pushing forward and comparing the exceptional coefficients gives
\begin{equation}\label{tpl:w2}
 5D+\sum m_i\lambda_iE_i\sim_{\QQ}8h,\qquad
 \sum m_i a_i=s,\qquad
 4s-5j=\sum m_i a_i\lambda_i>0.
\end{equation}
At simple bases compare ordinary multiplicities. At repeated
common bases the valuation has weights $(s,1)$ on $(u,v)$ and
$a_i\le s$. At noncommon bases only one simple component occurs.
For $D$ the sum of multiplicities along the free chain equals
$j$ by successive division of the base ideal. At a repeated
noncommon root write $u=\alpha x+\beta v^s$ with $\beta$ a unit.
The only chain point on the radial line is $[u:x]=[\alpha(0):1]$.
Off $O$ any contact there must be at this point, since at a smooth point
local intersection would be at least one, whereas $CT=4/5$.
Thus $x$ has order $j$ there.

Put $k=\ord_O(x|_C)$ in $w=1$. The weight-two system loses
$\min(k,2)$ at $O$, so $2hD=8-\min(k,2)$ and $\sum j=2hD-4$.
If $k=1$, then $\ell=y$ and $D$ reaches $R$, meeting the simple
component there with intersection $1/2$ and the resolved exceptional
curve once ($x/\sqrt{xw}$ has order one after quadratic base change).
Thus $r_O=2$ by the smooth tangent direction and
$c_O=3/2+\lambda/10$. Here $\sum m_ib_i\lambda_i=5$,
so $\lambda\le5/2$ unless this component is vertical. Then its
root is common of contact zero, hence simple since the remaining
roots supply three contacts by \eqref{tpl:w2}. Thus $\lambda=4$,
$e\ge2$. Both bounds give $\delta_O>58/5$.

Hence $k\ge2$, $\sum j=2$, $\sum m_i b_i\lambda_i=10$.
Now $P=D\cap\Gamma$ avoids $R$. Put $d_i=D\Gamma_i$,
$L=\sum m_i d_i\lambda_i$. Then
\begin{equation}\label{tpl:w3}
 \sum m_i d_i=1,\qquad c_O=2+L/5+c_P,\qquad r_O\ge3+r_P .
\end{equation}
Use $H=h+\Gamma$, transitivity, and differentiate the equation
in $U,v$ after $x=t^2U,y=tv,z=t$ and division by $t^5$,
interchanging $y,z$ as necessary. For $k>2$ the base reached
from $O$ has orders $(k-1,k-2)$ on $(x,u)$. It is common
since otherwise $uA$ alone has lowest order ($s>j\ge k-2$).
Each common line is smooth on $S$ off $O$ by the base derivatives,
so this root has $j=k-2$ and every other common root has $j=0$.

A root contributes $g(s,j)=s-1+6\min(j,s-j)-12j(s-j)/s$
by the chain table. Indeed one factor in $ab=v^s$ has order
$j$ for $j>0$, giving an end for $j=1$ and forcing $v$ to be
a parameter for $1<j<s$. Include this cost just once if $P$
is over the base. Thus
\begin{equation}\label{tpl:w4}
 12L/5\ge17/5+e+\sum g(s,j)+N',
\end{equation}
where $N'$ may include the gap at a nonbase $P$ and other
unmarked costs beyond $R$. The section at such a $P$ has order
at most three for $\ell=y$ by the $u^2$ coefficient. For $\ell=x$
we check this before using its gap.

\subhead{Vertical components}
An integral $E$ gives $\lambda=2$, $(s,j)=(5,2)$, violating
\eqref{tpl:w4} (for $\ell=x$ the nonbase graph is smooth).
Consider all $\ell=x$ cases with verticals together with the
case $\ell=y$ of component degrees $(1,4)$. Write $E=Z+\sum p_i V_i$ with $V_i$ vertical lines.
For $\ell=x$ cancel the common factors in $uA_0+B_0$ to get $Z$,
with $p_i=\min(s_i,\ord_i A_0)$, omitting $Z$ if $A_0=0$.
For $\ell=y$ take $V=(y=0)$ on $E$ and $Z$ the quartic.
Put $b=4-\lambda_Z$ (use $\lambda_Z=0$ if absent),
$H_i=1/2-V_i^2$ on $Y$. Vertical pairs meet with multiplicity
$1/2$ at $R$. By \eqref{tpl:w2}, with $\beta_i=bs_i-5j_i$,
\begin{equation}\label{tpl:w5}
 p_i(\lambda_i-\lambda_Z)=\beta_i,\quad
 \sum\beta_i=5b-10,\quad 5DV_i=7-2b+\beta_i H_i.
\end{equation}
For $\ell=x$, $1\le p_iH_i\le2$ with equality on the right if
$\ord_i A_0\ne s_i$. Indeed $p_iH_i=ZV_i+(\sum p_i-1)/2$.
When present, the cancelled graph on the cover at $R$ cuts the lifted
line in order $3-\sum p_i$ if $\ord_i A_0\le s_i$, else
$5-\sum p_i$. The finite contribution is respectively one,
at most one, or zero as $\ord_i A_0$ is less than, equal to,
or greater than $s_i$, by the linear equation in $u$.
In the equality case a base parameter cuts the graph simply
and its divisor contains the vertical, giving the upper bound by
numerical pullback even at a singular point.
For $\ell=y$ we have $H_i=ZV_i>0$.

There is just one vertical. Indeed for $\ell=x$, $b\ge0$ forces
$5DV_i\ge7-b>0$ whenever $j_i=0$, and only the branch from
$O$ meets any vertical. If $b<0$, no noncommon roots occur
by \eqref{tpl:w2} and $j_i=2$ forces $p_i\ge3$ by positivity,
exhausting the degree of $A_0$ (if $A_0=0$ then $b=4$).
Drop the index $i$. Now $b(5-s)=5(2-j)$.
For $j=0$ the intersection forces $k=2$ and $pDV\le1$.
Here $s=1,2$. At $s=2$ we have $pH\ge1$ also for the quartic
by the smooth base, so $5pDV\ge p/3+20/3$. At $s=1$ the
coefficients are $4,3/2$, treated below. The vertical is then
simple and for $\ell=x$ its intersections with the graph
away from the quotient vertex $R$ are nodal.

For $j>0$, $DV=1$ since the direction parameter must have
order one to cancel $B_x\,x$ of order $j+1$. For $j=1$ only
$s=2,3$ are possible. The first gives $5DV<5$, the second
requires $H=6/5$, impossible for $\ell=x$ by the bounds above.
For $j=2$, $s<5$ gives $b=0$, $H=1/5$, also impossible since
$p\le3$ and positivity requires $p\ge3$.
In the remaining pairs $(j,s)=(1,3),(2,5)$ cancellation forces
$\ord A_0=1$ at the root. Thus $p=1$, $H=2$ for the graph and
$H=1+1/a$ for the quartic. Indeed the latter cuts the vertical
in two distinct simple roots, the base and an unmarked node of
the section with surface type $A_{a-1}$, allowing $a=1$.
A nodal section has local equation $uv=x^a$ by splitting with
parameter $x$, hence intersection $1/a$. Take $a=1$ also for
the graph. At $(1,3)$ this requires $a=5$ and \eqref{tpl:w4}
gives $L\ge13/3>4$. At $(2,5)$ we have $d_V=1-2/5$ by
$F^2=-1/5$, so
$L=2b-2=2+4a/(3a+5)<35/12+5(a-1)/12$,
again violating \eqref{tpl:w4}.

\subhead{Split quadratics}
The remaining factor degrees of $yu^2+A_0u+B_0$ are $(3,2)$
or $(1,2,2)$. For $y(u+Q_2)^2$ all roots are common and one
has $j=2$, $s\ge3$. A simple root of $Q_2$ there would force
the horizontal coefficient four at the other root. At a double
root the square has order at least four, contradicting the cubic
order of $B_x\,x$. Hence all factors are distinct. Orthogonality
and $\Gamma\Gamma_i=-b_i/2$ give
\[
 5d_i=b_i\lambda_i/2+\sum_{h\ne i}(\lambda_i-\lambda_h)
 \Gamma_i\Gamma_h,\qquad L\le10\sum d_i^2/b_i
\]
by multiplication by $\lambda_i$, summation and Cauchy--Schwarz.
The rows $(a_i)$ sum to the degree vector. At a common root
with $j>0$, $d_i=q_i-ja_i/s$, where the local intersections
$q_i$ on $Y$ sum to $j+1$ and satisfy $q_i\ge\min(j,a_i)$
by the graph equations.

Here are the short partitions. For $j=2$ the positive entries
at a common root must be $(1,1,1),(1,2),(1,3)$. The first two
give $L=2/3$ and the third $L\le25/12$, too small in
\eqref{tpl:w4}. A noncommon root uses the cubic, leaving
coefficients $2/3,4$. For $j=1,1$ the sizes are $2,2$ or $2,3$.
A common row of size two gives $L=3/2$, so each size two uses
a horizontal of coefficient $3/2$. Sizes $2,2$ then leave a
vertical of coefficient four. A noncommon size three gives
$L\le7/3$ and a common one in degrees $(3,2)$ gives
$L\le55/27$, both below $8/3$. This leaves rows $(0,0,2),(1,2,0)$.
Here $d=(2/3,1/3,0)$, $\lambda_1+2\lambda_2=7$,
$\lambda_3=3/2$. The vertical meets the horizontals with
intersections $1-2/3$ at the base and $1/a$ at another node.
The vertical row gives $\lambda_1=9/2-3/(a+1)$, hence
$L=(3\lambda_1+7)/6<37/12+5(a-1)/12$, impossible.

\subhead{The component of coefficient four}
In all outstanding cases $k=2$. Write $V$ for this smooth
component, of degree $b=1$ or $2$, and $Z=E-V$. All coefficients
on $Z$ are equal. The bases on $V$ have contact zero and none
is shared with $Z$. Write $v=DV$ and $J=VZ$, unchanged on
the graph. Orthogonality and \eqref{tpl:w4} give
\[
\begin{array}{c|cc}
 b&v&\text{upper bound for }\delta_P+N\\ \hline
 1&2/5+J/2&11/5-6(1-v)\\
 2&4/5+2J/3&21/5-8(1-v)
\end{array}
\]
where $N$ counts other unmarked costs beyond the bases and $R$.
Indeed the other contacts are $2$ on size four or $1,1$ on
sizes $2,2$ for $b=1$, and $2$ on size three for $b=2$.
We have $J>0$ by ampleness in the weighted plane. Thus $P$ lies
on $V$. At smooth $P$, $v=1$. For $b=1$ the vertical kills the
$U$ derivative modulo $t$, giving $r_O\ge4$ and costing six
extra. For $b=2$ one needs $J=3/10$, impossible since each
intersection has denominator at most five by $N\le4$, and
none lies at $R$.

At singular $P$ also $Z$ passes through $P$, hence $v<1$.
We give a reproducible inverse-matrix test for both lines of
the table. If $P$ has genus one then $b=2$ by Lemma~\ref{elm:gap}
and its multiplicity is two. In the notation of that lemma,
$N_P\le13$, $d\le2$. On precisely these graphs one has
$M_P-3a(2)+8\min_i X_i\ge6$ (for $d=1,2$ the respective minima
are $12,6$). This is direct substitution in the recursion of
the lemma. Since $1-v=D Z\ge\min_i X_i$ locally on the graph,
the bound fails.

For Du Val $P$ take each diagram of rank $\le21$ and each pair
of fundamental coefficient-one vertices $i,j$ for $D,V$,
allowing equality. With $I$ the inverse Cartan matrix, $v=I_{ij}$,
and $(VZ)_P+I_{jj}$ is integral since $V+Z$ is Cartier at
$P\ne R$. For clarity the entire test is as follows.
Compute $J$ from the table, $a=1-\{I_{jj}\}$ and
$n=\lfloor\text{upper bound}-\delta_P\rfloor$.
Require $0<v<1$, $n\ge0$, $J\ge a$. Then $J-a$ must have
denominator at most $n+1$, allowing two also if $b=1$.
Indeed $(VZ)_P-a$ is a nonnegative integer. For $b=1$,
$v\le21/22$ by the determinant bound, hence
$N\le11/5-6/22<2$. All other intersections are half-integral
including at the quotient point $R$ of type $A_1$.
For $b=2$, $V$ misses $R$ and $J-a<3/10$ admits at most
one positive summand of denominator $\le5$. Substitution of
the Du Val entries of Section~\ref{sharedade} leaves zero pairs
for either $b$ (\texttt{CheckPairs.py}).

\subsubsection{A normal first blowup}\label{tpl:normal}
Suppose $x\nmid F_4$. On the blowup $X$ denote the strict
mark by $D$, the cubic by $E$. The calculation of
Section~\ref{sec:redcubic} applies to any normal blowup of a triple
point, including a nonreduced $E$. Its layers still cost
one in genus. With $l$ components the increments of $M,r,c$
are $7+l,2,1+DY$, where $Y$ is the exceptional part of the
numerical pullback and $DE=1$ for the last two increments
along a mark. Indeed the transverse derivatives realize the
gradient order since the third derivative is their combination
by differentiation along the mark.

\subhead{A triple line}
Let $E=3L$. A second triple point would give a joining line
on $S$ on which all quartic partials vanish to orders at least
three and two at the ends, impossible. Thus other gaps are
nonnegative. We have $Y=E/3$, giving gap increment four.
In direction coordinates the equation is
$u^3+tf_4(u,v)+t^2f_5(u,v)=0$, where $f_i=F_i(u,v,1)$.
The marked point $p$ on $E$ is singular since $DE=1$.
An unmarked nonrational point costs at least eight.
Indeed double points cost nine. At a triple point, translated
to the origin, $f_4=df_4=f_5=0$ and $df_5\ne0$ by normality
along the radial line. The new cubic
$B=(u^3+tq_2+t^2\ell_1=0)$ is smooth at the radial direction
$P=[0:0:1]$. A repeated factor forces $u(u-\alpha t)^2$,
$\alpha\ne0$, by restriction to $t=0$. Then $f_4(0,v)$ has
order exactly three since $p$ gives another root. The next term
$tv^3$ ensures normality of this blowup also in this case.

Hence $p$ is nonrational by $4+8>58/5$. Its quadratic part
has rank at most one and so is a multiple of $t^2$, zero as
$t$ is a parameter on $D$. Blow up this triple point.
The radial line is smooth on $S$ off $O$ by the quartic partials.
Its strict transform meets the component through $P$ once,
forcing coefficient $y=4/5-1/3=7/15$ in the pullback of $D$,
even on a resolution. Integral $B$ gives $1/3$. All components
meet at $q=[0:1:0]$, missed by the mark.

If $B$ consists of lines then $B=u(u+\alpha t)(u+\beta t)$
with $\alpha\beta\ne0$. At $q$, putting $(u,v,t)=s(w,1,z)$ gives
$B(w,z)+szR(w,z,s)=0$, with $R(0,0,s)=a+ds$ from
$f_4(0,v)=av^3+dv^4$. For $a\ne0$ this is $A_2$ by changing $s$.
The blowup is normal since each line contains $q$. Distinct lines
meet the same end in distinct points (use $z$ as parameter),
giving intersection $2/3$. Their coefficients sum to one by
pairing with $B$, so orthogonality gives intersection
$3y-2/3=11/15$ of the mark with the radial component, impossible
on its smooth part. For $a=0$ blow up $q$ before normalizing.
The new cubic $K$ restricts to $w^3$ on $z=0$ and $ds^2z$
makes its unique point there smooth. Every component meets that
line, so $K$ is integral and normalization is birational along it.
On a resolution, pairing with the total $B,K$ gives
$\sum d_i y_i=1=3b$ for degrees and coefficients over the
lines of $B$ and coefficient $b$ over $K$ (their degrees
on lifted lines are $-d_i,d_i$). The radial component separates
at a simple direction, meets only $K$ once and has square
$-2$ by pairing with $B$. Thus $2y-b=3/5$ must be integral.

For a line and conic the conic touches $t=0$ at $q$, hence
the pair meets transversely there and at a second node.
Write $k,h$ for the orders in the local models $UV=s^k,s^h$.
Then $3\mid k$ since $z$ cuts thrice a prime at $q$ and has
order one on the line (intersection with that prime has
denominator dividing $k$). For radial degree $m$, other
coefficient $b$, radial contact $v$, orthogonality gives
$my+(3-m)b=1$, $v=my+(y-b)(1/k+1/h)$.
The increments $M=17,r=4,c\le4/3+1+y$ give
$32/5+k+\delta'\le58/5$ with $\delta'$ the second node cost.
Thus $k=3$ and $m=1$ since $m=2$ gives $v>1$.
Now $v=(8h+3)/(15h)$, so integrality of $hv$ gives
$h\equiv9\bmod15$. The mark meets this node as $0<v<1$.
Since $1/2<v\le5/9$, its cost
$h-1+6h(1-v)(1-2v)\ge2h/3-1$ is excessive.

\subsubsection{A smooth or Du Val crossing}\label{tpl:away}
Write $E=2A+R$ with crossing $q$, and let $b=DR$, $\lambda=AR$.
Projection onto $E,A-R$, of squares $-3,-3(1+3\lambda)/2$,
gives
\begin{equation}\label{tpl:increment}
 \Delta c=4/3+(1-3b)^2/(6+18\lambda),\qquad
 \Delta\delta=5-2(1-3b)^2/(1+3\lambda).
\end{equation}
Suppose $q$ is smooth or Du Val. Off $q$ the only possible
nonrational point $p$ is on $A$, locally $u^2=t f(v,t)$
after completing a square. The order $l$ of $F_4|_A=f(v,0)$
at $p$ is three or four, since orders one and two give $A_1$
and $A_3$ or $D_n$ by square completion and isolation.
Set $h=2$ for smooth $q$. Otherwise $l=3$ and the simple zero
at $q$ gives a mixed term $tv$ beside $u^2v$, hence $A_{h-1}$,
$h\ge3$. The line $A$ has gradient order one, hence meets an
end. Since $2A+R$ is Cartier, $R$ meets vertex $h-2$ counting
from that end. Distinct directions give $\lambda=2/h$ in all cases.

If $D$ misses $p$, the increment including $q$ is at least
three. For $h\ge3$ it is at least $5-8h/(h+6)+h-1$ if
$q$ is missed. Otherwise $D$ meets the last vertex since
$2A+R$ has coefficients $2,\ldots,2,1$ and $DE=1$. Then
$b=(h-2)/h$ and the bound is
$h-2+12/h-8(h-3)^2/(h(h+6))\ge3$.
Add nine for $p$. If $D$ meets $p$ then $b=0$ and the
increment including $q$ is at least
$5-2h/(h+6)+(h-1)\mathbf1_{h>2}\ge9/2$.
Thus $\delta_O\ge73/10$ by the bounds for double points
of positive genus. Below we show a nonrational crossing has gap at
least $56/5$ or uses at least three units of genus with
excessive gap. Thus by \eqref{ranks} and the previous section
there is no other mark of genus at least two and $D$ meets $p$.

For residual genus at least two, $h=2$ by the $29/5$ bound.
The increment is $(9,2,11/8)$ and all other marks are Du Val.
Apply the double-plane enumeration with gap $\le71/10$,
leaving weight-one chains as Du Val terms. There are eight
positive-genus lists, all of genus two. None admits a Du Val
completion within the remaining numerical bounds
(\texttt{audit\_high.py}, \texttt{CheckRepeated.py}).

For residual genus one, $h\le5$. On the graph at $p$ let
$B$ denote the positive matrix, $j,i$ the vertices met by
$A,D$. The exceptional vector $Y=2B^{-1}e_j$ of $2A$ is
integral with $Y_i=1$. Since $z_j=z_i=1$ and the gradient
order on $A$ is $l$, the zero correction of $-2A$ gives
$4(1+Y_j/2)=2l$ by Corollary~\ref{lift}. Hence
$z^tBY=2$, $Y^tBY=2(l-2)$. Cauchy--Schwarz forces
$z^tBz=2$ since equality for $l=4$ and norm one would give
$Y=2z$.

For reproducibility use the genus-one graphs of
Lemma~\ref{elm:gap}, allowing repetitions. Append $A,R$ of
strict squares $-2,-3$ by adjunction, attaching $A$ at $j$
and inserting the indicated crossing chain. For $h=2$ join
$A,R$ directly and add $4-l$ leaves of square $-2$ at $A$.
The discrepancy entries are $z+Y,2,1$ and the crossing entries
or one on the leaves. The cost is $17+\dim B$ plus chain or
leaf count. In \texttt{CheckRepeated.py} root the graph at $j$ as in
Lemma~\ref{elm:gap}, sorting subtrees and identifying reflections
of cycles fixing $j$. Count placements of $i$ separately even if
an automorphism exchanges them. For $h=2$ add $4-l$ leaves;
for $h>2$ take $l=3$ and attach $A,R$ to the first and penultimate
vertices of the crossing chain. Use Corollary~\ref{lift} by addition,
requiring $r_O\ge4$ and $r\ge2c-c(2)/2$ locally.
This gives $190$ principal placements and $30$ optional genus-one
placements ($M\le26$, gap $\le43/10$). Complete in sorted order
using $c(M+r)\le Mr$ on remaining budgets.
All $93$ completions have no optional mark and lift bounds
$K_3\le44,K_4\le56$, contradicting \eqref{tpl:contact}.

\subsubsection{A nonrational crossing}\label{tpl:cross}
Let $p=A\cap R$ be nonrational. On $X$ write
$u^2v+sF_4(u,v,1)+s^2F_5(u,v,1)=0$ with $x=su,y=sv,z=s$.
The quadratic part is a multiple of $s^2$. If nonzero it
gives type $D$ by splitting off the square, straightening
the simple factor of the residual cubic and completing
the Weierstrass square, using isolation. Thus $p$ is triple.
The radial line $T$ lies on $S$ and is smooth there off
$O$ since the quartic partials on it are multiples of $z^4$,
not all zero.

Blow up $p$ to $Y$ with cubic $B$ in $[u:v:s]$.
It cuts $s=0$ in $2q+w_0$ in the directions of $A,R$.
Both $w_0$ and $P=[0:0:1]$ are smooth by the simple root
and the nonzero linear part of $F_5$, respectively.
Thus the component through $P$ has coefficient $4/5$ in
the pullback of $C$ by intersection with $T$. Put
$m=\ord_p(F_4|_A)$, so $2\le m\le4$. The other roots cost at
least $4-m$ by the square completion above. A nonreduced $B$
must be $2U+L$ with $U=(u+\alpha s=0)$, $L=(v=0)$,
$\alpha\ne0$, by the two smooth directions.

\subhead{If the second blowup is nonnormal}
The fourth term vanishes on $U$. Thus in descending powers
of $z$ with binary coefficients in $x,y$,
\[
 F_4=2\alpha xyz^2+xHz+A_4,\qquad
 F_5=\alpha^2 yz^4+\alpha Hz^3+B_3z^2+B_4z+B_5.
\]
Indeed the cubic and quadratic coefficients satisfy
$A_3(-\alpha s,v)+sB_2(-\alpha s,v)=0$. Thus $m=4$.
Blow up $U$ in the ambient threefold. With $a=u+\alpha s$
and $b$ the radial coordinate of the blowup of $p$, the new
exceptional restriction $N$ has equation
\[
 va^2+sH(-\alpha s,v)ab+
 (sA_4(-\alpha s,v)+s^2 B_3(-\alpha s,v))b^2=0 .
\]
Its discriminant has a simple zero at $q$ since $A_4(0,1)\ne0$,
giving one reduced bisection smooth there. A vertical fibre
can occur only over $U\cap L$, with multiplicity one by the
coefficient of $a^2$. At $s=1,b=ar$ the equation starts
$v+rh+r^2g=0$, so $L=(v=r=0)$ meets $N=(a=0)$ once
transversely at a smooth point. Thus the new surface is normal
and the total $B=L+N$.

The point blowup lowers $\chi$ by one by the three layers
$\OO_{\PP^2}(-i)$, $1\le i\le3$, of the twisted hypersurface
ideal. The line blowup lowers it by two more. Indeed twisting
the pulled-back ideal by twice the exceptional divisor adds
in degree one the sheaf
$\OO(-Y)|_U\otimes\det N_{U/{\rm ambient}}
=\omega_U\otimes\omega_Y^{-1}|_U$ by relative duality,
of degree $-3$ since $K_YU=1$. Hence $g_O=4$ and only Du Val
points remain. The negative discrepancy over $X$ is $B+N$,
of square $-10$ since $BN=-2$ and $NL=1$.
The initial cost is $9+30-10+2=31$, plus one for a vertical fibre.

If the mark misses $p$ it meets $R$ at a smooth point ($m=4$),
so $c_O\le2$ by pairing with the first exceptional divisor.
Otherwise $DB=1$. Meeting $L$ off $N$ gives $c_O=2+4/5$,
$r_O\ge4$, again excessive. Their crossing is smooth, so
$DL=0$. The first exceptional divisor now pulls back to
$2A+R+B$, giving $A^2=-1,R^2=-2,AR=0,AB=RB=1$.
For coefficients $b,d=4/5$ on the bisection and $L$,
orthogonality to $A,R,B$ gives coefficients $b,d/2$ on $A,R$
and $2b+d=1+b+d/2$, hence $b=3/5$. Since $L^2=-2$,
the component meeting it has coefficient $2d-d/2=6/5$,
forcing a vertical fibre. The discrepancy $2A+R+2B+N$
meets $D$ in three and $DN=1$, so $c_O\le21/5$ before
Du Val corrections. Also $r_O\ge5$ plus the residual order
since in $a=bz'$ division by $b^2$ gains at least one in both
transverse derivatives ($b$ is a parameter on $D$).
The Du Val corrections must supply at least five but have
rank at most twelve and order at most eight, giving only $24/5$.

\subhead{If the second blowup is normal}
At $q$ substitute $u=vu_1,s=vs_1$ and complete the square.
One gets $u_2^2+s_1h(v,s_1)=0$ with
$h(v,0)=F_4(0,v,1)/v^2$. For $m=2,3,4$ this gives respectively
a smooth point, $A_1$, or $A_3$ or $D_n$, with $A_3$ at a node.
Hence $q$ and the remaining roots on $A$ cost at least two
when unmarked. The intersections of $A,R,B$ are as above.
Write $B=\sum m_i B_i$ with $l$ components of degrees $e_i$,
$\alpha_i=AB_i,\rho_i=RB_i$. Then $2\alpha_i+\rho_i=e_i$,
and $\rho_i$ indicates the component through $w_0$. For the
pullback coefficients $a,b,y_i$ on $A,R,B_i$, orthogonality gives
\begin{align}
 a&=DA+\sum\alpha_i y_i,\qquad
 2b=DR+\sum\rho_i y_i,\qquad
 \sum e_i y_i=1+DB,\label{tpl:sum}\\
 DB_i&=e_i y_i/m_i-\alpha_i a-\rho_i b+
 \sum_{j\ne i}(m_j y_i/m_i-y_j)B_iB_j.\label{tpl:row}
\end{align}
In particular $B$ is reducible by the radial coefficient $4/5$.

It suffices first to treat the local case $\delta_O\le58/5$.
For genus two we will obtain the local lower bound $56/5$
(the bound is automatic above the threshold). This rules out
two such marks by \eqref{ranks}; no assumption on the sign of
a second high-genus gap is needed in this calculation. If $DB=0$
the radial component is a simple line $L$, all others have
$y_i\le1/5$. If $q\in L$ its row is positive since $a\le1$.
Otherwise $w_0\in L$ and the row forces $DR>0$, hence $DR=1$
by smoothness off $p$. Then $b=9/10$, $c_O=19/10$,
$r_O\ge2$, $M_O\ge20$. At most $12/5$ additional rank remains,
so each intersection on $L$ contributes at least $1/3$
since the surface there is smooth or Du Val of rank at most two.
The row requires $1/10\ge(3/5)(1/3)$.

Thus $DB=1$, $DA=DR=0$. The old plane parameter has order
one on $D$, so its direction coordinate at the blowup of $p$ is a
unit; $D$ misses $q,w_0$. Put $\bar y=\sum y_iDB_i$.
The two increments are $16+l,4,2+\bar y$, so
\begin{equation}\label{tpl:cost}
 \delta_O\ge18+l-12\bar y+E'
\end{equation}
with $E'$ the residual gap and unmarked costs beyond two
units on $A$.

\subhead{Genus two}
All residual points are Du Val or smooth. For two components
write $L$ for a simple line, $U$ for the other, $d=y_L$,
$v=DL,\lambda=LU$. The local corrections of $L$ sum to
$I=2-m_U\lambda$ since its strict square is $-3$ by adjunction.
Substitution in \eqref{tpl:sum}--\eqref{tpl:row} gives
\[
\begin{array}{c|ccc}
 d&v\ (w_0\in L)&v\ (q\in L)&\bar y\\ \hline
 4/5&4/5-I/5&17/20-I/5&3/5+v/5\\
 2/5&1/5-2\lambda/5&1/10-2\lambda/5&4/5-2v/5
\end{array}
\]
The second row requires a conic. Here $v<1/5$ and
$E'\le(6-24v)/5$. For $v>0$ the marked point is singular
and the Du Val table with gap $\le6/5$ gives $A_{n-1}$ at
index $t=1$ for $2\le n\le6$ or $t=2$ for $6\le n\le8$
(use $n-1-6t+12t^2/n\ge(4\sqrt3-6)t-1$).
Then $v\ge t/n$ leaves $(6,1)$, whose gap one is excessive.
For $v=0$, $I=3/2$ exceeds available rank $6/5$ if $w_0\in L$.
Otherwise $I=7/4$ and $q$ must be $A_1$ or $A_3$ since $D_n$
uses two extra units. The first leaves correction $5/4>6/5$,
the second at least $3/4$ with rank at most $1/5$.

In the first row $v\le4/5$ since $q\in L$ contributes at least
$1/2$ to $I$. Thus $v\ge1/2$, $E'\le(12v-6)/5\le18/25$.
No extra unmarked rank is possible, and $q\in L$ requires $A_1$.
The mark on $L$ is an end of $A_{n-1}$ for $n=3,4,5$.
If $L$ meets vertex $j$ from the other end, substitute
$v=j/n$, $I=j(n-j)/n+\mathbf1_{q\in L}/2$.
Only $w_0\in L,n=3,j=2$ survives. Since $DU=1/6$ is
impossible at $A_2$, $U$ is a conic and $m=2$ with two
further simple roots. Thus $(M_O,r_O,c_O)=(22,5,17/5)$.

For three lines $U,V$ through $q$ and $L$ through $w_0$ forming
a triangle put $k=UV,t=UL,u=VL$. They are reciprocal node
orders with $k=1/2,1/4$. Write $x,y,z$ for their coefficients.
The mark avoids $q$, so take $DV=0$. If $z\ne4/5$ we may
assume $x=4/5$ since its row is positive by $y+z=6/5$,
$k\le1/2,t\le1$. Then \eqref{tpl:row} gives
\[
 y=\begin{cases}
 (3/10+6k/5+4u/5)/(1+2k+u)&z=4/5,\\
 (1/5+4k/5+6u/5)/(3/4+k+2u)&x=4/5 .
 \end{cases}
\]
In either case $2/5<y<4/5$, hence all coefficients are at
most $4/5$. Thus $E'\le1/5$, $\bar y\ge47/60$,
$k=1/2,u=1$ since $V\cap L$ is unmarked.
For $z=4/5$ this gives $x=19/30$, $DU\ge1/5$.
For $x=4/5$ it gives $z=42/65$, $DL\ge17/65$.
Both contradict $\bar y\ge47/60$.

Thus the local gap is at least $56/5$. All other gaps are
nonnegative, even for a second mark of genus two by the local bounds
above and the genus bound. Only $2/5$ remains, forcing Du Val
end marks $A_4+4A_3+3A_2$ by $M\le22,r\le8,c=29/5$
(the gap forces equality in both inequalities).
For the surviving conic and line, $LU=4/3$ with $1/3$ on the
chain since $L+U$ is Cartier. Thus the positive matrix has
diagonal $(4,3,2,2,2,2,2,2)$ by adjunction and edges
$01,12,23,30,06,17,46,56$ with $U,L$ first, mark at $2$,
$A,R$ last. Solving gives
$10X=(6,8,14,10,3,3,6,4)$, $Z=(2,2,2,2,1,1,2,1)$.
Corollary~\ref{lift} with $10W_3=(18,24,22,20,9,9,18,12)$,
$10W_4=(14,12,16,20,12,12,24,6)$ gives, including the Du Val
terms, $K_3\le44$, $K_4\le36$, contrary to \eqref{tpl:contact}.

\subhead{Genus three or four}
Now all other marks have genus at most one, so $\delta_O\le58/5$.
If $B$ is reduced it must have a nonrational point away
from $q,w_0$. Nodes are impossible, and concurrency elsewhere
contradicts $2q+w_0$. This leaves a conic and its tangent
line, with both coefficients at most $4/5$. The nonrational
double point costs at least two, contradicting \eqref{tpl:cost}.

Thus $B=2U+L$ as above. Put $\lambda=UL$.
Then $y_U=6/5,y_L=4/5,v=DL=2(1+\lambda)/5$.
Since $L^2=-1-2\lambda$ and $K_YL=1$, its correction at
$J=U\cap L$ is $2-2\lambda\ge0$. Thus $0<v<1$ and $J$
is marked and singular. For the radial line $T$ the analogous
coefficients satisfy $b+d=2$, $1=d/2+(2d-b)\lambda$.
Its strict square is $-1$ by adjunction (discrepancy two at $P$),
so Hodge gives $T^2=-1+d=(1-2\lambda)/(1+6\lambda)\le1/5$,
or $\lambda\ge1/4$. Since $\bar y=(17+2\lambda)/25$,
$E'\le58/5-272/25$. Thus $J$ cannot be rational (another
nonrational point would be unmarked), or genus one. It has
genus two and is triple by the same splitting as at $p$.

The blowup of any such genus-two triple point is normal.
Indeed the ideal of functions whose multiples of a local canonical
generator extend to a resolution has colength $p_g$ by duality
and Grauert--Riemenschneider vanishing. Indeed for a resolution
$f$, dualizing $\OO\to Rf_*\OO$ identifies
$\omega/f_*\omega$ with the dual of $R^1 f_*\OO$. On the blowup
the generator has a pole along the exceptional Cartier divisor.
If a repeated line were generically singular, normalization
would add the conductor to this pole by finite duality.
Hence every function in the ideal would have zero constant
term and linear part vanishing on that line, giving colength
at least three.

Resolve over $J$ through this normal blowup. Let $I$ be the
inverse positive matrix and $a$ the total exceptional cubic.
The vertices $j,k$ met by $L,D$ satisfy $a_j=a_k=1$.
The direction of $L$ is smooth on the cubic by its simple
root in the old plane, hence has discrepancy one. The directions
differ by transversality of $D$ to that plane, giving
$I_{jj}=1-2\lambda$, $I_{jk}=v$. Since $I^{-1}a\ge0$, the
ratios $u_i=I_{ij}/a_i$ attain their maximum at $j$: writing
$B=I^{-1}$, for $i\ne j$ we have
$0=u_i(Ba)_i+\sum_{\ell\ne i}(-B_{i\ell})a_\ell(u_i-u_\ell)$.
Thus at any other maximizer $(Ba)_i=0$ and equality propagates
to every neighbour. Hence
$2(1+\lambda)/5\le1-2\lambda$, forcing $\lambda=1/4$
and equality. Now $I_{jj}=1/2$ and
$1=\sum I_{ji}(I^{-1}a)_i$, where the positive entries of
$I^{-1}a$ are the component degrees, with weighted sum three.
Strict positivity of $I$ forces the component at $j$ to be
a simple line. Also $k=j$. Otherwise the connected fibre over
the direction of $D$ would meet only this line by propagation.
A point on the simple line alone is smooth, a contradiction.
Thus the mark meets the smooth locus of that line and the
genus-one point is unmarked. Pairing with the cubic gives
$c_J\le2$, while $M_J\ge8+6,r_J\ge2$. This exceeds the
remaining gap and proves Proposition~\ref{tpl:prop}.\hfill$\square$

\begin{proof}[Conclusion for a normal quintic]
Section~\ref{sec:lowblock} forces a mark of genus at least two. Section~\ref{sec:high}
reduces to a triple mark with a repeated tangent line, excluded
by Proposition~\ref{tpl:prop}.
\end{proof}

\section{Nonnormal quintic surfaces}\label{nonnormal-quintics}
\subsection{Adjunction on the normalization}\label{lowg:section}

Let $S$ be a nonnormal integral quintic with point multiplicities at
most three and companion $G$ of degree $4n$. Write $g$ for its
sectional geometric genus. On the minimal resolution $M$ of its
normalization $T$ use $H,D,D+Z\sim_{\QQ}4H/5$ as in
\eqref{univ}. The fibres over $C$ are connected by uniqueness of the
lift to $T$, with exceptional union $\operatorname{Supp} Z$.
On any resolution the fixed divisor $B_O$ of planes through $O\in C$
has full one-dimensional fibre support. A simple general cut on $C$
and projection of degree $5-\mult_O S$ give
\begin{equation}\label{lowg:fixed}
 DB_O=1,\qquad 5+B_O^2\ge5-\mult_O S,\qquad
 B_O E\le0\quad(E\subset B_O),
\end{equation}
when $B_O\ne0$, since $H-B_O$ moves without fixed curves.

\begin{lemma}\label{lowg:ruled}
If $g\le4$ and $M$ is ruled, it is rational.
\end{lemma}
\begin{proof}
On an irrational ruling with fibre $f$, $D$ is vertical.
Put $a=Hf\ge4$, $k=-D^2\ge0$. Minimality and adjunction give
$0\le K_M Z=4(2g-7)/5+2-k\le14/5-k$. For a horizontal exceptional
curve $E$, $K_ME\ge e=-E^2\ge1$ by its genus, and $DE\le1$ by
\eqref{lowg:fixed}. Index on $f-aD/4,E$ gives
$4 fE/a\le1+\sqrt{ke}\le(1+\sqrt k)K_ME$. Summing yields
$16/5\le(1+\sqrt k)(14/5-k)$, so $k=1$.
Contract $D$ first in a reduction to a geometrically ruled surface of
base genus $q$. The successive degrees $m_i$ of the contracted curves
lie in $[0,a]$ by nefness on each and its residual fibre, with $m_1=4$.
Expanding $H^2,K_M H$ in the ruled basis gives
$4(a-4)\le\sum m_i(a-m_i)=5+a(2g-7)-2a^2(q-1)\le5+a$.
Now $4\le a\le7$. Index on $f-aH/5,E$ gives
$fE\le a\sqrt{e/5}\le3aK_ME/7$ for $e\ge2$, with the last bound
also for $e=1$ by rounding down. Thus $4/5=fZ/a\le27/35$.
\end{proof}

\begin{proposition}\label{lowg:restriction}
One has $g\ge4$. For $g=4$ the singular curves form either a reduced
plane conic or a line with repeated, fixed transverse tangent plane.
\end{proposition}

By \eqref{cost}, $g\ge1$. For $g\le3$, $K_MH<0$ gives rationality
by classification and Lemma~\ref{lowg:ruled}. Sections of $L=K_M+H$
restrict isomorphically to canonical sections on a general plane
pullback, so fixed curves are exceptional, where $K_M$ is nef.
Hence $L$ is nef, $LH=2g-2$ and $D^2=2-LD$.

\subhead{Genus one}
Negativity gives $L\sim0$. Thus $K_M\sim-H$ and every
exceptional prime has canonical degree zero, hence is a smooth
rational $(-2)$-curve by adjunction and negativity. The Du Val
lattice has rank at most four
($\rho=10-K_M^2=5$) and determinant divisible by five ($C'^2=16/5$
for the image $C'$ of $D$). It is therefore $A_4=H^\perp$ by
unimodularity and primitivity of $H$. Degree identifies $\Cl(T)$ with
$\ZZ$: $H\sim5U$, $C'\sim4U$. Correction $16/5-D^2=6/5$ places $D$
at an inner vertex, hence $U\sim H-C'$ has local class two up to reflection.

For $j\ge0$ and $0\le r\le4$, $r\equiv2j\pmod5$, one has
$\chi_j=\chi(\OO_T(jU))=1+(j^2+5j-r(5-r))/10$.
Indeed subtract the column $w_r=(\min(i,r)-ir/5)_{i=1}^4$
from the numerical pullback of $jU$. This integral divisor has the
required direct image since $w_a+w_b\ge w_{a+b\bmod5}$ for effective
representatives. Locally it is equivalent to zero or to the transform
of a curvette of class $r$ (take $(x,y)=(z^r,z^{5-r})$ on $xy=z^5$).
The curvette sequence and rationality give higher direct image zero,
so ordinary Riemann--Roch applies. By duality $h^2=0$. As $\chi_1=1$,
$U$ has an integral representative mapping finitely with degree one
to a line. Consecutive sheaf quotients along this smooth rational
curve are invertible by embedding via leading coefficients in $\CC(U)$.
Since $\chi_j-\chi_{j-1}\ge0$, induction gives $h^1=0$.

Modulo a section $a$ cutting $U$, the section ring embeds by leading
coefficients in $\CC(U)[t]$ and has series
$(1-z^6)/((1-z^2)(1-z^3)(1-z^5))$.
Nonzero classes $b,c$ of degrees two and three satisfy $b^3+c^2=0$
after scaling. In degree five take $d$ independent of $bc$.
As $d/(bc)$ is nonconstant there are no further relations, and the
series gives generation. Lifting gives $b^3+c^2=aP_5$ as sole relation.
If $P_5$ omitted $d$, the degree-five image and its base point free
projection $S$ would be cones, contrary to multiplicity. Replace $d$
by $P_5$. Both $ac,b^2$ occur in the irreducible equation of $C'$.
Translating $c$ by $ab,a^3$, adjusting $d$ and scaling yields
$T=(ad=b^3+c^2)$ in weights $(1,2,3,5)$ and $C'=(ac=b^2)$.

In $a=1$, $s=b$, the coordinates $P$ of $S$ are linear combinations
of $1,s,s^2,c,sc,c^2+s^3$. Their last two coefficient vectors are
independent by restriction to $U$. Up to scale
$G(P)=(c-q(s))^{5n}$ by divisors, with $q=s^2$ before translations.
The graph embeds, avoids the image line of $U$ on this chart, and
its point at infinity has no affine lift. For distinct points paired
by $P(s,c_s)=\lambda P(t,c_t)$ put $y_s=c_s-q(s)$ and likewise $y_t$.
Both are nonzero by uniqueness, so $(y_s/y_t)^{5n}=\lambda^{4n}$
forces $\lambda$ to be a fifth power in the field of the pair.
In particular when $\lambda=1$ the errors are proportional by a
root of unity. If $s,t$ are affine with different slopes in a parameter
and both errors quadratic polynomials, this is impossible. All roots
must occur where $s=t$, and differentiating there contradicts immersion
since the errors vanish doubly.

\subhead{Three independent coefficient vectors}
If the vector of $c$ is independent of the last two, write
$P=(\ell,c+p,sc+u,c^2+s^3+v)$ with polynomials of degree at most two.
First suppose $\ell$ nonconstant. Normalize $\ell=s$ or $s^2+c_0$
by translation, so $q=(s-\beta)^2$. Subtract scalar multiples of
$\ell$ to cancel the terms of its degree in $p,u,v$. At every root $\alpha$ of $\ell$,
$u(\alpha)\ne\alpha p(\alpha)$ by exclusion of the point at infinity
and base points. For an indeterminate $A$ take $(a,d)=(0,A)$ or
$(A,A^2+c_0)$ respectively. Use subscripts for coefficients in powers
of $s-a$. Define $w,z$ by $wz=d$ and
\[
 J=dp_2-p_0, M=u_0-du_2+aJ,\quad
 N=d(J^2+a^3+v_0)-M^2-(a+v_2)d^2,\quad
 w+z=W=N/d^2-2a .
\]
For $s=a+w,c_s=J+Mw/d$ and the analogous $t,c_t$ using $z$,
we obtain $P(s,c_s)/w=P(t,c_t)/z$. Indeed in the first three
entries the constant coefficient in $w$ is $d$ times the quadratic
coefficient. In the last, equality after division reduces to
$W=(J^2+a^3+v_0)/d-M^2/d^2-3a-v_2$.
Also $y_s=K+Bw/d^2$, where $K=J-(a-\beta)^2+d$ and
$B=(M+2\beta d)d-N$. Here $\deg K\le1$, $\deg N\le3$ by cancellation,
$N\equiv-M^2\pmod d$ is prime to $d$ by the condition at $\alpha$.
In particular $W^2-4d$ has a pole and $w\ne z$ generically.

Write $w/z=F^5$ in $\CC(A,w)$, normalizing $F$ to norm one by a
fifth root of unity in the quadratic case (the norm is itself
a fifth root of unity). Put $X=w/F^2,Y=zF^2$. Then $XY=d$,
$X/Y=F$, $w=X^5/d^2,z=Y^5/d^2$, $U=X+Y$ is rational and
\begin{equation}\label{lowg:cheb}
 Wd^2=X^5+Y^5=U^5-5U^3d+5Ud^2,\qquad
 B(X-\zeta Y)=K(\zeta X^4-Y^4)
\end{equation}
by $y_s/y_t=\zeta F^4$, with $\zeta$ a root of unity.
The monic equation for $U$ gives integrality, comparison of degrees
gives $\deg U\le1$, and reduction shows $U$ prime to $d$. In the nonsplit case conjugation gives $\zeta=\pm1$,
so $B=KU(U^2-2d)$ or $BU=-K(U^4-4U^2d+2d^2)$ respectively.

For $d=A$, degrees give $U=\eta$ constant nonzero and $p_2=0$
by the cubic coefficient of $N$. The discriminant $\eta^2-4A$ is
nonsquare, so $X,Y$ and thus $w,z$ are conjugate. Since $\deg B\le2$ and $K$ is monic linear, only the
positive sign works. Constant terms give $K=A-\eta^2$. At $A=\eta^2$
both errors vanish with $s+t=\eta$, $st=\eta^2$, contradicting injectivity.

Otherwise $U=lA+\eta$, $(l+2)(l^2-l-1)^2=0$ by leading terms.
In the nonsplit case reduction modulo $d$ gives $K=\mp(U^2-l^2d)$.
The negative sign for $\zeta$ fails at $U=0$. For the positive sign
\eqref{lowg:cheb} gives
$M+2\beta d=2Ad+(l^2-3)U^3+(5-2l^2)Ud$.
Then $-M^2\equiv U^5\pmod d$ would give $d\mid1+(l^2-3)^2U$.
In the split case $X,Y$ are relatively prime linear polynomials
by integrality, product and sum. Write $X=\alpha(A-r)$,
$Y=\alpha^{-1}(A+r)$ with $r\ne0$. Their slopes $\alpha,\alpha^{-1}$
satisfy $\alpha^5=-1$. Scaling by reciprocal fifth roots gives
$X=-A+r,Y=-A-r$, changing only $\zeta$. At $XY=0$ interpolation gives
$K=(X-Y)(-X/\zeta+\zeta Y)$. Evaluation at $X=\zeta Y$ for
$\zeta\ne1$ gives $\zeta^5=1$. Substituting this $K$ in
\eqref{lowg:cheb} and cancelling $XY$ in $B+N$ gives
$M|_{Y=0}=X^3(\zeta^2-\zeta+1)$,
$M|_{X=0}=Y^3(\zeta^2-\zeta+1)/\zeta^2$.
Since $-M^2=N$ there, the opposite nonzero values $2r,-2r$
force $\zeta^4=-1$, impossible even allowing $\zeta=1$.

For $\ell=1$ take $p=ds^2+es$, $u=gs^2+hs$, $v=js^2+ks$, $q=s^2$.
Pair $s+t=r$, $c_s=(dr+e)t-gr-h$ and symmetrically $c_t$. Equality
of coordinates requires
$st=-d^2r^3+(1-2de+2dg)r^2+(2dh-e^2+2eg+j)r+2eh+k$.
If $d\ne0$ both errors have leading term $st$ at infinity, so coincide,
forcing $p=-s^2$ and planar image of the graph. Otherwise the slopes
at infinity solve $x^2-x+1=0$, giving error ratio a
primitive cube root. A nonsplit quadratic would interchange $s,t$
and invert this constant, so $s,t$ are affine
with different slopes and quadratic errors, already excluded.

\subhead{Two independent vectors}
Translate $s,c$ to get $P=(\ell,p,sc+u,c^2+s^3+v)$.
The independent $\ell,p$ have no common finite root since the
graph avoids the line. Pairing $P(0,c)=P(0,-c)$ gives $q=s^2+q_1s$.
If both are linear or constant take $P=(1,s,sc+gs^2,c^2+s^3+js^2)$.
Homogenize and work on the cover $s=1$, $ad=c^2+1$, using the
translated coordinates. Along $d=\lambda(c+ga)-ja$ at $a=0$ we
have $c_0^2=-1$, $c'(0)=\lambda/2$. Dividing
$(a^5,a^3,c+ga,\lambda(c+ga))$ by its third entry gives derivative
zero, whereas $G=((ac-1-q_1a^2)^5/(c+ga)^4)^n$ has logarithmic
derivative $n(-5c_0-4(\lambda/2+g)/c_0)$.

If the span has degrees two and one take $p=s-e$, $\ell=p^2+\delta$,
$\delta\ne0$. Pair $t=e+\delta/(s-e)$, $\lambda=p^2/\delta$.
The third entry determines $c_t=(sc_s+u(s)-\lambda u(t))/(\lambda t)$.
The last equation has degree at most two in $c_s$ but cannot
have a root of degree at most two, since $\lambda$ has order two
or four above $s=e$ and must be a fifth power. Vanishing of the quadratic
and linear coefficients in $c_s$ gives $\lambda=s^2/t^2$ and
$u(s)=\lambda u(t)$. Thus $\delta=e^2$, $u\in\langle s^2,s-e\rangle$
and $P=(s^2,s-e,sc,c^2+s^3+k)$ after subtraction. Immersion at zero
gives $k\ne0$. Take $st=k/e$, $s+t=k/e^2$, $c_s=s\xi,c_t=t\xi$
with variable $\xi$. The vectors divided by $s^2,t^2$ coincide,
impossible by the varying error ratio unless $s=t=2e$. Then
$k=4e^3$ and $P(s,s\xi)/s^2$ has derivative zero at $2e$, unlike
$G=(s^{-3}(\xi-s-q_1)^5)^n$ there for generic $\xi$.

Finally take $P=(1,s^2-bs,s(c+g),c^2+s^3+js)$.
Pair $s+t=b$, $st=b^2+j+2g\tau-b\tau^2$, $c_s=t\tau-g,c_t=s\tau-g$.
For $(b,g)\ne(0,0)$ the errors have nonzero difference
$(t-s)(\tau+b+q_1)$ and nonconstant sum $b\tau-2g-b^2+2st-q_1b$.
Their ratio is neither sign, so the quadratic splits. For $b=0$
the discriminant has degree one, hence $b\ne0$. The affine parameters
have different slopes. Both errors are quadratic since they are
proportional and their difference has degree two.
If $b=g=0$, immersion gives $j\ne0$ and $s=-t$, $s^2=-j$,
$c_s=-c_t$ variable gives a nonconstant ratio since $q(s)+q(t)\ne0$.

\subhead{Genus two}
Index gives $L^2=0$. Write $L=M_0+F$ with $F$ fixed.
Nefness gives $LM_0=0$; index and mobility give $M_0^2=0$
and $M_0\equiv L$ since $HM_0=HL$. Thus $F=0$. Square zero
excludes base points. The Stein base is rational, and completeness
with $h^0(L)=2$ gives connected fibres. Adjunction and birationality
make $f=L$ a conic pencil. Now $K_M=f-H$, $K_M^2=1$, $\rho=9$.
Since $HD=4>Hf$, $D$ is horizontal; $0<fD\le8/5$ makes it a
section of square one.

For the pencil $p$ we have $h^0(H)=5,h^1(H)=0$ by restriction
to a general plane pullback. The torsion sheaf $R^1p_*\OO_M(H)$
has no sections by Leray, hence vanishes. Global sections span the
conic system generically, so the rank-three direct image has
nonnegative summands of total degree two, giving $(0,1,1)$ or
$(0,0,2)$. Evaluation $p^*p_*\OO_M(H)\to\OO_M(H)$ is onto even
over special fibres since $H$ is generated. The map to the plane
bundle is birational onto its image $X$, as it factors the original
birational map. With tautological class $\xi$, $X\sim2\xi+f$
since $H^2=5,\xi^3=2$; $K_X=(f-\xi)|_X$. For $\psi:M\to X$
we have $\omega_M\simeq\psi^*\omega_X$. Trace $\psi_*\omega_M\to\omega_X$ into the invertible target is generically an isomorphism, hence injective by
torsion freeness. After projection formula the composite
$\OO_X\to\psi_*\OO_M\to\OO_X$ is a nonzero scalar. Thus
$\psi_*\OO_M=\OO_X$, giving normality. Negativity gives crepancy,
and orthogonality to $H,f$ bounds the Du Val rank by seven.

The positive summand coordinates recover the base point
unless all vanish. A positive-dimensional fibre over the vertex
is a constant section. Projection is finite since its centre misses
the image: the original four sections generate $H$.
Sections $R_i$ contracted over $C$
are disjoint (at most one or two, respectively, by the general conic),
meet $D$ once on $X$ by connectedness and in distinct directions
since only $D$ maps immersively, and have strict square $-3$. Set
$b_i=R_i^2+3,c_D=D^2-1,\gamma_i=DR_i$.
Writing $D+\sum\lambda_iR_i\sim_{\QQ}4H/5$ gives
\[
 \sum\lambda_i=3/5,\qquad \lambda_i=\gamma_i/(3-b_i),\qquad
 c_D+\sum\lambda_i\gamma_i=11/5 .
\]
A smooth mark contributes at most half the Dynkin rank to a square,
with equality only for a node. For a joint of rank $h$ the corrections
$x,y$ and mixed entry $\gamma$ are, up to exchange, by \cite[\S7]{D},
\[
 (0,0,1),\quad ((N-1)/N,j(N-j)/N,(N-j)/N)\ (A_{N-1}),\quad
 (1,y,1/2)\ (D_m,\ y=1,m/4).
\]
For one section the rank is at least
$h+\lceil2(3-5\gamma/3-y)\rceil+
\lceil2(11/5-3\gamma/5-x)\rceil$.
This exceeds seven for $D_m$. A smooth joint leaves correction
$4/3$ on $R$ in rank at most three, impossible since $A_2$ is
required and leaves $2/3$ in rank one. Taking both orders and
$1\le j<N$ for $2\le N\le8$ gives minima $8,8,7,8,9,9,10$.
Equality seven requires $N=4,j=1$ and two further nodes on each
curve. Three singular points on $R$ exclude $(0,1,1)$ since the
transverse derivatives there are quadratics, not both zero.

The scroll now maps by $[x:y:ZP^2:ZPT:ZT^2]$ onto a quadric $W$
with vertex line $J$. Place $R_1,R_2$ when present at the $x,y$
vertices $O_1,O_2$. Write
$axy+by^2+l_1xZ+l_2yZ+wZ^2=0$
with binary coefficients of degrees $1,1,3,3,5$ in $P,T$.
We give the three forms below with $Z=1$, $t=T/P$, $Q=T-qP$,
$U=x-A,V=y-B$, $A,B$ binary quadratics allowing translations.
Only in II does $B$ also contain a nonzero multiple of $T^3/P$.
Write $v=v_1T+v_0P$ and $u=B+Ev/P$, where $E$ is a squarefree
quadratic nonzero at infinity. The entries for $D$ are at $P=1$.
\[
\begin{array}{c|c|c|c}
 & X &D&G\ \text{up to scale}\\ \hline
 {\rm I}& U=-V^2/E-cT^3/P&y=u&P^{3n}(y-u)^{5n}/E^{5n/2}\\
 {\rm II}& UV=P^4 &U=1/(t-q)&P^{-5n/3}(QU-P^3)^{5n}/U^{8n/3}\\
 {\rm III}&UV=T^5/P& U=t^3/(t-q)&P^{-n}(QU-T^3)^{5n}/U^{3n}
\end{array}
\]
In I the three singular points force $a=0$. The $A_3$ joint requires
$b=0$ there by the quadratic part. Take $b=P,l_1=PE$.
Also $P\mid l_2$, since otherwise the cubic on the radical of the
quadratic part is nonzero giving $A_2$. Thus $w$ is a unit at infinity.
Complete the square in $y$. The other two nodes of $D$ must occur over
the roots of $E$ since there are no other singular points away from
these fibres and the joint. Each such conic is a double line as it
has two singular points. Hence $E\mid w$ and translation leaves
$w=cET^3$, $c\ne0$.

For two sections $b=0$, $a\ne0$ and a joint must be singular since
otherwise both weights are at least $1/3$. Place it on $R_2$ at
$a=P=0$, so $P\mid l_2$. In II, $l_1$ is a unit there. Then
$\lambda_1=1/3$. The other joint is $A_{N-1}$ with $R_2$ at an end,
by taking $P+l_1Z$ as parameter at $y=T=1$ and completing the product
with $x$. Thus $(N-j)/(2N+1)=4/15$ forces $N=7,j=3$.
Translations eliminate the terms involving $l_i$ as in the table.
The discriminant is proportional to $P^2w$ after completion, of order
seven at infinity since splitting off the rank two block leaves the
determinant times a unit. This gives II after scaling.
In III both $l_i$ vanish there, $w$ is a unit and both points are
nodes by the quadratic terms. The weights are $2/5,1/5$.
On $D$ the remaining correction $6/5$ in rank at most five forces
an inner $A_4$ mark by denominator. After translation $w$ therefore
vanishes to order five at that rank two fibre, taken at zero.

Indeed $Z$ on $D$ has degree $(H-2f)D=2$. In I both zeros are at
infinity by injectivity, so immersion there gives $y$ order one in
$x=T=1$, hence affine degree three. Since $V$ vanishes at both roots
of $E$ this gives the displayed $u$, $v_1\ne0$. In II and III the
zeros are simple at infinity and the finite joint $q$ on $R_1$, with
$q\ne0$ in III. Thus $U$ has a simple pole at $q$ and no other
finite pole. In II it has no finite zero, and in III $V$ has degree
three with its other two zeros at zero. This gives the indicated
forms after scaling. On a smooth conic the divisor has orders
$5n\lambda_i,5n$ on the sections and $D$. Subtracting $(Z^{4n})$
gives the stated functions at $P=1$ up to a base factor. In I
$y-u$ has order one on each finite double line, forcing $2\mid n$
and the power of $E$. In II $3\mid n$ by the weights. In III use
also $G=P^{-3n}(T^2Q-PV)^{5n}/V^{2n}$. The expressions are units
generically on every finite fibre component, so the factor is constant.
Homogenization gives weight $8n$.

\subhead{Projection from outside $W$}
Kill the first two coordinates of the centre by translations.
Projection of the Veronese conic leaves two invariant quadratics
for a linear involution on $P,T$ (diagonalize using the tangencies).
Use primes for conjugates with $x,y$ unchanged. At every affine
intersection of generic conjugate conics the values of $G$ agree
and are nonzero: an affine point cannot project to the image of
$J$, since its span with $J$ lies in $W$. Thus every affine lift
of a point of $C$ lies on $D$ by the companion, and is unique.
In particular coincident projected conics are impossible whenever
one contains an affine point of $D$.

In I, if $E,B$ are invariant the two roots of $E$ are exchanged,
so their double lines project onto the same line, violating uniqueness
at the affine points of $D$. Otherwise subtraction gives a nonconstant
equation of degree at most two in $y$. If infinity moves,
$(P/P')^6(E'/E)^5$ must be a tenth power in the root field,
impossible by orders at $P=0$. Take $P=1,t'=-t$ by translation
and remove invariant terms. Write $E=L_0+dt,L_0=t^2+e$,
$A=\alpha t,B=\beta t,v=at+b$. For $d=0$ the unique common $y$
is invariant, so $(y-u)/(y-u')$ is constant, necessarily $-1$.
Then $y=bE$, impossible by the cubic term in
$J_0=(y-B)^2/E-(y-B')^2/E'+2ct^3-2\alpha t$.
Otherwise $E/E'$ is nonsquare. A root of $J_0$ satisfies
$K=(y-u)^2/E-\zeta(y-u')^2/E'=0$ for a root of unity.
This quadratic is irreducible since $u\ne u'$, so $J_0,K$ are
proportional and conjugation gives $\zeta=\pm1$. For $+1$ linear
terms give $v=v'$. For $-1$, comparing coefficients in
$J_0=(-dt/L_0)K$ gives $\beta=-db,c=-da^2,\alpha=db^2$.
On $D$ the odd parts of $y,x$ are $atL_0,-2abtL_0$.
Thus the roots of $L_0$ have identical images or the derivative
vanishes at zero.

In II and III put $\Delta A=A-A'$, similarly $\Delta B$, and
$r=UV$. If $\Delta A\Delta B\ne0$, common points correspond to
the two roots of
$Rr'+r/R=r+r'-\Delta A\Delta B$, $R=U/U'$,
since $U-U'=-\Delta A$ determines both entries ($R\ne1$).
Equality of $G$ makes $R$ in II (use $3\mid n$ and $(8,5)=1$),
$R^3P/P'$ in III a fifth power in the root field.
All ensuing orders are taken on the base, so an integral order prime
to five remains prime to five after ramification of index at most two. If infinity moves, $\Delta A$
is nonzero there since anti-invariant quadratics vanish just at
fixed points. In II $\Delta B$ has a simple pole, giving root
orders $-1,5$. In III $r$ has a simple pole while $r'$ and
$\Delta A\Delta B$ are regular, giving one root of order zero.
Both cases fail. Hence take $P=1,t'=2a-t$. In II $R+1/R$ has a
pole of order four by degrees. In III write the roots $w_i^5$ with
$w_1w_2=t/t'$ as in \eqref{lowg:cheb}, taking conjugates in the
nonsplit case and rescaling by fifth roots of unity. The fifth powers
of $t'w_i$ have sum $t^5+t'^5-\Delta A\Delta B$ and product
$(tt')^5$. Thus $h=t'(w_1+w_2)$ is rational, polynomial of
degree at most one by integrality and growth of $t'w_i$.
By the same fifth-power identity
$\prod_{\zeta^5=1}(h-\zeta t-\zeta^{-1}t')=-\Delta A\Delta B$.
The five slopes $\zeta-\zeta^{-1}$ are distinct, impossible in degree two.

With one difference zero the common $U$ or $V$ is
$-(r-r')/\Delta B$ or $-(r-r')/\Delta A$ if $r\ne r'$.
In II $\Delta B\ne0$ by its pole or cubic term.
Moving infinity forces $P/P'$ a cube by $G$. For fixed infinity
translate to $t'=-t$. A nonzero root of the odd cubic $\Delta B$
gives coincident conics with at least one affine point of $D$,
impossible. Thus $\Delta B\propto t^3$. For fixed generic $U$
all projected coordinates have zero derivative at zero, unlike $G$.
In III $r\ne r'$ since fixing its pole and zero reverses the sign.
Moving infinity would force $P/P'$ or its cube a fifth power by
the respective formulas. Otherwise put $t=a+z,t'=a-z$.
The common coordinate is even of degree four in $z$. Then
$(t-q)U-t^3$ must be odd, forcing
$(a-q)U-a^3-3az^2=0$ contrary to $q\ne0$, or
$t^2(t-q)-V$ must be even, contrary to its cubic term.

If both differences vanish in III, $T^5P'-T'^5P$ has only fixed
roots by the coincident conic argument (a nonfixed pair cannot
both be $q$). This nonzero sextic is anti-invariant, so at the
two fixed points its orders are odd. One is at least three with
$P\ne0$: if infinity is fixed the affine difference is a quintic.
In an eigenbasis use a linear lift with local parameter reversed
in sign, ignoring overall sign in even weights. For generic fixed
$U$, $x=A+U,y=B+r/U$ and the retained quadratics agree to the
order of this root, hence so must $P^{-n}(QU-T^3)^{5n}$.
If $T\ne0$, its constant coefficient in $U$ and $\dot r=0$ give
$15\dot T/T=\dot P/P=5\dot T/T$, impossible for independent forms.
At $T=0$ the order is five but the coefficient of $U^{5n-1}$
has odd order three since $q\ne0$.

\subhead{Projection from $W$}
The fibre at infinity contains $J$, so the centre is off $J$, in
one ruling plane projecting to $J$. The zeros of $G|_J$ are exactly
the $O_i$ by the divisor there. On a smooth conic projection to $J$
has degree two. In I the orders $3n,5n$ cannot lie over one point.
In II and III three unequal orders cannot lie over two points.
At $q$ the combined order $5n(1+\lambda_1)$ exceeds twice the
order at $O_1$, which is $5n/3$ in II and $n$ in III by the simple
or double component $J$ at infinity. In II the other line at
infinity projects isomorphically onto $J$ but has no zero over $O_1$.
In III the crossing at zero is on $D$ and must project to some
$O_i$, impossible by injectivity on the corresponding component.

Undo translations. For a double line write the centre $[a:b:1]$.
At infinity set $T=1,s=P$. In III $sxy=Z^2$, so the projected
coordinates $x-aZ,y-bZ,sZ,s^2Z$ give generically modulo $Z^3$
\[
 x^{3n}y^n(1-Z/x-qZ^2/(xy))^{5n}
 \equiv (x-aZ)^{3n}(y-bZ)^n .
\]
Linear terms force $b=0$, mixed terms $q=0$.
In I at a finite root of $E$ the restriction to $y=0,Z=1$ must
be constant since $G|_J\propto y^{4n}$. Yet
$G=(-x-ct^3)^{5n/2}(1-Ev/y)^{5n}$ and $E$ has order two there.
At infinity set $y=1$. Then $s=-c E Z^2/(1+E xZ)$ and
$G=s^{3n}Z^{-n}(1-E(v_1+v_0s)Z/s)^{5n}/E^{5n/2}$.
Substitution gives nonzero leading value and logarithmic derivative
in $Z$ equal to $2nE(0,1)x$ plus a constant, impossible for a
multiple of $(1-bZ)^{4n}$ modulo $Z^2$.

\subhead{Genus three}
Put $s=L^2$, $\delta=LD$. Since $LZ=16/5-\delta$, some
$B_O$ has positive $L$-degree. Index on $L-4H/5,B_O$ gives
$(LB_O)^2\le3(16/5-s)$, so $s\le2$, with $LB_O\le2,1$
for $s=1,2$. If $s=0$ proportionality as in genus two gives
$L=2f$ for a conic pencil. Now $h^0(H)=4,h^1(H)=0$ by restriction,
so the same bundle argument gives splitting $(0,0,1)$ and coordinates
$[x:y:uP:uT]$. A horizontal contracted curve exists by $LZ>0$,
hence a constant section, say the $x$ vertex. A general ruling plane
cuts off exactly the reduced conic away from the vertex line by
birationality. Thus the line is triple and the transverse cubic
lacks its $x^2$ coefficient by the constant section. This gives
multiplicity four at the vertex.

Otherwise a fixed part $F>0$ would give
$0\le s-2LF+F^2$, forcing $s=2,LF=0,F^2=-2$ by parity
$K_MF=LF$. Then $L-F=2P$ for a free pencil, impossible since
$P^2=0,K_MP=1-2$. A composite net would be twice a pencil class
by completeness and rationality, impossible by square. A base
point thus requires $s=2$ and one simple point, giving a birational
net with smooth rational general member contrary to $p_a(L)=s-1$.
So $L$ defines a plane morphism of degree $s$.

\subhead{Chains of blowups}
On each smooth model write $H=H_0-\sum E_{ij}$ in total transforms.
Nefness allows at most one centre proximate to each centre; thus all
chains are free. On one chain put $F_j=E_j-E_{j+1}$, $F_k=E_k$.
The last curve has $H$-degree one and misses $D$ by \eqref{univ}.
The connected nonfinal chain has $\sum_{j<k}DF_j\le1$ by
\eqref{lowg:fixed} (zero off $C$). Thus $DE_j=\sum_{h\ge j}DF_h$
consists of $d_i<k_i$ initial ones followed by zeros, so blowing down
preserves smoothness of $D$. For a contracted smooth transform $R$
using $\ell_i$ initial centres, suppose $B_O-R$ consists of nonfinal
curves and $B_O$ subtracts only zeros and ones $z_j$. Summing on
the chain gives $\sum z_j=\ell_i$; $B_OF_j=z_j-z_{j+1}\le0$ for
$j<k$ places the ones last: any such $F_j$ outside $B_O$ misses it.
At most one such $R$ over distinct points uses a proper nonempty
initial segment of a chain, since it meets the contracted chain.

\subhead{The plane}
For $s=1$, $H=4L-\sum E_{ij}$ with $\sum k_i=11$.
For $B_O=aL-\sum z_{ij}E_{ij}$ with $a>0$,
Cauchy--Schwarz gives $16a^2\le11\sum z_{ij}^2\le11(a^2+3)$,
so $a\le2$. Then $4a=\sum z_{ij}\le\sum z_{ij}^2\le a^2+3$ forces $a=1$
and four ones. Each such fibre thus contains one line transform
$R$ using four centres. The plane image of $D$ is smooth rational,
so $\delta=1,2$, $\sum d_i=4\delta-4$.
Let $w_R$ be the weights in $5Z$ and $u_+=\max(u,0)$.
Comparison of degrees and chain sums, then $B_OR\le0,B_OD=1$, give
\[
 \sum w_R=16-5\delta,\quad \sum_R w_R\ell_i(R)=4k_i-5d_i,\quad
 \sum_i(2\ell_i-k_i)_+\ge1,\quad
 \sum_i(\ell_i+d_i-k_i)_+=\delta-1 .
\]
Each pair of the $r$ lines shares one chain with smaller usage one
by disjointness. Shared chains of length greater than one therefore
have exactly two lines with usages $1,k_i$.

For $\delta=1$ all $d_i=0$ and $w_R\ge5/3$ by $DR=1,R^2=-3$.
Every chain is used and none admits three lines. Unshared chains
have total unused length $\Delta=11+\binom r2-4r>0$.
Thus one weight $w>4$, unique since one line uses each shared chain
fully. All deficits occur on its unshared chains where $k_i=w\ell_i/4$.
It uses one centre on each of $r-1$ shared chains of lengths at least
two. Thus $2\ell_i>k_i$ somewhere unshared gives $w<8$, so
$\Delta=(w/4-1)(5-r)<5-r$ contrary to
$\Delta-(5-r)=(r-3)(r-4)/2$.

For $\delta=2$ each line selects a chain with
$\ell_i=k_i-d_i+1\ge2$. These chains are distinct and
$w_R\le4-(d_i+4)/\ell_i\le11/4$. Thus $3\le r\le4$ by
$\sum w_R=6,\sum d_i=4$. An unselected chain with $d_i>0$
would have $d_i=1$, $k_i\ge2$, no full usage and
$4k_i-5\le(11/4)(k_i-1)$, impossible. Chains with $d_i=0$
are shared, those with $d_i=1$ have a full usage and one with
$d_i=2$ has a single usage $k_i-1$. If $m_i$ lines use chain $i$,
then $4r=11+\sum(m_i-1)-(4-r)$,
$\sum\binom{m_i-1}2=\binom r2-3r+7=1$.
Thus three lines meet at a chain of length one with weights summing
to four. The fourth has weight two and three distinct crossings,
so its selected chain uses at most two centres, giving $2\le4-5/2$.

\subhead{The double plane}
For $s=2$, $K_M+L$ is effective by adjunction to an elliptic member
and is $L$-trivial. While nonzero, negativity gives a component
of negative canonical degree, hence an $L$-trivial $(-1)$-curve.
Contracting successively gives $L=-K_Y$ on a weak del Pezzo
surface of degree two. Since $K_M^2=-1$, $H=2L-E_1-E_2-E_3$.
Nefness precludes centres on anticanonically trivial curves.
Contract the common trivial curves, namely the nonfinal curves
and the roots of $Y$ of rank at most seven.

The positive $L$-degree components $R_i$ of $Z$ are unique in
their fibres, map isomorphically to lines since $LB_O\le1$, have
square $-3$ and use two centres. With corrections as in genus two,
\[
 \lambda_i=\gamma_i/(3-b_i),\quad c_D+\sum\lambda_i\gamma_i=6/5+\delta,
 \quad 16/5-\delta=\sum\lambda_i\le\sum 1/(3-b_i)\le6/5.
\]
Indeed each numerical pullback is bounded by $B_O$ by its
nonpositive root intersections and coefficient one on $R_i$,
so $\gamma_i\le1$. Project $L-4H/5$ onto the mutually orthogonal
projected lines for the last bound. On each chain
$\sum\lambda_i\ell_i=4k/5-d$, and $\sum d=2\delta-4$.
For $\delta=3$ this requires a single chain with $d=2$. All lines
and $D$ meet the same $A_2$ end, giving $\gamma_i,b_i\ge2/3$,
$\lambda_i\ge2/7>1/5$. Thus $\delta=2$, $\gamma_i=1$ and $c_D=2$.
After the common contractions $D,R_i$ remain smooth by their finite
birational maps to $C$ and the corresponding lines. Their directions
differ since $H$ contracts only the latter. Thus a singular joint gives
$\gamma_i<1$ as in genus two, so $D$ needs four separate ranks on $Y$.

For three separate centres each pair carries weight $2/5$, hence
one line since $\lambda_i\ge1/3$, with correction $1/2$.
For lengths one and two the lines using both or only the longer
carry weights $4/5,2/5$. Only one can use both since it meets the
contracted chain. Their corrections $7/4,1/2$ leave $7/4$ on $Y$
after subtracting $1/2$ for the chain. For length three one line
has correction $13/6$ including $2/3$ from the chain. Thus at
least three more ranks on $Y$ are needed, with equality at total
rank seven only for nodes by the half-rank bound. The anticanonical
double plane is flat by Cohen--Macaulayness with trace splitting
$\OO\oplus\OO(-2)$ by the canonical formula. Its reduced quartic
branch has at most six singular points by the genus formula.

\subhead{Genus four}
The defect two permits a line, two lines or a smooth conic.
For skew lines use coordinate pairs $[X:Y]$. The equation is
$A_{2,3}+B_{3,2}$ by bidegrees, with inverse parametrization
$[-AX:BY]$ on $\PP^1\times\PP^1$. The forms are coprime and at
common zeros one differential is nonzero, else the joining line
is also singular. The base ideals $(u,v^{k_i})$ therefore give
$H=(3,3)-\sum E_{ij}$, $\sum k_i=13$. The chain argument makes
the image of $D$ smooth rational, hence of type $(1,b)$ up to
exchange, $b=1,2$ by nonplanarity and the bound $12/5$ on both
degrees. Here $\sum d_i=3(1+b)-4$.

Besides nonfinal curves only rulings can occur in $Z$, by the
inverse formula. Each uses three centres and contracts to a
distinct point. It occurs simply in $B_O$ since the coordinate
on the corresponding singular line pulls back as a transverse
parameter. Thus $B_O$ subtracts three ones by \eqref{lowg:fixed}.
For types $I=(0,1),J=(1,0)$ of counts $r,s$, the plane formulas
become $\sum_I w_R=12-5b,\sum_J w_R=7$ with identical chain sums
and last equality for $\delta=1,b$ respectively.
Opposite types share one chain with usages $1,k_i$, equal types
share none. Thus $1\le r,s\le3$. For $b=2$ each $J$ selects a
chain as before, giving $w_R\le4-(d_i+4)/\ell_i\le7/3$.
Equality throughout exhausts the chain weight and all three centres
on each $J$, leaving no crossing with $I$.
For $b=1$, $\sum d_i=2$ implies every chain is used, and shared
chains have $d_i=0$. Unshared chains have unused length
$13+rs-3(r+s)\ge4$. If all weights were at most four, each
deficit would be at most $\lfloor5d_i/4\rfloor=d_i$.
Thus some $I$ after exchange has weight $w>4$. At every crossing
it uses one centre and the opposite weight is $4-w/k_i$ with
$k_i\ge2$. If $r=1$, $w=7,k_i\le3$ give total at most five.
Otherwise another crossing requires $k_i=2$, giving total below six.

\subhead{A varying tangent}
For the single line $x=y=0$ transverse defect two forces a double
point with repeated tangent. If varying, the leading term is
$h(z,w)(yz-xw)^2$ after coordinates by factoring the binary cubics
as a common factor times a primitive square. Blow up with
$(x,y)=t(u,v)$, $V=vz-uw$. The ruling cubics have form
$hV^2+t V b+t^2 c+t^3 e=0$, $b,c$ linear in $z,w$ and $e$ independent
of them, since the transverse defect remains one.
Blow up $t=V=0$. The directions $[V:t]$ form $Y=\mathbb F_2$
by their opposite weights. Write $S_0=(t=0)$ for the negative
section, $f$ a fibre and $L=S_0+2f$. Projection from the double
point of the cubics gives a relative linear equation over $Y$.

Locally write $(z,w)=a(u,v)+V(z_1,w_1)$, $vz_1-uw_1=1$, and
$(V,t)=r(A,B)$. After division by $r^2$ the equation in $[a:r]$
is $aF+rG=0$, where (subscripts denote evaluation in $z,w$ at
$(u,v)$ and $(z_1,w_1)$, respectively)
\[
 F=h_0A^2+b_0AB+c_0B^2,\qquad
 G=h_1A^3+b_1A^2B+c_1AB^2+eB^3.
\]
At $B=0$ the nonzero linear form $h$ cannot vanish on both basis
vectors. At a common zero a full fibre maps
to a line generically off the centre, where both ambient blowups are
isomorphisms. A common curve of zeros would give reducibility, and
simultaneous zero differentials at a common zero would give another
singular line. Hence the base ideals are $(a',b'^k)$ in regular
parameters; their graphs have at worst $A_{k-1}$ singularities.
Resolution by the free chains away from $S_0$ is crepant.
For total ambient exceptional divisors $E,F$, $f=H-E,S_0=E-F$,
$K_M=H-E-F=L-H$ by adjunction. Hence $K_Y=-2L$ gives
$H=3L-\sum E_{ij}$ with $\sum k_i=13$.

Put $p=[0:0:u:v]$ where $h(u,v)=0$. Since $t=rB$,
$B=0$ maps to $p$, while $r=0$ gives $F=0$ and maps to
$[0:0:u:v]$. A full direction fibre here requires $h_0=b_0=c_0=0$.
Thus besides nonfinal curves and $S_0$ only the transform $R$ of
the direction fibre over $p$ can occur in $Z$. It must by nonintegrality
of $LZ$, so $S_0$ occurs too. Write the image of $D$ as $aS_0+bf$,
$1\le a\le b/2$ since fibres have degree at most three.
The two coefficients $12/5-a,24/5-b$ give $b\le4$.
Write $B_p=sS_0+cf-\sum z_j E_j$, $s,c\ge1$.
Index gives $c^2\le3(36/5-2)$, so $c\le3$ and
$3c=\sum z_j\le\sum z_j^2\le3-2s^2+2sc$ forces $s=c=1$
with three ones. Chain sums $(24-5b)\ell_i=4k_i-5d_i$ give
$k_i=\ell_i+5m_i,d_i=(b-4)\ell_i+4m_i$, $m_i\ge0$ integral.
Since $B_pR=1-\sum(2\ell_i-k_i)_+\le0$, some $2\ell_i>k_i$,
forcing $m_i=0$ there and $b=4$. Now $d_i\le k_i-\ell_i$
throughout, so $B_pD=b-a\ge2$, contradicting \eqref{lowg:fixed}.
This proves Proposition~\ref{lowg:restriction}.\hfill$\square$

\subsection{A reduced plane double conic}\label{cn:conic}

\begin{proposition}\label{cn:main}
An integral quintic of sectional geometric genus four and multiplicity
at most three, singular along a reduced plane conic $B$ (possibly two
lines), admits no companion for a smooth rational quartic.
\end{proposition}

\subhead{The blowup}\label{cn:model}
Transverse nodes or cusps along $B$ exhaust defect two. For
$B=(x=q=0)$ of degrees $(1,2)$, unmixedness of $(x,q)^2$ gives
$F=x^2A+xqP+q^2l$, $l|_{x=0}\ne0$. On $W=\operatorname{Bl}_B\PP^3$
with exceptional divisor $E$, the strict surface $X\sim5H-2E$
resolves the general transverse singularities. In normal coordinates
$t,tv$ at a smooth point of $B$ with parameter $z$,
\begin{equation}\label{cn:chart}
 W_0=A_2(z,v)+t A_3(z,v)+O(t^2)=0
\end{equation}
with subscripts the binary degrees. On a whole fibre $A_2(0,v)=0$
identically. The quadratic $A_{2,z}$ and cubic $A_3$ cannot both
vanish identically there by the multiplicity bound.

At a crossing $o$ take $q=yz$. In the finite chart
\begin{equation}\label{cn:node}
 yz=xv,\qquad W_1=A+vP+v^2l=0 .
\end{equation}
At the ambient node, if on $X$, multiplicity gives $dW_1\ne0$,
leaving a quadratic of rank at least two on elimination. On a whole
fibre $A(o)=P(o)=l(o)=0$ and $W_{1,y}$ or $W_{1,z}$ has degree two
in $v$ by $l$. Thus $X$ is generically smooth on each fibre, hence
normal by complete intersection, with isolated hypersurface singularities.

The strict plane $\Pi\sim H-E$ has normal bundle $\OO(-1)$ and
cuts the smooth Cartier residual line $\Lambda=(l=0)$, disjoint
from $\Sing X$. Adjunction gives $K_W+X\sim\Pi$, $K_X\sim\Lambda$,
$\Lambda^2=-1$. The incidence equation $xv=qu$ in the projective
bundle of the generators (also at $o$) has ideal of relative degree
$-1$, with vanishing direct images. Thus $\OO_W,\OO_W(\Pi)$ have
cohomology of $\OO_{\PP^3}$; duality for $\OO_W(-X)$ gives
$h^1(\OO_X)=0,h^2(\OO_X)=1$.

The centre ideal is invertible on $C$, so $D\simeq C$; its directions
at the whole fibres $R_i$ are distinct by the blowdown differential.
Intersect \eqref{univ} with $\Lambda$ using $\Lambda R_i=1$:
\begin{equation}\label{cn:relation}
 D+\sum_{i=1}^m\lambda_i R_i\sim_{\QQ}4H/5,\quad
 \lambda_i>0,\quad \Lambda D=0,\quad ED=4,\quad\sum\lambda_i=4/5 .
\end{equation}
All whole fibres lie over $B\cap(l=0)$, so $m\le2$ unless
$\Lambda$ maps onto a component $B_1$. Then every point of
$C\cap B_1$ has a whole fibre since $\Lambda$ misses $D$.
Restriction to $\Lambda$ gives $\ord_p(G|_{B_1})/(5n)=\lambda_p$
at such points. Thus \eqref{horizontal}, with $ER_p=-1$ and
horizontal degree two on each incident component, gives
$\ord_p(E|_D)=3\lambda_p$ except at $o$, where one adds
$2\ord_o(G|_{B_2})/(5n)>0$ if marked. Hence $o\in C$ by
the sum, and the lists in this case, crossing first, are
\begin{equation}\label{cn:weights}
 (4/5),\qquad (7/15,1/3),\qquad (2/15,2/3),\qquad
 (2/15,1/3,1/3).
\end{equation}

\subhead{Orders and ranks}\label{cn:marks}
Write $r$ for total Jacobian order along a marked curve on $X$.
Then
\begin{equation}\label{cn:gradient}
 r_D\le9,\qquad r_{R_i}\le3,\qquad
 r_{R_i}\le2\text{ for two fibres with distinct residual line}.
\end{equation}
In \eqref{cn:chart} the original gradient divided by $t$ is
$(tW_{0,z},tW_{0,t}-vW_{0,v},W_{0,v})$. Thus a joint at which
$W_{0,v}$ has order on $D$ exceeding the Jacobian order costs an
extra unit. On $R_i$ use $A_{2,z},A_3$, the former nonzero for
simple zeros of $l|_B$ by the plane direction. In \eqref{cn:node}
the gradient divided by $x$ is
$(xW_{1,x}-vW_{1,v},xW_{1,y}+zW_{1,v},xW_{1,z}+yW_{1,v})$,
signed Jacobian minors. The minors on a whole fibre generate
$(vW_{1,y},vW_{1,z})$ there. The omitted direction lies on
$\Lambda$, smooth and disjoint from $D$. This proves the bounds
by $ED=4$ and the original order bound thirteen on $C$.

On the minimal resolution $M$ write $K_M\sim\Lambda-Z$ with $Z$
effective integral exceptional by negativity and minimality.
Use bars for numerical pullbacks and unbarred letters for transforms.
For $P_0=(-E_iE_j)^{-1}$ at a singularity, a mark contributes
$z_i+(P_0)_{ii}$ by \eqref{markmatrix}, with $z_i$ from $Z$,
and a joint has mixed entry $(P_0)_{ij}$, or one if smooth.
Write $\bar D^2=-2+c_D$, $\bar R_i^2=-3+b_i$ using the summed
corrections and $\gamma_i=\bar D\bar R_i$. Then
\begin{equation}\label{cn:equations}
 \lambda_i=\gamma_i/(3-b_i),\quad c_D+\sum\lambda_i\gamma_i=26/5,
 \qquad \sigma=\sum\lambda_i/\gamma_i\le6/5 .
\end{equation}
Indeed projecting $\Lambda$ off $H,\bar R_i$ leaves square
$-6/5+\sigma\le0$.

\label{cn:rank}Let $\mu$ count the marked Du Val ranks, each joint
once, $e=\mathbf1_{\sigma=6/5}$. If $Z=0$, contracting $\Lambda$
gives a K3 surface since $K_M\sim\Lambda$ and Leray for Du Val
points gives $h^1(\OO_M)=0$.
Then $h^{1,1}(M)=21$, so $\mu\le19-m+e$ by the projection.
Otherwise contraction gives canonical class $-Z$, hence a ruled
surface, rational by Lemma~\ref{lowg:ruled} on the birational
minimal resolution of the normalization. Leray gives one
point $p$ of geometric genus one and otherwise Du Val singularities,
since $\chi(\OO_X)-\chi(\OO_M)=1$. For $N$ exceptional components
over $p$ and $d=-Z^2\in[1,3]$ by Lemma~\ref{elm:cycle},
$\rho(M)=11+d$ gives
\begin{equation}\label{cn:ratrank}
 \mu\le9+d-N-m+e\le12-m .
\end{equation}

Here $p$ must be marked. Otherwise let $\epsilon_i$ be the positive
part of the sum of the two joint corrections minus half its rank.
Then $\epsilon_i\le\min(\gamma_i,1-\gamma_i)$ by the genus-two
joint formulas (positive only on $A_1,A_2,A_3$).
Set $u_i=b_i-\epsilon_i+\lambda_i(1-\gamma_i)$.
The isolated half-rank bound and \eqref{cn:equations} give
$\mu/2\ge22/5+\sum u_i$,
$u_i\ge\max(0,3-1/\lambda_i)$ since $b_i\ge\epsilon_i$.
For $m=1,2$ the sums are at least $7/4,6/7$ respectively, by
concavity of $6-1/t-1/(4/5-t)$ on $[1/3,7/15]$ in the latter
case when both weights exceed $1/3$. For $m=3$, $\lambda_i=2/15$
gives $\gamma_i\le2/5$, so
$u_i\ge1/2-2/5+(2/15)(3/5)>1/10$.
This gives $\mu\ge13,11,10$ respectively, contradicting
\eqref{cn:ratrank}.

\subhead{Enumeration}\label{cn:elliptic}
We specify the calculation of \texttt{conic\_check.py}. We count
vector and spin labels separately at isolated $D_4$ marks.
By Lemma~\ref{elm:cycle}, marks satisfy $z_i=1$. A single component
gives $P_0=(1/d)$; otherwise all are smooth rational. A graph cycle
(including a double edge) exhausts $Z$ with coefficients one since
proper subcycles have genus at most zero. List the cycles and trees
with $2\le N\le9+d\le12$ by adjoining leaves up to isomorphism.
Set $E_i^2=-2-u_i$, $u_i\ge0$, and solve
$(2+u_i)z_i-\sum_{j\sim i}z_j=u_i$, $\sum u_i z_i=d$ in positive
integral $z_i$. Indeed there is at most one vertex with $u_i>0,z_i>1$,
then $u_i=1,z_i=2,3$. Root a tree there or arbitrarily otherwise.
The ratio to a parent is $(2-\sum\text{child ratios})^{-1}$,
so the root equation and normalization $\min z_i=1$ suffice.
At the exceptional root $2-\sum\text{child ratios}$ is $-1/2$
or $-2/3$, otherwise zero.
Distribute remaining $u_i$ on coefficient-one vertices with repeats.
Inversion gives $1010$ distinct pairs $(N-d,(P_0)_{ii})$ and
$9126$ quadruples adjoining $(P_0)_{jj},(P_0)_{ij}$, allowing $i=j$.

For the rational case first place $p$ on $D$ alone, one $R_i$ alone
or their joint. Charge order two on each incident curve, since
quadratic rank at least two gives Du Val and in rank one the
tangent lies in the double plane. Fill every remaining joint from
the genus-two list and each fibre by a multiset of isolated marks
from Section~\ref{sharedade}, bounding rank and orders as above.
For $D_N$ joints allow also both corrections one and relax order
on $D$ to two. Determine weights by \eqref{cn:equations} and
combine unordered lists of one to three fibres with sum $4/5$,
allowing order three on two fibres only for \eqref{cn:weights}.
Complete $D$ by all multisets giving the missing correction.
Include the endpoint $N-d=9$: \eqref{cn:ratrank} forces
$m=e=1,\mu=0$. Then $\lambda=4/5$, $\gamma=2/3$, so the joint
is singular and must be $p$. Its required inverse entries
$((P_0)_{ii},(P_0)_{jj},(P_0)_{ij})=(11/3,7/6,2/3)$ follow from
\eqref{cn:equations} after subtracting one from both corrections.
None of the $2807$ quadruples at this endpoint has first diagonal
entry $11/3$.
Discard excess rank, order or $\sigma$ throughout. The rational
output, grouping graphs with identical numerical data and numbering
cycles from zero, is
\[
\begin{array}{cllr}
 m&p&\text{additional conditions}&\text{count}\\ \hline
 1&R\text{ alone}&A_2(1,1)\text{ joint},\ 8A_1\text{ on }D&1\\
 2&R_1\text{ alone}&\text{smooth and }A_1\text{ joints},\ 8A_1\text{ on }D&1\\
 1&\text{six-cycle joint}&u_4=3,\ \text{marks }0,3&7\\
 1&\text{four-cycle joint}&u_0=u_2=1,\ \text{both at }0,\ A_1\text{ on }R,\ 6A_1\text{ on }D&1
\end{array}
\]
In the first two rows $r_D=9$. The second has weight $1/5$ at
the node, so the residual line is distinct, and a crossing fibre
would preclude a second. The smooth joint therefore costs an extra
unit by $W_{0,v}=0$.

In the first row $r_R=3$. Over a smooth base point this forces
$A_{2,z}=0$ identically, so $E$ contains $2R$ and $t$ has order at
least $2\gamma=4/3$ on $D$ at the joint. Thus $W_{0,v}\in(z^2,t)$
costs an extra unit. Over $o$, the ambient node is necessarily the
$A_2$ joint by quadratic rank. For distinct residual line the two
quadratics $W_{1,y},W_{1,z}$ on $R$ have degree two and are proportional
by $r_R=3$. Both constant terms are nonzero by order one at $v=0$.
Thus $yz-xv$ restricted to $dW_1=0$ has rank three, impossible.
For coincident line $\ord_o(E|_D)>12/5$. Since $W_{1,v}$ vanishes
at the joint, all three divided partials have order at least two,
again an extra unit.

On the six-cycle $d=3$, so the maximal ideal gives $-Z$ by
Lemma~\ref{elm:cycle}. Its tangent map has component degrees $u_i$,
contracting the connected complement of vertex four and identifying
the two distinct tangent directions. For the four-cycle contract
$\Lambda$. Now $D,R$ are disjoint $(-1)$-curves meeting $E_0$.
Write $P,F_1,\ldots,F_6$ for the roots over the further nodes
on $R,D$. Contract $R,P,E_0,E_1$ successively. Indeed $R$ makes
$P^2=-1,PE_0=1,E_0^2=-2$, so contracting $P$ makes $E_0^2=-1$,
then $E_0$ makes $E_1^2=-1,E_1D=E_1E_2=1$. Finally $D^2=1$,
$DE_2=1,E_2^2=-2$, with $D$ smooth and $F_i$ untouched.
On this rational surface of rank eight $|D|$ gives a birational
plane morphism by restriction to $D$. The disjoint $E_2,F_i$ map
to seven lines each using three blowup centres, each pair sharing
one. Thus the numbers $a_j$ through the centres have
$\sum a_j=\sum\binom{a_j}2=21$, forcing all $a_j=3$. The centres
are proper since lines separate after one blowup. Each pair of
centres lies on a listed line by counting. The four outside one
line form a projective frame with collinear diagonal points, impossible
since the standard frame gives $[1:1:0],[1:0:1],[0:1:1]$.

\subhead{The K3 case}\label{cn:k3}
Contracting $\Lambda$ gives a K3 with nef and big class $H+\Lambda$ (square six).
Riemann--Roch makes one sign of an integral class $V$ with
$V^2=-2$, $V\Lambda=0$ effective on the K3. If $VH=0$, its pullback
is an integral combination of contracted curves disjoint from
$\Lambda$, independent by negative definiteness. Thus for the classes
below (orthogonal to unmarked roots), $V$ belongs to the marked root
lattice. If $0<VH<4$, effectiveness gives $VD\ge0$ since $HD=4$.

For multiples $h$ of the least common denominator of $4/5,\lambda_i$,
the exceptional correction to $hD+\sum h\lambda_iR_i$ is integral
as a numerical class by \eqref{cn:relation}. Reducing modulo
integral roots gives either norm zero or an even norm at least four
by the obstruction. At an $A_{N-1}(j,k)$ joint the residue is
$hj+h\lambda_i k\bmod N$; use Section~\ref{sharedade} elsewhere.
Testing successive multiples until the residue vanishes leaves
$22,80,1$ lists for one, two, three fibres.

We describe a common test on all $103$ lists.
For $V=hD+b(H+\Lambda)+\sum r_i(R_i+\Lambda)$ put
$d=VH=4h+6b+\sum r_i$, $a=4h/5+b$, $c=b+\sum r_i$ and
$x_i=r_i-h\lambda_i$. Projecting off the roots,
\[
 s=\bar V^2=5a^2+c^2-\sum_i(\gamma_i/\lambda_i)x_i^2,
 \qquad
 \bar V\bar D=4(d-c)/5+\sum_i\gamma_i x_i.
\]
In each root block subtract integral roots to replace the
fractional part by a shortest representative of its residue.
Its norm $\kappa$ is given by Section~\ref{sharedade}, using the
residue $hj+r_i k\bmod N$ at a joint. If $s-\kappa=-2$ and
$d=0$, the obstruction applies: the resulting root is not in the
exceptional lattice since either its projection or residue is
nonzero. If $d=1$ and all blocks met by $D$ are of type $A$, take
the shortest representatives at the $D$ marks in the common
Weyl chamber. At an $A_{N-1}$ block met by $D$ at $j$, this
subtracts $\min(j,v)-jv/N$ from $\bar V\bar D$, with $v$ the
residue between zero and $N-1$. If the resulting intersection
is negative the same obstruction applies. Trying
\[
 (h,b)=(0,-1),(2,-1),(6,-5),(5,-4),\quad d=0,1,
 \quad -3\le r_i\le6
\]
excludes $91$ lists at $d=0$ and one at $d=1$
(\texttt{conic\_check.py}).

On the eleven remaining lists the joint corrections satisfy
$\gamma_i=2/3$, $\lambda_i=4/(5m)$. Use the lattice on
$\Lambda,R_i$ and the marked roots of rank $\ell=1+m+\mu$:
its Gram matrix is nonsingular since the square on projecting
$\Lambda$ off roots and fibres is $1/5$.
Use squares $-1,-3$ and incidences $\Lambda R_i=1$,
disjoint fibres and attachments to the indicated vertices.
For $p=2,3$ let $W$ be its radical modulo $p$ of dimension $r$.
The kernel of the map to $H^2(M,\mathbb F_p)$ is a subspace
of $W$ of dimension at least $a=\lceil(r+\ell-23)/2\rceil$,
by unimodularity in rank $23$. Whenever $W$ is supported on
roots, each nonzero kernel vector must have even reduced norm
at least four after division by $p$, by Lefschetz $(1,1)$
and the Riemann--Roch obstruction. The norm in an $A_{N-1}$
block is $N(p-1)/p^2$ for nonzero order-$p$ residue, and is
one in a $D_4$ block at two.

Also the kernel must contain the order-$p$ residue of the
known class $hD+\sum h\lambda_iR_i-(4h/5)H$ whenever its
order in the root discriminant group is divisible by $p$;
take the least common denominator $h$ as before and multiply
this class by its order divided by $p$. Thus start with this
line in $W$, or zero if none. Extend by adjoining vectors
until the dimension reaches $a$, rejecting every subspace
with a nonzero member of forbidden norm. This single finite
test in \texttt{conic\_check.py}, using the indicated Cartan
matrices, excludes the remaining eleven lists.
This proves Proposition~\ref{cn:main}.\hfill$\square$

\subsection{A fixed tangent plane along a double line}\label{sec:fixed-plane}

Suppose the sole singular curve is $B=(x=y=0)$, the sectional genus
is four, the transverse double tangent plane is fixed, and all
multiplicities are at most three. Take the plane to be $x=0$.
The transverse defect two excludes a pure $y^3$ term of normal
degree three. Thus the equation and the two charts after blowing up
$B$ and then its tangent section are
\[
 x^2A+xy^2P+y^4l=0,\quad
 \begin{cases}
 x=y^2v& v^2A+vP+l=0,\\
 (x,y)=(s^2u,su)& A+uP+u^2l=0 .
 \end{cases}
\]
Here $A,P,l$ have degrees $3,2,1$, and subscripts zero denote
restriction to $B$. We have $A_0\ne0$. When $l_0=0$ absorb its
$x$ term into $P$ and normalize $l=y$ by integrality.

\subsubsection{The cubic pencil}
On the strict surface $X$ write $E,F$ for the total first and second
exceptional divisors and $f=H-E$ for the pencil. Over each root $p$ of $A_0$
of multiplicity $m=m_p$ there is a contracted section $R_p=(u=0)$,
and over each common zero of $A_0,P_0,l_0$ also a contracted fibre
$S_p$ of the second blowup. The surface is normal. Indeed the blowups
exhaust the general transverse defect. At a repeated root the
$u$ derivative on $R_p$ is the binary quadratic
$P_0(p)+s A_y(p)+s^2 A_x(p)$, nonzero by the multiplicity bound.
On $S_p$ use the derivative along $B$ if $l_0\ne0$, and otherwise
the $y$ derivative with constant term one in $v$.
The pencil has smooth plane cubic general member by generic
smoothness, since the second blowup affects only one fibre.
By the charts and adjunction,
\[
 E-F=\sum m_p R_p,\qquad f_0=\Lambda+F,\qquad
 K_X=\Lambda=H-E-F,\qquad H\sim2f-\Lambda+\sum m_pR_p .
\]
Here $f_0$ lies over $s=0$ and $\Lambda=(v=0)$ is a smooth line in
the smooth locus, with square $-1$. Also $\chi(\OO_X)=2$ by the
ambient divisor sequence and duality, since the adjoint divisor is
the strict plane with normal bundle $\OO_{\PP^2}(-1)$.

Write $W=\divi_X(G)/(5n)=D+\sum(\mu_p R_p+\lambda_p S_p)
\sim_\QQ 4H/5$ as in \eqref{univ}, with absent terms zero.
Since $\Lambda R_p=0$, $\Lambda S_p=1$, we have $\Lambda D=0$
and $\sum\lambda_p=4/5$. Thus the four zeros of $x|_C$, counted with multiplicity, lie on $B$.
Locally put $\alpha=\ord_C x$, $\beta=\ord_C(x,y)$ at a contact,
zero elsewhere, and suppress $p$. The orders of $F,E-F$ are
$b=\alpha-\beta$, $\delta=2\beta-\alpha$. Hence
$t=\sum\beta\in\{2,3\}$ by nonplanarity,
$e=fD=\sum b=4-t$ and $\sum\delta=2t-4$.
Since $fR=FR=1$, $FS=-1$ and $(E-F)S=1$, we get
\begin{equation}\label{fix:joint}
 R^2=-2/m,\quad DR=\delta/m,\quad RS=1/m,\quad
 2\mu=\lambda+\delta,\quad -\lambda S^2=\gamma+\mu/m,\qquad \gamma=DS,
\end{equation}
where the formulas involving $S$ apply when it exists.
Mixed intersections of $D$ with contracted curves are at most one
by pulling back a linear form cutting $C$ simply there. Their tangents
are distinct, as are those of $R,S$ at their junction. For $m=1$
this junction is smooth and cannot contain $D$, since both tangent
directions are contracted. A point over $p$ on $D$ with $\delta>0$
lies on $R$, and if also $b>0$ it lies at $s=u=0$.

\subsubsection{Rank and correction}
On the minimal resolution $M$ write $K_M=\Lambda-Z$. Sum
\eqref{markmatrix} over each curve. Adjunction and $WD=16/5$ give
\begin{equation}\label{fix:c}
 c_R=2-2/m,\qquad c_S=3+S^2,\qquad
 c_D=26/5-\sum(\mu\delta/m+\lambda\gamma).
\end{equation}
For $Z=0$ contracting $\Lambda$ gives a K3 surface, so $\rho(M)\le21$.
Otherwise the contraction has canonical divisor $-Z$, hence $M$
is rational by Lemma~\ref{lowg:ruled} applied to the birational
minimal resolution of the normalization. Leray gives a unique
point of geometric genus one, all others Du Val. Write $d_*=-Z^2$
and $N_*$ for the number of components of $Z$. By
Lemma~\ref{elm:cycle}, $1\le d_*\le3$ and $\rho(M)=11+d_*$.
In both cases reserve one rank for $H$, one for each specified
contracted curve on $X$ and all specified exceptional ranks over $X$,
by negative definiteness on contracted curves.

The following table gives the remaining arithmetic. For a rank
allowance $h$ out of $21$ and required remaining correction $c$ on
$D$, the third column gives all sums of the norms of the fifth
multiples in Section~\ref{sharedade} when $Z=0$. When $Z\ne0$
and the genus-one point is outside the reserved ranks, every row is
impossible.
\[
\begin{array}{ccc@{\qquad}ccc}
 h&c&\text{norms}&h&c&\text{norms}\\ \hline
 15-5k&(22-6k)/5&2\ (k=0,1,2)&0&4/5&\varnothing\\
 12&17/5&1&12&41/10&\varnothing\\
 14-a&23/5-a/4&\varnothing\ (3\le a\le14)&10&4&4\\
 9&23/6&23/6&&&
\end{array}
\]
In \texttt{FixedPlane\_independent.py} process each Du Val triple
of rank, correction and fifth norm, updating the attainable norms
at each rank and correction in increasing rank to allow repetitions.
For the rational case first
replace $h$ by $h-10+d_*-N_*$ and subtract from $c$ either zero or
$1+Q_{ii}$ for a mark of $D$ on $Z$, where $Q$ is the inverse
negative intersection matrix. By the cycle lemma a positive-genus
component gives the singleton $Q=(1/d_*)$. Otherwise the graph is
a tree or a cycle of rational curves (including a double edge), since
a reduced cycle has genus one and must exhaust $Z$. For both this
test and the one below enumerate graphs through $N_*=7+d_*$,
with diagonal $2+t_i$ of $Q^{-1}$, $t_i\ge0$, $1\le\sum t_i\le3$.
Keep positive definite matrices with $z=Qt$ positive integral,
$t^Tz=d_*$, by adjunction, and use only marks $z_i=1$.

For $Z=0$ the same K3 Riemann--Roch obstruction as in
Section~\ref{cn:k3} applies to contracted curves perpendicular to
$\Lambda$: their nonintegral combination cannot be an integral class
of square $-2$. Thus the fractional terms of the numerically trivial
pullback of $5W-4H$, reduced modulo integral exceptional combinations,
cannot have total norm two.

\subsubsection{Nonzero restriction of the linear form}
Here $l_0\ne0$. There is one $S$, with $\lambda=4/5$.
Write $F=S+\Sigma$, so $-S^2=1+S\Sigma>1$. The directions of
$\Sigma$ on $S$ are the roots of
$q=A'_0(p)+uP'_0(p)+u^2l'_0(p)$, differentiating along $B$.
By \eqref{horizontal} the order $w$ of $G|_B$ at $p$, divided by
$5n$, satisfies $2w=b-4/5+\mu$.

\subhead{Distinct roots}
By Lemma~\ref{trace} the two branches have models $UV=s^r$ and
$UV=s^{r'}$, with the appropriate local exceptional parameter.
Thus $-S^2=1+1/r+1/r'$. Each branch maps simply to $B$, so gives
order $w$. If $m=1$ and $D$ meets $R$, then $\delta=1$, $b=0$,
$w=1/20$. Both orders are $4/(5r)=4/(5r')$, costing thirty ranks.
Otherwise for $m=1$ the missed branch gives $w=4/(5r')$,
so $b=2/5+8/(5r')$, forcing $r'=1$, contrary to
$\gamma+\mu\le7/5$.

For $m>1$ let $r$ correspond to $R\cap S$. The section has orders
$r/m,r-r/m$ on the two coordinates by $RS=1/m$. The smaller is
the Jacobian order, at most two by the quadratic derivative, so
$r=m,2m$. If $\delta=0$, the branch there gives
$w=4/(5r)+(2/5)(1-1/m)$ since $R\Sigma=1-1/m$. This makes
$b=6/5+8/(5r)-4/(5m)$ nonintegral.
If $\delta>0$, then $b=1$, since $b=0$ gives $\gamma=0$ and
$\mu/m\le7/10$. The other branch gives $r'=8/(1+5\mu)$,
forcing $\mu=7/5$, $r'=1$, whence $\gamma>1$.

\subhead{A repeated root}
Only that point can contribute to $c_S=3-5(\gamma+\mu/m)/4$,
and the Jacobian order on $S$ is at most two by $q$.
If $m>1$ the point is $R\cap S$ and $\gamma>0$. At a Du Val
junction Section~\ref{sharedade} gives $c_S\le4/3$.
Indeed in type $A_{N-1}$ either $S$ marks an end, or $R$ does
and $S$ has index $N-N/m$ from that end, with $N/m\le2$. In type $D$ a spin mark has rank at most five.
For $\delta=0$ we need $\gamma=1$, hence $c_S\ge3/2$.
For $\delta>0$ all three curves pass through the junction.
An end on $S$ gives $\gamma>(4/5)2-7/(5m)$, whereas the
possible mixed entries there are at most $1-1/(2m)$ since
$c_R\le2-2/m$ forces $N\le2m$. For an interior $A$ mark
on $S$, $D$ marks an end, so $\gamma\le1-1/m$,
strictly below $(4/5)(3-4/3)-7/(5m)$. Type $D$ would give $\gamma=1/2$,
also too small.

A non-Du Val junction forces $m=3$ by $c_R$, and $A_y(p)=0$
since otherwise splitting off $su$ gives $A_2$. In a parameter
$z$ on $B$ the tangent cubic has form
\[
 az^3+cuz^2+du^2z+su(a_1s+b_1z+c_1u)=0,\qquad ada_1\ne0
\]
by $l'_0(p)\ne0$ and the multiplicity bound. It is integral since
$u=0$ meets it only at the smooth direction of $R$, and the
direction of $S$ is smooth too. The blowup is a hypersurface, regular at the generic point of the integral exceptional curve, hence normal,
with exceptional cubic $T$ of square $-3$ and discrepancy $-1$.
The strict $S$ has square $-2$ by adjunction and numerical pullback
$S'+T/3$, giving $S^2=-5/3$ on $X$. If $D$ passes through the
junction its tangent differs from both. Its strict transform
meets $T$ with degree one (the branch is smooth) and misses $S'$,
so $\gamma=1/3$.
Otherwise $\delta=0$. Both contradict $\gamma+\mu/3=4/3$.

\subhead{The simple root of $A_0$}
Now $m=1$. If $D$ meets $R$, then $\delta=1$, $\gamma=0$,
$c_S=15/8$. Otherwise $\delta=0$, $c_S=5/2-5\gamma/4$.
In this latter case the remaining sections are missed by $D$ for
$e=2$, and for $e=1$ have $\delta_i=m_i$ since their sum is two.
These meetings are smooth, by $c_{R_i}\le1$ and the distinct-tangent
rule. They subtract $2-e$ from \eqref{fix:c}.

At a Du Val mark the value $15/8$ forces index two in $A_{31}$
by the Jacobian bound. A common mark with $D$ in type $D$ would
likewise require this value. In type $A_{N-1}$ it would require
$2-4/N=5/2-5\gamma/4$ with $\gamma=2/N$ or $1-2/N$, neither
giving a positive integral $N$. Hence $D$ meets $S$ smoothly and $c_S=5/4$,
a spin mark of $D_5$. Reserve its five ranks, $H,S$ and all
sections. Thus $h\le12$ with $c=22/5$ or $17/5$ according as
$e=2$ or $1$. The table excludes the rational case and gives fifth
norms two or one respectively. The spin class is killed by the
coefficient four on $S$. For $e=1$ the remaining sections add norm
one, either two halves of disjoint $(-2)$-curves or five times a
double section of correction one (two $A_1$ or a single norm-one
weight). This contradicts the lattice test.

It remains that the mark $i$ of $S$ is on $Z$. Now $Q_{ii}<1$
by $-S^2>1$ and $Q_{ii}\ge1/d_*$ by Cauchy--Schwarz.
Thus a smooth meeting with $D$ requiring $Q_{ii}=1/4$ is impossible.
If $D$ meets $R$, then $Q_{ii}=7/8$, and $D$ needs correction
at least $26/5-9/10-1/2=19/5$. The graph test above gives
$\max(7+d_*-N_*)/2=3$ for this diagonal entry.
For a common mark with $D$ at vertex $j$, let $r=2,3$ count the
sections. By \eqref{fix:joint} and \eqref{fix:c} we require
\[
 Q_{ii}+5Q_{ij}/4=3/2,\quad
 0\le 2(26/5-(2-e)-1-Q_{jj}-4Q_{ij}/5)
 \le 9+d_*-N_*-r-2\mathbf1_{r=2}.
\]
When $r=2$ the double
section requires two additional ranks away from $D$. Testing all pairs of marks in the same enumeration gives
only $e=1$, $r=3$, a square of weights $3,2,3,2$, and $i=j$ at
the first vertex. The column is $(2/3,1/2,1/3,1/2)^T$.
Equality forces four more nodes on $D$.

Contract $\Lambda$ on $M$. The image $S_*$ of the numerical pullback
of $S$ has square $-1/3$, meets $R$ once, misses the other sections
$R_1,R_2$, and $6S_*$ is integral. Thus $2R-R_1-R_2+6S_*$
has square and fibre degree zero. Contract also the strict $S$,
now of square $-1$ by adjunction. The sections $D,R$ become disjoint
$(-1)$-curves since $ZD=1$ and $D$ missed the strict $S$.
For the four disjoint exceptional curves $U_i$ of the nodes on $D$,
$2(D-R)+\sum U_i$ again has square and fibre degree zero.
By Hodge index each class is proportional to $f$, integrally by
intersecting a section, and numerical equivalence is linear on a
rational surface. Thus on the generic plane cubic
$2D\sim2R\sim R_1+R_2$. Hence $R+2D$ is linearly equivalent
to the line section $R+R_1+R_2$. By completeness of the plane
system the line through $R,D$ cuts $R+2D$. Specialize where $D$
meets $R_1$. This is away from $f_0$ since $e=1$ and $D$ meets $S$.
The limiting line $RR_1$ would have a repeated root there, whereas
its restriction is $A_0$ with three simple roots.

\subsubsection{Vanishing restriction}
Now $l=y$ and $\Lambda$ maps isomorphically to $B$.
Every contact carries an $S$, since $W$ contains the point above
it on $\Lambda$ and $D$ misses $\Lambda$. Write $h_p=\ord_p P_0$
(possibly infinite), $d_p=\min(m_p,h_p)$. Then
$F=\Lambda+\Sigma+\sum d_pS_p$, where $\Sigma$ is the graph
$vA_0+P_0=0$ after removing common factors, equal to $\Lambda$
if $P_0=0$. Put $\sigma=S\Sigma\in(0,1]$ using a parameter on $B$.
Each horizontal copy of $B$ has order $\lambda$ by restriction
to $\Lambda$. Hence \eqref{horizontal} gives $2\lambda=b+\mu-\lambda$,
so \eqref{fix:joint} yields
\begin{equation}\label{fix:zero}
 5\lambda=\alpha,\qquad 5\mu=5\beta-2\alpha,\qquad
 -S^2=(2+\sigma)/d,\qquad
 5\gamma=\alpha(2+\sigma)/d-(5\beta-2\alpha)/m .
\end{equation}
In particular $J=5W-4H$ is integral and torsion in $\Cl(X)$.

\subhead{Descent when $P_0=0$}
Then $f_0=3\Lambda+\sum m_pS_p$ has reduced support a rational
tree. A torsion class Cartier near $f_0$ restricts trivially to
the generic fibre. Indeed over the strict henselization of the base the class is
Cartier throughout by properness. Its cyclic étale cover splits on
the reduced tree, since each component is simply connected and the
dual graph is a tree. The splitting extends first to the possibly
nonreduced closed fibre by invariance under nilpotent thickenings,
then to the whole proper family over the henselian local base by
\cite[Tags 0BQB and 0A48]{Stacks}. Triviality on the generic fibre descends by
base change for sections and degree zero. A torsion class trivial
generically is represented by $\sum q_v f_v$, $q_v\in\QQ$ with
sum zero, since a function with vertical divisor comes from the
base. Each coefficient is integral when the fibre multiplicities
have gcd one. With at least two roots of $A_0$ no other fibre can
be a triple line by restriction to $B$, so all coefficients are
integral and the class vanishes. Thus in this case $J$ cannot be
Cartier near $f_0$. Otherwise $5W$ gives a section of $4H$ whose
$n$th power is proportional to $G$. Push down to the normalization.
Its single point above the generic point of $B$ has unchanged
residue field since the horizontal part of $F$ is $2\Lambda$.
Power descent \cite[Lemma~4.2]{D} for this unit, then $S_2$ and
the hypersurface sequence, give an excluded quartic.

\subhead{Possible contacts}
When $b=0$, $D$ misses $S$, so $m(2+\sigma)=3d$ by
\eqref{fix:zero}, forcing $m=d$, $\sigma=1$. For $m=1$ one has
$\beta=1$, since either $b=0$ or $\delta=0$ and
$5\gamma=\beta(3+2\sigma)$. For $m>1$, $h_p=1$, the graph meets
$S$ at the junction. Lemma~\ref{trace} gives $\sigma=1/r$ with
$r=m,2m$ by the same quadratic derivative as before.

If $t=3$, just one contact has $b=1$. If its $\beta=1$,
the others require total $h_p\ge2$, hence $P_0=0$.
If $\beta=2$ here, $m=2$ since another root is needed and
$D$ passes through the junction. A nonzero $P_0$ forces $h_p=1$,
giving $\gamma=(4+3/r)/5>1-1/r$ for $r=2,4$, impossible at an
end mark. For $\beta=3$ the orders of $(z,s,u)$ are $(1,1,2)$.
The term $z^2$ excludes $m=2$, and $m=3,h_p=1$ gives $\gamma>1$.
For $m=3,h_p\ge2$ the term $z^3$ forces $A_y(p)\ne0$.
Splitting off $su$ gives $A_2$, with $R,S$ at opposite ends by
$RS=1/3$. If $h_p=2$, $\Sigma$ has class $-2[S]$ at this point,
so $\sigma=2/3$, $\gamma=3/5$, impossible. Thus $P_0=0$.

For $t=2$ all $\delta$ vanish. With two contacts and $P_0\ne0$
a repeated root would have $m=2,h_p=1$. Then $D$ meets $S$
smoothly away from the junction, contradicting
$5\gamma=4+2/r-1/2$. With one contact $\beta=2$, $m\ge2$,
and $h_p=1$ gives $\gamma>1$. If $m=3,h_p=2$ then $D$ meets
$S$ at finite nonzero $v$ with $z,y$ of orders one and two.
The term $vP_0$ forces a unit coefficient of $y$, so $\gamma=1$,
$\sigma=5/6$. The junction is $A_2$ if $A_y(p)\ne0$, impossible
for this $\sigma$. Otherwise it has multiplicity three, contributing
at least $1+\sigma$ to $c_S=2-\sigma/2$, again impossible.
Here and below a mixed entry $Q_{ij}$ is at most $Q_{ii}$.
Indeed a general parameter has exceptional vector $a>0$ with
$a_i=a_j=1$, $Q^{-1}a\ge0$, so the maximum of $Q_{ki}/a_k$
is attained at $i$ by the maximum principle.

\subsubsection{Simple and double roots}
If $A_0$ is squarefree and $t=3$, then $P_0=0$ and the charts
show that $X$ is smooth along $f_0$, contradicting descent. For $t=2$ there
are two contacts. At each only the meeting of $S$ with $\Sigma$
can be singular. Use Lemma~\ref{trace} at this crossing if it lies off
$\Lambda$, and take $r=1$ at a smooth point, including a meeting
on $\Lambda$. Thus
$\sigma=1/r$, $\gamma=(3r+2)/(5r)$. For $r>1$, $D$ must meet
that singularity at index $j=2(r-1)/5$ from the end occupied by $S$.
Write $r_i=1+5k_i$, $j_i=2k_i$ including smooth points. Reserving
$H$, three sections, two curves $S$ and these chains leaves
$h=15-5k$ for $k=\sum k_i$. The remaining correction is
$26/5-\sum(2/5+j_i)\gamma_i=(22-6k)/5$.
The table gives impossibility or norm two, with no other fractions
in $J$ since $5j_i+2=2r_i$.

Now let $m=2$ at the double root. We have either $P_0=0$ or
$t=\beta=h_p=2$ there. In both cases $d=2$,
$c_R=1$ and $c_S=2-\sigma/2$. In the latter case
$Q'=S\cap\Sigma$ is away from the junction and $\Lambda$,
$5\gamma=3+2\sigma$ and $D\Sigma=2-2\gamma$.
The junction is Du Val since $c_R=1$ and costs at least $1/2$
on $S$. Every point of $R$ is Du Val or smooth, with $2R$
Cartier locally.

\subhead{If $\sigma<1$}
Then $D$ meets $Q'$ since $D\Sigma>0$ and $D$ misses $R,\Lambda$.
A non-Du Val point would cost at least $1+\gamma>3/2$ on $S$,
impossible. The class of $\Sigma$ there is $-2[S]\ne0$,
since a smooth germ cannot be Cartier at a hypersurface singularity
by embedding dimension. By Section~\ref{sharedade} the only
possibility outside type $A$ is a $D_5$ spin mark on $S$
(norm below $3/2$, order greater than two), incompatible with
$\gamma>3/5$. In $A_{N-1}$ an interior mark on $S$ must have
smaller index two by the Jacobian bound from
$1+vP_y(p)+v^2 A_y(p)$. Then $\Sigma$ marks an end, forcing
$4\equiv\pm1\pmod N$, hence $N=5$. Here $\sigma=3/5$ and
$\gamma=21/25$ is impossible.

Thus $S$ marks an end, $\sigma=2/N$ and $D$ has index
$j=2(N-2)/5$ from that end. Outside $Q'$ the correction on $S$
is one. At least three ranks are needed on $R\cup S$ there.
Indeed besides a common $A_1$ we need a further $1/2$ on each
curve, and any other common type costs at least three ranks
by $RS=1/2$. Reserving also $H,R,S$, the simple section and
$N-1$ ranks leaves $h=15-N$, so $N=7,12$. The residual correction
$26/5-(4/5+j)\gamma$ is $16/5,2$ respectively. For $N=12$ twice the remaining correction is $4>h=3$.
For $N=7$ the table at $h=10$ forces norm two. Other fractions vanish since $5j+4=2N$ and
the coefficients $2,4$ on $R,S$ kill their classes elsewhere.
Indeed $2S$ is Cartier off $Q'$ and the remaining correction one
on $S$ excludes non-Du Val points.

\subhead{If $\sigma=1$}
Now $c_S=3/2$. In the case $P_0\ne0$ the point $Q'$ is smooth.
Otherwise its mixed entry one forces a Du Val mark of norm one
on $S$ after allowing $1/2$ for the junction, so $2S$ and hence
$\Sigma$ would be Cartier there. Thus at every singular point on
$S$ we have $2S$ Cartier and the correction off the junction is
at most one, so all are Du Val. At the junction the mixed entry
$1/2$ with both classes killed by two permits only $A_1$ or type
$D$. Thus $R\cup S$ uses at least four ranks, since an $A_1$
junction leaves $1/2$ on $R$ and one on $S$.

If $t=2$ with one contact, $\gamma=1$ so the meeting is smooth.
After $H$, two sections, $S$ and the four ranks just found,
$h\le13$ and $c=22/5$. The coefficients $2,4$ on $R,S$ again
give no fractions, contradicting the norm two from the table.

For the remaining contacts $P_0=0$, so $\gamma=b/m$ and the
simple root has smooth contracted curves in the smooth locus.
If $t=2$ with two contacts, $D$ meets $S$ away from $R$ with
$\gamma=1/2$. Here $\sum\lambda\gamma=3/5$.
A shared $A_1$ gives $c=41/10$ in rank at most twelve, reserving
also the simple second exceptional curve. Otherwise the norm
of $S$ there is one, so the type is $A_3$ with central mark
or $D_a$ with norm $a/4$ on $D$. In both cases, using $a=3$
for $A_3$, we have $c=23/5-a/4$, $h\le14-a$ since $R$ alone
needs two ranks besides these. Both rows are empty.

For $t=3$, $\beta=2$ at the double root since $\delta\le m$
at each root and $\beta=1$ at a simple contact. If $\delta=2$
there, $D$ meets $R$ away from $f_0$ and the coefficients $6,2$
on $R,S$ give descent. If $\delta=1$, the orders of $z,s,u$ are
one, forcing $A_y(p)\ne0$ by the term $z^2$. This gives an $A_1$
junction. The remaining correction is
$26/5-4/10-3/10-3/5-1/2=17/5$ in rank at most twelve.
The junction gives no residue since $5+4+3$ is even, and
$4R$ gives none elsewhere. The class of $3S$ away from the
junction gives norm one and the remaining marks give one by
the table, a contradiction.

\subsubsection{A triple root}
Here $P_0=0$, $f_0=3(\Lambda+S)$ and $E-F=3R$.
In $\Cl(X)$ we have $J=5T$ with
$T=D-eR-4(\Lambda+S)$, so $T$ is torsion. We have
$c_R=4/3$, $c_S=2$ and $\gamma=e/3$.
Put $a=A_y(p)$. For $a\ne0$ the two simple zeros of the section
derivative give two $A_2$ points on $R$ by splitting off the
nondegenerate pair, one at the junction and one at $Q_1$ away
from it. If $t=3$ then $a\ne0$ as proved above and $D,R$ mark
the same end at the junction by $DR=2/3$. Hence $D-R$ is
Cartier near $f_0$ and torsion over the strict henselization
since $3(\Lambda+S)=f_0$. The splitting argument gives identical
sections on the generic fibre, impossible.

Let $t=2$. The curve $D$ meets $S$ away from the junction,
with orders one and two on $z,y$. Locally the equation has form
$z^3U+yg(z,y,w)=0$ with $U$ a unit and $w$ a direction parameter.
Thus the point is a zero of $1+vP_y(p)+v^2a$. A simple zero gives
$A_2$. At a double zero $g_z(0)\ne0$ by the order-three term
on $D$. Splitting off $y,z$ gives $A_5$, since the critical
equations give orders two and four on $z,y$, and the critical
value has order six in $w$. The Jacobian orders on $S,D$ are
two and one, hence their norms are $4/3,5/6$.

At a simple zero $3T$ is Cartier near $f_0$, even if $a=0$,
since $3R$ and $3S$ are Cartier. Thus $3T$ is vertical up to
linear equivalence. Every fibre away from $f_0$ and the possible
fibre $f_1$ through $Q_1$ is an integral cubic. All components
must pass through $p$ by restriction to $B$, and the derivative
along $R$ gives smoothness there. The only possible vertical
torsion arises for $f_1=3\ell$, generated by $\ell-(\Lambda+S)$
by the description above. This generator has local order three
at $Q_1$ since the smooth line cannot be Cartier. As $3T$ is
Cartier there, $3T=0$. The residual correction is
$26/5-8/15-2/3=4$. For $a\ne0$ reserve $H,R,S$ and four
$A_2$ points, including the two simple zeros on $S$.
The table excludes a remaining genus-one point. For $a=0$ the
junction has multiplicity three and already uses the unique
genus-one point. At most $14-3-2-1=8$ ranks then remain.
In either case the remaining Du Val marks have order dividing
three, since $3T=0$ away from $R,S,\Lambda$. Each costs at least
three times its correction in rank by Section~\ref{sharedade},
requiring twelve against at most ten.

At a double zero $a\ne0$. Reserve $H,R,S$, the two $A_2$ points
and the $A_5$. The table with $h=9$, $c=23/6$ forces the K3 case.
Apply splitting on $X$ itself: $(f_0)_{\red}=\Lambda\cup S$
is a rational tree. The divisor
$2T+4(\Lambda+S)=2D-4R-4(\Lambda+S)$ is Cartier near $f_0$.
Indeed $R,S$ mark opposite ends at $A_2$, while $D,S$ have
indices $1,2$ at $A_5$ by $DS=2/3$, giving $2-8=0\bmod6$.
These exhaust $c_S=2/3+4/3$ and $\Lambda$ lies in the smooth locus.
Since $3(\Lambda+S)=f_0$, the divisor is torsion over the strict
henselization and $2T$ is vertical up to linear equivalence.

At $Q_1$ the class of $2T$ is $-4[R]\ne0$. Thus $f_1=3\ell$ and
$2T\sim a'(\ell-\Lambda-S)$ with $3\nmid a'$. At any singular
point on $\ell$ the smooth line has local order three, since $3\ell$
is Cartier but $\ell$ cannot be. Thus every such point except $Q_1$
lies on $D$. The remaining marks have rank minus twice correction
at most $9-2(23/6)=4/3$ in total, allowing only $A_1,A_2$ and
the middle of $A_3$. Of these only $A_2$ admits order three.
Hence $3T$ is Cartier near the entire fibre $f_1$.
Splitting on its reduced line makes $3T$ vertical as well. Then
$T=3T-2T$ is vertical, of order dividing three, whereas its
residue $1-8\bmod6$ at $A_5$ has order six.

\subsection{A double line and a pencil of plane cubics}\label{pnc:main}
\begin{proposition}\label{pnc:thm}
An integral quintic of sectional geometric genus five, singular
along a line, and of point multiplicities at most three cannot carry $C$.
\end{proposition}
\begin{proof}
Suppose a companion exists. Blow up $L$, with strict surface $X$,
exceptional divisor $E$, plane class $H$ and pencil $f=H-E$.

\subhead{The cubic pencil}
Genus defect one gives only a transverse node or cusp along $L$,
resolved by the blowup, with no other singular curve. On
$L\times\PP^1$, $E|_X$ has type $(3,2)$ (second factor the pencil).
Common roots of its three cubic coefficients give contracted sections.
Along such a section $R$ write
\begin{equation}\label{pnc:chart}
W=z^kq(z,v)+tr(z,v,t)=0,\qquad E=(t=0),\qquad R=(t=z=0),
\end{equation}
where $z$ is the coordinate on $L$, $q(0,v)$ a nonzero quadratic
and $r(0,v,0)$ a cubic in the pencil coordinate $v$, nonzero if $k>1$
by multiplicity. Thus $X$ is normal. Its class $3H+2f$ gives $K_X=f$
by adjunction. If there were no contracted section over $C$,
\eqref{univ} would give the nonintegral degree $fD=12/5$ for the
strict transform $D$. A contracted section splits the finite map in
the Stein factorization, which therefore has degree one since its
source is integral. The plane cubic fibres are generally smooth by
generic smoothness. Connectedness
and relative duality ($\omega_{X/\PP^1}=3f$) give
$f_*\OO_X=\OO_{\PP^1}$, $R^1f_*\OO_X=\OO_{\PP^1}(-3)$,
so $\chi(\OO_X)=3$.

The strict transform $D$ is isomorphic to $C$. Let $R_i$ be
the contracted sections with centre on $C$, with local contact $s_i$
of $C$ with $L$, and exponent $k_i$ in \eqref{pnc:chart}.
Intersections are taken by numerical pullback. By \eqref{univ},
\begin{gather}\label{pnc:relation}
D+\sum_{i=1}^{\ell}\lambda_iR_i\sim_{\QQ}\tfrac45H,\qquad
\lambda_i>0,\quad \sum\lambda_i=12/5-e,\qquad e=fD,\\
H^2=5,\quad Hf=3,\quad HD=4,\quad HR_i=0,\quad fR_i=1.\nonumber
\end{gather}
Here $e=4-\length(C\cap L)=1,2$ (nonplanarity), $\ell\ge1$,
$\sum k_i\le3$, $\sum s_i\le4-e$.

Let $\pi:Y\to X$ be the minimal resolution, $K_Y=\pi^*f-A$.
At a singularity write $B$ for the negative matrix, $Q=B^{-1}$,
and $a$ for the coefficients of the negative discrepancy $A$.
For a smooth curve $U$ meeting index $j$, \eqref{markmatrix} gives
the numerical exceptional part $Qe_j$ and the correction
$c_U=a_j+Q_{jj}$. Since $D$ maps immersively and $R_i$ is contracted,
their tangent directions are distinct at their joint.

For each section temporarily drop $i$, write $E=kR+B'$ locally,
$d_y=\ord_yq(0,v)$, $l_y=\ord_y(\nabla W|_R)$,
$p_y=(RB')_y$, $\gamma=DR$, $b=-R^2$. Equations
\eqref{residue}, \eqref{horizontal} and intersection with $E,R$
give
\begin{gather}
0\le p_y\le d_y,\quad p_y>0\Longleftrightarrow d_y>0,\quad
k c_R(y)+p_y=d_y+(k-1)l_y,\label{pnc:res}\\
b=(1+\sum_y p_y)/k,\quad\lambda=\gamma/b,\quad
0<\gamma\le1,\quad k\gamma\le s,\label{pnc:b}\\
2\lambda p_y=d_y(s-\lambda)\qquad(y\notin D).\label{pnc:miss}
\end{gather}
Indeed $ER=-1$; a linear form at the centre cuts $D$ simply and its
pullback contains $R$, giving $\gamma\le1$.
The last inequality in \eqref{pnc:b} is strict precisely at a joint
which is a root of $q(0,v)$, by intersecting $D$ with $E$.
For \eqref{pnc:miss}, the normalized order of $G|_L$ is
$(s-\lambda)/2$ by \eqref{horizontal}. The residual branches at $y$
have total covering degree $d_y$ and meet the companion divisor
with multiplicity $\lambda p_y$ if $D$ misses $y$.
Also $l_y\le d_y$ for $k=1$, whereas $\sum l_y=3$ for $k>1$.

We need two elementary refinements. If $d_y=2,l_y=1$ and $y\in D$,
use $w=r$ as coordinate, so $W=tw+z^kQ_0(z,w,t)$, with
$(Q_0)_w=(Q_0)_t=0$ at the origin. Its critical point in $t,w$
over $z$ lies in $(z^{k+1})$. In translated variables $T,W'$
the remainder after the critical value is $AT^2+BTW'+C(W')^2$,
with $A,C\in(z^k)$ and $B$ a unit. In $b(B-b)=AC$ lift the simple
root $b\equiv B$ modulo the maximal ideal. The remainder factors as
$(T+(C/b)W')(AT+bW')$. Taking the first factor for $U$, up to a
unit, and absorbing the unit of the critical value, we obtain
$UV=z^N$, $\divi(U)=NR$, where $U$ is a unit times $t$ modulo
$z^k(z,w,t)$. Thus for $s=1$, or $s=2,k\ge2$,
\begin{equation}\label{pnc:end}
\gamma=s/N.
\end{equation}
If $\sum k_i=3$, the residual binary quadratic is independent
of $z$: all sections have the same root pattern. For a double root
at $v=0$ one has $E=\sum k_iR_i+2T$ where $T$ is the copy of $L$
in that fibre. Hence $k_i[R_i]$ is locally divisible by two everywhere on $R_i$ (zero off $T$), and at
most $e$ joints lie over this root. Moreover $r(z,0,0)$ on $L$ is
a nonzero quadratic by normality. Every singular root uses one zero
of it, a non-Du Val root uses two (if $r_z\ne0$, the quadratic part
has rank at least two and the isolated singularity is of type $A$).

Adjunction and \eqref{pnc:relation} now give
\begin{equation}\label{pnc:total}
\sum_y c_D(y)=26/5+e-\sum_i\lambda_i\gamma_i .
\end{equation}
Write $\rho_y$ for the Jacobian order on $D$. If $e=1$, $L$ is the
trisecant ruling line on the smooth quadric of $C$. With $L$ of
type $(1,0)$ and $C$ of type $(1,3)$, the restriction of $X$ to the
strict quadric has residual divisor of type $(2,2)$ after subtracting
$D$ from $(5,5)-2(1,0)$. The quadric derivative normal to $D$ cuts
that residual divisor. Thus $\sum\rho_y\le8$.
For $e=2$ the original gradient has total order at most 13
by conormal splitting. In coordinates $(z,t,tv)$ the equation
pulls back to $t^2W$; its original partials on $D$ pull back to
$t^2W_z,t(tW_t-vW_v),tW_v$. Subtracting $E|_D$ gives residual orders
\begin{equation}\label{pnc:grad}
 \eta_y:=\ord_y\big((W_v,tW_t,tW_z)|_D\big)\ge\rho_y,\qquad
 \sum_y\eta_y\le13-2=11.
\end{equation}
Off $E$ take $\eta_y=\rho_y$. At a joint $z=t=0$,
$W_v=z^kq_v+tr_v$ vanishes, so $\eta_y\ge1$ even if $\rho_y=0$.
If $d_y=2$ then $q_v(y)=0$. For $s\ge2$ we have
$\ord_y(t|_D)=s$, so all three generators have order at least two.
For $l_y\ge2$, $r_v(y)=0$ and $W_z(y)=W_t(y)=0$, with the
same consequence. Charge the maximum of this lower bound and
the local bound on $\rho_y$ from Section~\ref{sharedade}.

\subhead{The exceptional lattice}
Let $Y_0$ be the relatively minimal elliptic surface obtained from $Y$.
There is a section, hence no multiple fibre on $Y_0$. Put
$\chi=\chi(\OO_{Y_0})\ge0$ and let $J$ be the relative canonical
divisor of $Y\to Y_0$. The canonical bundle formula and effectiveness
give
\begin{equation}\label{pnc:positive}
K_Y\sim f-A\sim (\chi-2)f+J,\qquad
A+J=\sum_v m_vf_v,\qquad\sum_v m_v=3-\chi.
\end{equation}
Here $A,J$ are effective vertical divisors; an effective divisor
linearly equivalent to a sum of fibres is itself such a sum, by
connected fibres. We use Kodaira's list and the elliptic surface
formulas as in \cite[\S\S4,6]{SS}.

On a fibre with $m=m_v>0$, label its components by multiplicity $n_i$,
discrepancy $a_i$ and $H$-degree $h_i$, initially $a_i=mn_i$,
$h_i\ge0$, $\sum n_ih_i=3$. A point blowup at branch multiplicities
$u_i$ with exceptional curve of degree $w$ replaces these by
\begin{equation}\label{pnc:blow}
n_*=\sum u_in_i,\quad a_*=\sum u_ia_i-1,\quad h_*=w,\quad
h'_i=h_i-u_iw,\qquad
B'=\begin{pmatrix}B+uu^t&-u\\-u^t&1\end{pmatrix}.
\end{equation}
Necessarily $w\ge1$, since each total exceptional divisor contains
a final vertical $(-1)$-curve on $Y$, visible on $X$ by minimality of
$\pi$. Thus $n_*\le3$. The quantity $\sum a_ih_i$ decreases by $w$
from $3m$ to zero; the number $b_v$ of blowups is at most $3m$.
The positive coefficients stay connected: separating positive
components creates another positive one. At the end precisely
the vertices with $h_i=0$ are contracted on $X$, and on each
connected contracted block either all $a_i>0$ or all $a_i=0$
(by adjunction and the inverse matrix). The latter blocks are
Du Val. Consequently each positive fibre has one non-Du Val
point $P_v$ with exceptional vertices $I_v=\{i:a_i>0\}$.
Leray gives $\sum p_g(X,P_v)=3-\chi$, so if $\chi>0$ then
$p_g(X,P_v)=m_v$ individually (the sum is at most two).

Set
\[
\sigma=\sum_i 1/b_i-9/5,\qquad M_v=10m_v+|I_v|-b_v .
\]
The orthogonal diagonal classes $H,R_1,\ldots,R_\ell$ span, with $f$,
a space of dimension $2+\ell-\mathbf1_{\sigma=0}$ orthogonal to
the exceptional curves; the orthogonal projection of $f$ to the
complement of the diagonal classes has square $\sigma$.
Hodge index and $h^{1,1}(Y_0)=10\chi$ if $\chi>0$, $2$ otherwise,
therefore give
\begin{equation}\label{pnc:rankbound}
\sigma\le0,\quad a_{\rm ADE}+\sum_v M_v
\le28-\ell+\mathbf1_{\sigma=0}+2\mathbf1_{\chi=0},\qquad
M_v\ge7m_v+1 .
\end{equation}
Here $a_{\rm ADE}$ is the total Du Val rank; we added $\sum b_v$,
since blowups occur only on positive fibres by \eqref{pnc:positive}.
For $\chi=0$ all relatively minimal fibres are smooth. The family
with section is a product, since it has constant $j$ and a finite
pointed-automorphism group, and $\PP^1$ has no nontrivial finite
\'etale cover. Rational horizontal curves map to distinct points
on the elliptic factor (the images of different such curves cannot
coincide, since they would be the same strict transform). Hence
$e=1$ and every $D,R_i$ joint is non-Du Val: the crepant components
over positive fibres are exceptional over $Y_0$, and no components
are contracted over other fibres.

On a contracted positive block let $Z(j)$ be the least positive
integral vector with $BZ(j)\ge e_j$, and $Z(0)$ the analogous one
with zero right side. Compute these by adding one at a deficient
coordinate, starting with all ones; any solution dominates the
current vector, since off-diagonal entries are nonpositive. A
sufficiently large integral multiple of $B^{-1}\mathbf1$ bounds the
iteration. A smooth germ $U$ meeting $i$ satisfies
\begin{equation}\label{pnc:mark}
Z(0)_i=1,\quad n_i\le fU,\quad
\ord_U(\nabla W)\ge a_i+Z(i)_i .
\end{equation}
The first two follow from \eqref{markmatrix} and intersection with
the fibre. The last follows by applying Lemma~\ref{leading} to the
two functions defining $U$ in the ambient smooth threefold: each
of their exceptional parts dominates $Z(i)$. For two germs of distinct
tangents at $i,j$, use a function vanishing on one and transverse
to the other to deduce $Z(i)_j=Z(j)_i=1$.

\subhead{One divisor test}
For an integral Weil divisor $V$ write
\begin{equation}\label{pnc:rr}
2\chi_X(V)=6+V^2-fV-\kk(V).
\end{equation}
A Du Val contribution to $\kk$ is the norm in
Section~\ref{sharedade}, applied to the class of $V$. At $P_v$ with
$\chi>0$ let $x$ be the numerical exceptional part of $V$. For any
$W\in x+\ZZ^{I_v}$ the contribution is at most
\begin{equation}\label{pnc:upper}
P_v(V)=2m_v+W^tB(W-a).
\end{equation}
Indeed the numerical pullback minus $W$ is integral, with pushforward
contained in $\OO_X(V)$ by normality. Riemann--Roch and Leray give
the bound since the colength and higher direct image have nonnegative
lengths. We use the least nonnegative vector in the fractional coset with
$BW\ge0$, obtained by increasing deficient coordinates from the
fractional parts. In particular a numerically integral residue
has upper correction $2m_v$; an outside mark (a marked point of
$D$ on no $R_i$) at index $i$ can be charged at least
\begin{equation}\label{pnc:outside}
2c_D(P_v)-P_v(-2D)/2
\end{equation}
to the Jacobian bound, by Corollary~\ref{lift}. Round up and
take the maximum with the ordinary lower bound, not the sum;
likewise for the joint estimates in \eqref{pnc:grad}.

Here are all the restrictions on small divisors used below. Put
$d=HV\in\{0,1,2\}$, $F=fV\in\{0,1\}$, $p_i=VR_i$.
If $F=0$, effectiveness implies $0\le p_i\le d$, and
$h^0(V)\le1$. If $V\not\sim0$, $h^0(V)=0$ at $d=0$, and one
also applies the degree $3-d$ and intersection entries $1-p_i$ to
bound $h^0(f-V)$ by one or zero. These follow because every vertical
irreducible curve has positive $H$-degree and meets $R_i$ in $[0,1]$.
A moving vertical divisor must contain a full general fibre in the
moving part (ratios of sections are constant on the generic fibre);
in degree three this forces the class $f$.
For $F=1$, $h^0(f-V)=0$ and $h^0(V)\le1$ by restriction to the
generic cubic and the same moving-part argument. If $p_i<0$, then
$V-R_i$ is effective vertical if $V$ is effective: apply the preceding
test to its entries $p_j'=p_j+b_i\mathbf1_{i=j}$. If $d=1$ it is a line $T$.
Suppose $z=\sum k_jp_j'>1$. Since $ET=1$, write
$E=\sum k_jR_j+tT+B$ with $B$ effective not containing $T$,
$1\le t\le2$ by bidegree. Then $1=z+tT^2+BT$, so $T^2<0$ and
\begin{equation}\label{pnc:el}
 z+2(V-R_i)^2\le1 .
\end{equation}
Equality forces $t=2$ and $BT=0$. This is impossible if
$\sum k_j=2$: then $B$ has type $(1,0)$ on $L\times\PP^1$,
so meets $T$ and has positive intersection with it on $X$.

There are two further consequences of the same Riemann--Roch test.
First, a nonzero torsion class $V$ has $\kk(V)\ge6$ if at most one
fibre is a triple line. Indeed $h^0(V)=0$; if $h^0(f-V)>0$ some
multiple of an effective representative belongs to $|nf|$, so the
representative is a rational sum of full fibres with coefficients
adding to one. All coefficients are integral except possibly over
triple lines, by the gcd of component multiplicities and the degree
three; at most one exception forces integrality and $V\sim0$.
This triple-line condition holds whenever a section of $k=1$ or
$k=2$ has a double root: for $k=1$ the triple line forces the
unique possible singular point on $R$ by differentiation along the
section, and for $k=2$ its intersection with $L$ forces a root of
$q(0,v)$ (even if it equals $L$). It also holds if $k=3$ and a double
root has $l_y\ge2$: the root fibre contains $L$ but is not $3L$
since $r(z,0,0)\ne0$; at most one singularity remains on $R$.
Second, for any $V$ with $0\le HV<4$, $fV>0$,
\begin{equation}\label{pnc:quotient}
\chi_X(V)>0\quad\Longrightarrow\quad\chi_X(V-D)<\chi_X(V).
\end{equation}
In fact $h^2(V)=h^0(f-V)=0$ and $h^0(V)>0$; the quotient of
$\OO_X(V)$ by $\OO_X(V-D)$ is a line bundle on $D$ since it
embeds in its generic stalk by the divisorial valuation.
As $H(V-D)<0$, $h^0(V-D)=0$, so the quotient has a nonzero section.
Since $D\simeq\PP^1$ its Euler characteristic is positive,
proving \eqref{pnc:quotient}.

\subhead{Finite check}
Here are the lattice and divisor tests, using the same formulas
for all marks (\texttt{blocks.py}, \texttt{pencil.py}).

\emph{Fibre blocks.} For $\chi>0$ the section, fibre and components
modulo the full fibre are independent by their intersection matrix,
so Kodaira rank is at most $10\chi-2\le28-10m$. For $\chi=0$
(in particular $m=3$) all initial fibres are smooth. Distribute degree three
as above, then apply \eqref{pnc:blow}, always starting at the first
vertex with $a_i h_i>0$, trying smooth and incident centres and
all $w\ge1$ preserving nonnegative degrees. A centre on that
vertex must eventually occur and can be commuted past disjoint
centres. At an irreducible node or cusp the branch multiplicity
is two: the blowup gives two crossings or a tangency. Blowing up such a tangency
creates an incidence of total multiplicity $>3$, as does the initial
tangency blowup of type III. In type IV use the triple incidence.
Discard $n_*>3$ at every step. Stop at $a_i h_i=0$ for all $i$;
identify equal ordered matrices with labels, using the lexicographically greatest
initial degree word under rotations and reflections of each polygon; retain smooth initial
fibre first in case of equality. This gives $2635,1511,39$ terminal
records at $m=1,2,3$. Use the positive block and marks satisfying
\eqref{pnc:mark}.

\emph{Sections and remaining marks.} For each $e=1,2$, choose
$k=1,2,3$, $1\le s\le4-e$. Distribute root order two as $2$ or
$1+1$, put the joint at a root or a nonroot. For each point try a
smooth point, a Du Val entry (rank at most 28, Jacobian order at
most three on $R$), or a mark on a positive block of degree one
over the fibre, with $l_y$ from the lower bound \eqref{pnc:mark} up to two for $k=1$
or three otherwise. For $k=1$ a non-Du Val point requires a double
root, and $c_R<3$ by adjunction ($\sum c_R=3-b$).
For an additional $D$-mark on the block try degree at most $e$,
with the two mixed restrictions following \eqref{pnc:mark}. Then
$\gamma=Q_{ij}$ at the joint. Use $c_R,c_D,\gamma$ from inverse
matrices (including the mixed restrictions in Section~\ref{sharedade}), smooth entries $c_U=0$, $\gamma=1$, $p_y=d_y$, and
\eqref{pnc:res} otherwise. Spend the remaining units of $l_y$
for $k>1$ at nonroots. Keep \eqref{pnc:b}, \eqref{pnc:miss};
at each applicable joint impose \eqref{pnc:end} in its stated range.
Combine with the sums in \eqref{pnc:relation} and \eqref{pnc:rankbound}
and the common-root refinements. At every common double root enforce
the divisibility condition in type $A_{N-1}$ with even $N$:
$k_i[R_i]$ must have even index.

There is at most one non-Du Val point on any section, by its
Jacobian order at least two; these points lie on distinct positive
fibres since the sections are disjoint and the positive discrepancy
support on each fibre contracts to a single point. If $\chi>0$, the sum of their
$m$ is at most two; outside non-Du Val marks are completed within
this bound. If $\chi=0$, every joint must be on a positive block
with smooth initial fibre. The single resulting list has
remaining rank $<8$, hence no further non-Du Val mark. In the case
of three sections each has $k=s=1$; a non-Du Val section uses both
zeros of $r(z,0,0)$, so each other section has smooth root and a
smooth nonroot joint, $\lambda=1/3$. Subtract section contributions
from \eqref{pnc:total}, the derivative bound and \eqref{pnc:rankbound}.
Outside marks on positive blocks charge $M_v$ and $c_D$ and either
\eqref{pnc:outside} (when all sections meet only Du Val points)
or \eqref{pnc:mark}. Outside Du Val marks are inserted as multisets
of entries bounded by the remaining rank, derivative and correction,
ending at correction zero. The Du Val completion stops if
$c(r+M)>rM$ for remaining bounds $c,r,M$: each entry satisfies
$c'(r'+M')\le r'M'$ by the table, so their sum does by
Cauchy--Schwarz. Allow total cost $30$ before section costs in \eqref{pnc:rankbound};
no individual Du Val rank above 28 or derivative above 11 is needed.

\emph{Divisor tests.} For a completed record use
\begin{equation}\label{pnc:V}
V=hD+\tfrac{d-4h}{5}H+\sum_i u_iR_i
\sim_{\QQ}\tfrac d5H+\sum_i v_iR_i,\qquad v_i=u_i-h\lambda_i.
\end{equation}
The residue at a joint is $h[D]+u_i[R_i]$, at an outside mark
$h[D]$. Put $p_i=-b_iv_i$, $F=3d/5+\sum v_i$, and use
\[
2\chi_X(V)\ge 6+d^2/5-F+\sum v_ip_i-\sum_y\text{(upper correction at }y).
\]
At Du Val points use the exact norms, and at positive blocks
\eqref{pnc:upper} with $x=hQe_i+u_jQe_{i'}$ for the two marked
indices (omitting absent terms). For all-Du Val sections take
$h\in\{-1,-2,-5,-6,-7,\allowbreak -11,-12,3,4,8\}$ and positive multiples of five
up to 60, $d\equiv-h\pmod5$, $0\le d\le2$, and the five integers
$u_i$ centred at $h\lambda_i$ truncated toward zero. Retain
$F=0,1$ and test $\chi_X(V)\le h^0(V)+h^0(f-V)$ by the preceding
small-divisor bounds. In degree $F=1$ use the least $p_i<0$
if any and \eqref{pnc:el}. For $d=F=0$ apply the nontrivial-class
test only if some $p_i\ne0$ or a local numerical residue is nonzero.
For torsion ($d=0,v_i=0$) use the stronger bound when some section
has a double root with $k\le2$, or with $k=3$ and $l_y\ge2$. Only for $e=2$ test \eqref{pnc:quotient} ($fV=2e-3=1$) with
$V=3H-3D-\sum5\lambda_iR_i$ when all $5\lambda_i$ are integral,
and all marked singularities are Du Val. Just two records need
this test; both give $\chi_X(V)=\chi_X(V-D)=1$.

In fact lower bounds of one suffice here. Both records have an
outside $A_4$ mark, with $D$ at index two or one respectively
for one or two sections. Thus $V$ is non-Cartier there by $-3[D]$.
If $|V|$ moves, its members agree on the generic cubic by degree one,
so differ by pullbacks from the base. The moving part contains
a general fibre, exhausting $HV=3$. The remainder has $H$-degree
zero and misses this outside mark: any contracted curve through it
would be one of the $R_i$. Hence $V$ would be Cartier there.
Thus $\chi_X(V)\le h^0(V)\le1$, contradicting \eqref{pnc:quotient}.

In the records with a non-Du Val section, the completed lists
below have just one marked positive fibre of $m=1$, with all
sections having a double root and $l_y\ge2$ at the distinguished
non-Du Val point. Hence the triple-line criterion holds. First test
torsion $V=hD+\sum h\lambda_iR_i-(4h/5)H$ for $h=10,15,20$
whenever its coefficients are integral. A nonzero Du Val sum
$<4$ together with an integral numerical residue at $P_v$ forces
$\kk(V)<6$, contradiction. The remaining records have $e=2$ and
$D$ at $P_v$. Impose \eqref{pnc:relation} componentwise on that
fibre: if $T_u$ is visible, a mark at $i$ contributes
$c_i(u)=-\sum_w Q_{iw}B_{wu}$ with the sum over its exceptional
block, using the full matrix across the boundary. Allocate the
remaining units of fibre degree of a germ to visible components
or contracted indices outside the positive block with multiplicity
one. (If $n_i=1$, the $D$-mark leaves one unit; if $n_i=2$, none.)
For the other section, if present, allocate one unit likewise.
Keep only $5DT_u+5\sum\lambda_iR_iT_u=4h_u$ for all visible $u$.
The component test leaves two sections of weight $1/5$ in each
record. Apply the same small-divisor criterion to the single class
\[
V=-21D+17H-5R_1-4R_2 .
\]
With $R_1$ marked at the positive point it has $HV=1$, $fV=0$,
$VR_1=4/3$, $VR_2=-1/2$ and $2\chi_X(V)\ge2$ by
\eqref{pnc:upper}. Neither $V$ nor $f-V$ is effective.
This contradiction replaces any further classification of the
residual cubic.

The numbers of records, before and after these tests, are
\[
\begin{array}{c|c|r|r|r}
e&\text{section singularities}&\text{section signatures}&
\text{labelled completions}&\text{remaining}\\\hline
1&\text{Du Val}&253&55&1\\
2&\text{Du Val}&189&2591&1\\
1&\text{non-Du Val},\ \chi=0&1&0&0\\
1&\text{non-Du Val},\ \chi>0&292&8&0\\
2&\text{non-Du Val},\ \chi>0&2243&238&0
\end{array}
\]
Group positive marks by fibre type (smooth initial or not),
$m$, cost, multiplicities, corrections, gradient bounds and mixed
entry, restoring all labels before divisor tests. In row two the
outside gradient test reduces $2943$ to $2591$. The last row has
$238$ labelled realisations of $34$ completed signatures; 146 survive the torsion test, 22 the component test,
and none the last divisor test. Only the two all-Du Val lists
in the table remain. Their data $(k_i,s_i,5\lambda_i)$ are
$(1,1,3),(2,2,4)$ at $e=1$, with both joints smooth away from
the double root, and twice $(1,1,1)$ at $e=2$, with both joints
at the double root, of type $A_1$. In both remaining lists the
class
\[
V=5D+\sum_i5\lambda_iR_i-4H
\]
has zero local residues everywhere, hence $\kk(V)=0$. The
small-divisor torsion criterion forces $V\sim0$.

\subhead{Descent}
There is therefore a section $g$ of $4H$ on $X$ with zero divisor
$5D+\sum5\lambda_iR_i$, whose $n$th power is proportional to the
pulled-back companion. At the generic point of $L$ the section $g$ is
a unit in a local frame. For $e=1$ the residual divisor in $E$
is twice a copy of $L$. For $e=2$ it has type $(1,2)$, with
equation $z_0A_2(v)+z_1B_2(v)=0$. At both double roots $q_z\ne0$:
otherwise the quadratic part of $W$ is divisible by $t$,
impossible at $A_1$. A common root of the quadratics would be a
root at either centre, forcing $q_z=0$ there. Thus the residual
divisor is an integral graph over the pencil.

In either case there is a single horizontal prime. By
\eqref{horizontal} the orders of $G|_L$ at the centres are
$n,3n$ for $e=1$ and $2n,2n$ for $e=2$, exhausting $4n$.
Hence $G|_L$ is the $n$th power of a binary quartic. On the
horizontal prime the residue of $g$ equals its pullback up to
a constant, since their $n$th powers agree up to scale.

In both cases $X\to S$ is generically the normalization along $L$
and an isomorphism off $L$. Since $g^n$ descends, the conductor argument of Section~\ref{sec:quintics} gives descent of $g$ at the generic point of $L$. By $S_2$ the section extends
across the remaining points, then lifts to a quartic form by the
hypersurface sequence, contradicting \cite[Theorem~1.1]{D}.
\end{proof}
\begin{proof}[Conclusion of the proof of Theorem~\ref{five}]
Projection and the normal case leave a nonnormal quintic with
point multiplicity at most three. Its sectional geometric genus
is positive by \eqref{cost}, and at most five by singularity.
Section~\ref{lowg:section} leaves only the plane conic and the fixed
tangent line in genus four; Sections~\ref{cn:conic} and
\ref{sec:fixed-plane} exclude these; in genus five
the defect is one, so the singular curve is a line, excluded by
Proposition~\ref{pnc:thm}.
\end{proof}

\subsection*{Verification index}
Run \texttt{python run.py} in the archive (Python 3.12, SymPy 1.14,
NumPy 2.3, python-flint 0.9). The finite arguments use exact
arithmetic and no stored outputs. Surviving rows need not be realizable.

\smallskip
\noindent\begin{tabular}{@{}llp{.49\linewidth}@{}}
\toprule
Section & Program & Task\\\midrule
\ref{cub:section} & \texttt{RowCoefficients.py} & Change of chart, pole orders and binary congruence.\\
\ref{sec:multfour} & \texttt{quadruple.py} & Proximity, marked clusters and factor multiplicities.\\
\ref{sec:normal} & \texttt{irregular.py}, \texttt{ruled.py} & Exceptional blocks and horizontal and vertical choices.\\
\ref{sec:lowblock} & \texttt{low.py} & Marked trees, cycles, indices and section bounds.\\
\ref{sec:high} & \texttt{audit\_high.py} & Split blocks, triple points and upper corrections.\\
\ref{tpl:sec} & \texttt{CheckPairs.py}, \texttt{CheckRepeated.py} & Two marks and crossing chains.\\
\ref{lowg:section} & \texttt{low\_genus.py} & Selected identities and rank estimates.\\
\ref{cn:conic} & \texttt{conic\_check.py} & Elliptic graphs and the K3 lattice tests.\\
\ref{sec:fixed-plane} & \texttt{FixedPlane\_independent.py} & Rank, correction and fifth norm.\\
 & \texttt{FixedPlane\_contacts.py} & Contacts of contracted sections.\\
\ref{pnc:main} & \texttt{pencil.py} & Fibre blocks, sections, residues and divisor tests.\\
 & \texttt{fibre\_orders.py} & All centre orders and polygon labels.\\
 & \texttt{gradient.py} & Joint bounds in the second row.\\
\ref{cub:section}, \ref{pnc:main} & \texttt{local\_orders.py} & Cone coordinates, local factors and gradients.\\
\ref{sec:high} & \texttt{high\_direct.py} & Chronological insertions and direct rounding.\\
\ref{cn:conic} & \texttt{conic\_endpoint.py} & Rooted partitions and the zero-rank endpoint.\\
\ref{pnc:main} & \texttt{pencil\_edges.py} & Tests of \eqref{pnc:end} and \eqref{pnc:el}.\\
\bottomrule
\end{tabular}

\smallskip
The two shared modules are \texttt{graph\_gen.py} and \texttt{blocks.py}.
The $120944$ paths from the Kodaira list recover the terminal set up to
relabelling. In row two of Section~\ref{pnc:main}, omitting the joint
refinement in \eqref{pnc:grad} gives $7553,42$ instead of $2591,1$.
Omitting only \eqref{pnc:end} leaves nine rows; relaxing only
\eqref{pnc:el} at $\sum k_j=2$ leaves $44$. These checks assume
the geometric reductions.

\smallskip
\noindent\emph{Acknowledgement.} The author used ChatGPT (OpenAI)
extensively to develop and check arguments, implement computations
and prepare the manuscript.


\begin{thebibliography}{HP2}
\bibitem[CG]{CG} P. C. Craighero and R. Gattazzo,
\emph{No rational nonsingular quartic curve $\mathcal C_4\subset\PP^3$
can be set-theoretic complete intersection on a cubic surface},
Rend. Sem. Mat. Univ. Padova \textbf{81} (1989), 171--192.
\bibitem[D]{D} V. Djaljapayan,
\emph{Smooth rational quartics and set-theoretic complete intersections},
\href{https://arxiv.org/abs/2612.26121v1}{arXiv:2612.26121v1} (2026).
\bibitem[E]{Ellia} Ph. Ellia,
\emph{Complete intersections primitive structures on space curves},
\href{https://arxiv.org/abs/1409.3801}{arXiv:1409.3801} (2014).
\bibitem[G]{Gallardo} P. Gallardo,
\emph{On the moduli space of quintic surfaces},
Ph.D. thesis, Stony Brook University, 2014.
\bibitem[HG]{HartshorneGenus} R. Hartshorne, \emph{Genus of space curves},
Ann. Univ. Ferrara \textbf{40} (1994), 207--223.
\href{https://doi.org/10.1007/BF02834521}{doi:10.1007/BF02834521}.
\bibitem[HB]{HartshorneGD} R. Hartshorne,
\emph{Generalized divisors and biliaison}, Illinois J. Math.
\textbf{51} (2007), 83--98.
\bibitem[HP1]{HP} R. Hartshorne and C. Polini,
\emph{Divisor class groups of singular surfaces},
Trans. Amer. Math. Soc. \textbf{367} (2015), 6357--6385.
\bibitem[HP2]{HQ} R. Hartshorne and C. Polini,
\emph{Quasi-cyclic modules and coregular sequences},
Math. Z. \textbf{299} (2021), 123--138.
\bibitem[J]{J} D. B. Jaffe, \emph{Applications of iterated curve blow-up to
set theoretic complete intersections in $\PP^3$},
J. Reine Angew. Math. \textbf{464} (1995), 1--45.
Numbering as in \href{https://arxiv.org/abs/alg-geom/9410008}{arXiv:alg-geom/9410008}.
\bibitem[KN]{KN} J. Koll\'ar and A. N\'emethi, \emph{Durfee's
conjecture on the signature of smoothings of surface singularities},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{50} (2017), 787--798.
\bibitem[NU]{NU} I. Nakamura and Y. Umezu,
\emph{Nonexistence of normal quintic abelian surfaces in $\PP^3$},
Tokyo J. Math. \textbf{18} (1995), 369--382.
\href{https://doi.org/10.3836/tjm/1270043469}{doi:10.3836/tjm/1270043469}.
\bibitem[SS]{SS} M. Sch\"utt and T. Shioda,
\emph{Elliptic surfaces}, in Algebraic geometry in East Asia---Seoul 2008,
Adv. Stud. Pure Math. \textbf{60} (2010), 51--160.
Numbering as in \href{https://arxiv.org/abs/0907.0298}{arXiv:0907.0298}.
\bibitem[St]{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
Lemmas \href{https://stacks.math.columbia.edu/tag/0BQB}{58.8.3}
and \href{https://stacks.math.columbia.edu/tag/0A48}{58.9.1}.
\bibitem[U]{Umezu} Y. Umezu, \emph{Irregularity of quintic surfaces of general type},
Tokyo J. Math. \textbf{17} (1994), 181--186.
\end{thebibliography}
\end{document}